\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,etoolbox}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{font=\upshape}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\def\Ind#1#2{#1\setbox0=\hbox{$#1x$}\kern\wd0\hbox to 0pt{\hss$#1\mid$\hss}%
  \lower.9\ht0\hbox to 0pt{\hss$#1\smile$\hss}\kern\wd0}
\def\Notind#1#2{#1\setbox0=\hbox{$#1x$}\kern\wd0\hbox to 0pt{\mathchardef\nn=12854\hss$#1\nn$\kern1.4\wd0\hss}%
  \hbox to 0pt{\hss$#1\mid$\hss}\lower.9\ht0\hbox to 0pt{\hss$#1\smile$\hss}\kern\wd0}

\DeclareRobustCommand{\foreignlanguage}[2]{{\language255 #2}}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\makeatother
\author[Y. Ishida and K. Takeuchi]{Contributed by Yawara Ishida and Kota Takeuchi}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\GVF}{\mathrm{GVF}}
\newcommand{\Pl}{\mathrm{Pl}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\adeg}{\widehat{\deg}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\ev}{ev}

\title[Existential closedness of globally valued fields]{Linear criteria for existential closedness and the model companion of globally valued fields}
\date{Version 4, 29 December 2026}
\subjclass[2020]{Primary 03C60; Secondary 03C10, 03C66, 11G50, 14G40}
\keywords{globally valued field, model companion, existentially closed, unbounded continuous logic, height, adelic curve, arithmetic intersection number, Siegel's lemma}

\begin{document}

\begin{abstract}
A globally valued field is a field with a height that satisfies a product formula, such as the algebraic numbers with the Weil height. Ben Yaacov, Destic, Hrushovski and Szachniewicz conjectured that for every $e\ge0$ the theory of globally valued fields with Archimedean error at most $e$ has a model companion in unbounded continuous logic. We prove this and give axioms. An algebraically closed globally valued field with an element of positive height is existentially closed if and only if every subspace of dimension $r$ of a coordinate space has a basis whose heights add up to the height of the subspace, up to an error of at most a constant times $r\log(r+1)$. The model companion is also the common theory of the algebraic closures of the fields $\Fp(t)$ and of the algebraic numbers with those positive multiples of the Weil height for which $2$ has height at most $e$.
\end{abstract}

\maketitle

\noindent\textbf{About this paper.} This paper is part of a project on open problems in model theory \cite{OpenProblems}. AI agents found its results and proofs and wrote most of the text. Other AI agents reviewed the proofs in two ways, independently of each other: one reconstructed them from the statements of the theorems and, where needed, of intermediate lemmas, and another tried to refute them. People were involved, but no human expert has checked the proofs, and there may be mistakes. Those who make this paper public do not claim to have discovered its results or proofs, and they claim no priority. Please keep this in mind when you cite it.

\section{Introduction}

\subsection{Globally valued fields}

The height of an algebraic number measures its arithmetic size. It is built from all absolute values of a number field at once, and by the product formula it is well defined for points of projective spaces. Function fields of curves have a product formula as well: a nonzero rational function on a smooth projective curve has as many zeros as poles, counted with multiplicities and degrees. Ben Yaacov and Hrushovski proposed to study all fields with such a structure by the methods of model theory \cite{Ben13,BH}. We use the definition by heights from \cite{BDHS}. For tuples $x\in F^n$ and $y\in F^m$ we write $(x,y)\in F^{n+m}$ for the concatenation and $x\otimes y=(x_iy_j)_{i,j}\in F^{nm}$ for the tuple of all products.

\begin{definition}[{\cite[Definition 1.1]{BDHS}}]\label{def:height}
Let $e\ge0$ be a real number. A \emph{height} with \emph{Archimedean error} at most $e$ on a field $F$ is a function $h$ from the set of all finite nonempty tuples of elements of $F$ to $\R\cup\{-\infty\}$ such that for all $x\in F^n$ and $y\in F^m$
\begin{enumerate}[label=(\roman*)]
\item $h(x)=-\infty$ if and only if $x=0$;
\item $h(1,1)=0$, and $h(x)$ does not change when the entries of $x$ are permuted;
\item $h(x\otimes y)=h(x)+h(y)$;
\item $h(x)\le h(x,y)$;
\item $h(x+y)\le h(x,y)+e$ if $m=n$.
\end{enumerate}
The height is \emph{global} if $h(c)=0$ for every $c\in F^\times$. A \emph{globally valued field} is a field with a global height. We write $\hgt(c)=h(1,c)$ for $c\in F$.
\end{definition}

A global height does not change when a tuple is multiplied by a nonzero scalar, so it is a function on the points of projective spaces. If $F$ is countable, then every global height on $F$ is an integral over absolute values of $F$,
\begin{align*}
h(x)&=\int\max_{x_i\ne0}\log\abs{x_i}_v\,d\nu(v)&&(x\ne0),\\
0&=\int\log\abs{c}_v\,d\nu(v)&&(c\in F^\times),
\end{align*}
see Fact~\ref{fact:repr}. The second equation is the product formula. The error $e$ bounds the weight of the Archimedean absolute values: with the usual normalization this weight is $\hgt(2)/\log2\le e/\log2$.

\begin{example}[Standard fields]\label{ex:standard}
The following globally valued fields are the guiding examples.
\begin{enumerate}[label=(\arabic*)]
\item Let $a>0$. The field $Q_a$ is the field $\Qbar$ of algebraic numbers with $a$ times the absolute logarithmic Weil height. If $x\ne0$ is a tuple in a number field $E$, then
\[
h(x)=a\sum_v\frac{[E_v:\Q_{v_0}]}{[E:\Q]}\log\max_j\abs{x_j}_v ,
\]
where $v$ runs through the places of $E$, $v_0$ is the place of $\Q$ below $v$, and $\abs{\cdot}_v$ extends the usual absolute value at $v_0$, with $\abs p_p=p^{-1}$. Here $\hgt(2)=a\log2$.
\item Let $p$ be a prime. The field $F_p$ is the algebraic closure of $\Fp(t)$. Every finite extension of $\Fp(t)$ is the function field $\Fq(C)$ of a smooth projective curve $C$, where $\Fq$ is its full field of constants, and for a nonzero tuple $x$ in this field
\[
h(x)=\sum_v\frac{\deg v}{[\Fq(C):\Fq(t)]}\max_{x_j\ne0}(-\ord_vx_j),
\]
where $v$ runs through the closed points of $C$. Here $\hgt(t)=1$, and all constants $c\ne0$ have $\hgt(c)=0$.
\item The field $F_0$ is the algebraic closure of $\Q(t)$ with the height that is trivial on $\Qbar$ and satisfies $\hgt(t)=1$.
\end{enumerate}
For a real number $e\ge0$ let $\cS_e$ be the class that consists of the fields $F_p$ for all primes $p$ and of the fields $Q_a$ for all $a>0$ with $a\log2\le e$. We call the members of $\cS_e$ the \emph{standard fields}; for $e=0$ these are only the fields $F_p$. The field $F_0$ does not belong to $\cS_e$.
\end{example}

\subsection{The question}

Which systems of polynomial equations and of conditions on heights have a solution, in the field itself or in an extension? For equations alone the answer is given by algebraically closed fields and Hilbert's Nullstellensatz: every finite system that has a solution in some extension field has one in the algebraically closed field, and this property is expressed by axioms that do not mention extensions. The question of this paper is whether the same is possible for heights.

Heights are real numbers, so the appropriate logic is continuous logic, where formulas have real values. Globally valued fields are structures of the unbounded continuous logic of Ben Yaacov \cite{Ben08} in the form of \cite[Section~11]{BDHS}: the heights of tuples are predicates, continuous functions are connectives, and the quantifiers are suprema and infima over sets of bounded height. We recall the definitions in Section~\ref{subsec:logic}. For every $e\ge0$ the globally valued fields with Archimedean error at most $e$ are the models of a theory $\GVF_e$ \cite[Definition 11.8]{BDHS}. An \emph{extension} of globally valued fields is an extension of fields in which the larger height extends the smaller one.

A model $K$ of $\GVF_e$ is \emph{existentially closed} if every finite system of polynomial equations and inequations over $K$ and of open conditions on the heights of tuples of polynomials over $K$ that has a solution in some extension $L\models\GVF_e$ of $K$ also has a solution in $K$. A theory $T$ is a \emph{model companion} of $\GVF_e$ if every model of one of the two theories embeds into a model of the other, and every embedding between models of $T$ is elementary, that is, preserves the values of all formulas. If a model companion exists, then its models are exactly the existentially closed models of $\GVF_e$ \cite[Lemma 12.6]{BDHS}. So the following conjecture asks whether existential closedness can be axiomatized.

\begin{conjecture}[{\cite[Conjectures 1.4 and 12.7]{BDHS}}]\label{conj:main}
For every $e\ge0$ the theory $\GVF_e$ has a model companion.
\end{conjecture}

To show this was named as a goal already in a talk of Ben Yaacov in 2010 \cite[slide~24]{Ben10}. The question is asked in \cite[p.~38]{Ben13}, and the conjecture appears in \cite[Conjecture 5.1]{Hru16}, \cite[Section 1.3]{Sz}, \cite[Conjecture 3.3.2]{CL} and \cite[Conjecture 2.5.6]{Hul}; in \cite[p.~168]{Sz26} it is Question~1. A positive answer would open the study of heights to the methods of model theory \cite[p.~48]{BDHS}. Then a statement that can be expressed by a sentence holds in one existentially closed field if and only if it holds in every other one with the same characteristic and the same height of $2$. By compactness such statements also pass, in the limit, from the algebraic numbers to the algebraic closures of function fields and back; Corollary~\ref{cor:limits} is an example. The authors of \cite{BDHS} mention one more consequence: the approximation of the essential infimum of an adelic line bundle would be decidable \cite[p.~6]{BDHS}.

\subsection{What was known}

\emph{Existentially closed fields.} Ben Yaacov and Hrushovski proved that the algebraic closure of $k(t)$, with $\hgt(t)=r>0$ and trivial height on the algebraically closed field $k$, is existentially closed \cite[Theorem 2.1]{BH}. Szachniewicz proved this for $Q_1$ \cite[Theorem 3.2.15]{Sz}. It follows that every globally valued field embeds into an ultrapower of a field $Q_a$, $F_0$ or $F_p$ \cite[Corollary 12.8]{BDHS}. The authors of \cite{BDHS} also noted what Conjecture~\ref{conj:main} would give: every existentially closed globally valued field is elementarily equivalent to one of these fields \cite[p.~48]{BDHS}; see also \cite[after Conjecture 3.3.2]{CL}. By a remark of Hrushovski it would also give isomorphic ultraproducts of the fields $F_p$ and of the fields $Q_a$ \cite[after Conjecture 5.1]{Hru16}; compare Corollary~\ref{cor:limits}.

\emph{Heights as intersection numbers.} Both theorems have a geometric core. Let $X$ be a projective variety over one of the two fields. A height on the function field of $X$ is approximated by normalized intersection numbers with a power of an ample class on a birational model of $X$, and such numbers are approximated by the heights of points of $X$. For constant base fields the first approximation is \cite[Corollary 10.11]{BH}; a related result was obtained independently by Dang and Favre, in the language of $b$-divisor classes \cite[Theorem C]{DF}. Over $\Q$ it is due to Szachniewicz \cite{Sz}. For heights these two results are \cite[Theorems 8.6 and 8.2]{BDHS}. The proofs are variational. They use that the volume of a big divisor class is differentiable; in characteristic zero this is a theorem of Boucksom, Favre and Jonsson \cite[Theorem A]{BFJ}, and for the arithmetic analogues over number fields and their authors see \cite[Section 1.2]{Sz}. We follow the variational method of \cite[Theorem 5.2 and Section 10]{BH} and \cite[Section 1.2]{Sz}, but in a one-sided form that does not use the differentiability of volumes (Section~\ref{sec:variation}).

\emph{Arakelov geometry over other fields.} Chen and Moriwaki developed Arakelov geometry over adelic curves \cite{CM20}. An adelic curve is a field with a family of absolute values that is parametrized by a measure space. By \cite[Corollary 7.11]{BDHS} the countable globally valued fields are the countable adelic curves with a product formula, up to the choice of the family. We use the intersection theory \cite{CMI} and the Hilbert--Samuel formula \cite{CMH} of Chen and Moriwaki. Over one valued field Ben Yaacov compared self-intersection numbers with volumes of spaces of polynomials, as the local part of an approach to globally valued fields \cite{Ben18}. Destic, Hultberg and Szachniewicz proved that the intersection numbers vary continuously in families \cite[Theorem 1.4]{DHS}. Hultberg defined heights on function fields by intersection numbers over an arbitrary globally valued field \cite[Definition 2.3.1]{Hul}. Algebraically closed globally valued fields that are not existentially closed are described in \cite[Remarque 3.4.3]{CL} and \cite[Example 2.6.4 and Remark 2.6.9]{Hul}. Over adelic curves on perfect fields, Sédillot proved a differentiability theorem for the $\chi$-volume \cite[Theorem 1.2]{Sed}, and Liu proved an arithmetic Fujita approximation theorem \cite[Theorem 1.1]{Liu}. In \cite[p.~48]{BDHS} these results are named as a reason to expect a positive answer to Conjecture~\ref{conj:main}. We do not use them.

\emph{What was missing.} The natural candidate for the model companion is the common theory of the standard fields. A model of this theory embeds into an ultraproduct of standard fields, and in an ultraproduct the parameters move. In $Q_{1/n}$, for example, the height of $2$ tends to $0$ as $n$ grows, but the height of $2^n$ is always $\log2$. Existential closedness of each factor gives solutions in each factor, but it says nothing about an arbitrary extension of the ultraproduct, whose height need not come from extensions of the factors. An inequality like that of Siu \cite[Lemma 1.1]{Siu}, a lower bound for the number of sections of a difference of two line bundles, was expected to be of help here. Yuan proved an arithmetic version over number fields \cite[Theorem 2.2]{Yua}, and Luo a relative version over function fields \cite[Theorem 1.1]{Luo}. In \cite[pp.~10--11]{Sed26} Sédillot expects such an inequality and the differentiability of volumes for topological adelic curves, and adds that this would achieve a major step towards the model companion. In \cite[Section~7]{LLY} it is noted that Yuan's inequality seems not to be known for general adelic curves. Sédillot and Szachniewicz have announced an arithmetic analogue of Siu's inequality in the framework of globally valued fields and adelic curves \cite{SedOx}; we know only the abstract of the talk. The proof in this paper does not use an inequality of this kind.

\subsection{A linear criterion}

Our way into the question is linear algebra. That existential closedness is connected with small vectors was seen early. In slides dated 10 January 2013, on joint work with Hrushovski, Ben Yaacov considers globally valued fields without Archimedean absolute values that are algebraically closed and satisfy a density condition called surjectivity. For these the slides state an axiom called fullness, formulated with valued vector spaces and their volumes; they state that algebraic closedness, surjectivity and fullness together characterize existential closedness for types in one variable, and Ben Yaacov states as a personal conjecture that these three conditions axiomatize the model companion in this setting \cite[slides 12 and 15--18]{Ben13M}. A seminar abstract of Szachniewicz of 2025 reports on work in progress with Czerniawska on two first-order properties, additive and multiplicative fullness, which hold in existentially closed globally valued fields, and on a strategy for a converse for extensions in one variable \cite{Sz25W}; we know this work only from the abstract. The authors of \cite{BDHS} remark that existential closedness implies the existence of small sections of certain adelic vector bundles, and that this weaker condition may be equivalent to existential closedness and is axiomatizable in any case \cite[p.~5]{BDHS}. As an example they refer to the Minkowskian line bundles of Chen and Moriwaki. An adelic line bundle on a projective variety of dimension $d$ is Minkowskian if its asymptotic first minimum, which is defined by the largest degrees of nonzero sections of its powers, is at least its arithmetic self-intersection number divided by $d+1$ and by its geometric degree \cite[Definition 5.2.27]{CMH}. The first theorem of this paper is a statement of this kind, for the simplest vector bundles: subspaces of the spaces $K^m$. It compares the heights of the vectors of a basis with the height of the subspace that they span.

\begin{definition}\label{def:S}
Let $K$ be a globally valued field with height $h$, and let $W\subset K^m$ be a subspace of dimension $r\ge1$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{Plücker height} $h_\Pl(W)$ is the height of the tuple of all $r\times r$ minors of an $m\times r$ matrix whose columns form a basis of $W$.
\item The \emph{defect} of $K$ in rank $r$ is the number
\[
\Delta_r(K)=\sup_W\ \max\Bigl(0,\ \inf_{(u_1,\dots,u_r)}\sum_{j=1}^rh(u_j)-h_\Pl(W)\Bigr)\in[0,\infty],
\]
where $W$ runs through the subspaces of dimension $r$ of $K^m$ for all $m\ge r$, and $(u_1,\dots,u_r)$ runs through the bases of $W$.
\item The field $K$ has \emph{defects of slow growth} if for every $\kappa>0$ there are infinitely many $r\ge1$ with $\Delta_r(K)\le r^{1+\kappa}$.
\item[(S)] The field $K$ satisfies (S) if there is a constant $C_K\ge0$ such that
\[
\Delta_r(K)\le C_K\,r\log(r+1)\qquad\text{for all }r\ge1 .
\]
\end{enumerate}
\end{definition}

Another basis multiplies all minors by the same factor, so $h_\Pl(W)$ is well defined. Condition (S) says that every subspace has a basis whose heights add up to the height of the subspace, up to an error of at most $C_K\,r\log(r+1)$; this bound depends on the dimension $r$ of the subspace, but not on the number $m$ of coordinates. In the other direction, the sum of the heights of a basis is never much smaller than $h_\Pl(W)$, see \eqref{eq:hadamard0}.

Condition (c) is introduced in this paper. It is the hypothesis on the defects in the proofs of Sections~\ref{sec:variation} and~\ref{sec:main}, and it is not used elsewhere. Every field with (S) has defects of slow growth, because $C_K\,r\log(r+1)\le r^{1+\kappa}$ for all large $r$. For algebraically closed fields with an element of positive height the two conditions are equivalent; this is a consequence of our results (Corollary~\ref{cor:growth}).

For a model $K$ of $\GVF_e$ we put $\rho=\hgt(2)/\log2$. This is the weight of the Archimedean absolute values, and $\rho\le e/\log2$ (Section~\ref{subsec:integrals}).

\begin{theorem}[The linear criterion]\label{thm:I}
Let $e\ge0$, and let $K$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height. The following are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item $K$ is existentially closed.
\item For every extension $L\models\GVF_e$ of $K$, every matrix $D$ over $K$ with $n$ columns and every nonzero column $b$ over $K$,
\[
\inf\{h(x):x\in K^n,\ Dx=b\}=\inf\{h(x):x\in L^n,\ Dx=b\},
\]
where the infimum of the empty set is $+\infty$.
\item $K$ satisfies \textup{(S)}.
\end{enumerate}
If these conditions hold, then $\Delta_r(K)\le\rho\,r\log r$ for all $r\ge1$.
\end{theorem}

In (2) a solution $x$ is not zero, because $b\ne0$, and $h(x)$ is its height as a point of a projective space. So (2) says that a system of linear equations does not get smaller solutions in an extension. The theorem says that this special case of existential closedness implies the general one, with polynomial equations and with several conditions on heights from above and from below. There is no restriction on the cardinality of $K$.

Two remarks on the hypotheses. An algebraically closed field with the trivial height satisfies (2) and (3) (all nonzero tuples have height $0$, and a system of linear equations over $K$ that has a solution in an extension has a solution in $K$), but it is not existentially closed (Lemma~\ref{lem:ecclosed}); so the element of positive height is needed. And (S) does not follow from the other hypotheses: in Section~\ref{sec:example} we give a countable algebraically closed globally valued field with an element of positive height for which $\Delta_2=\infty$.

\emph{Predecessors of condition} (S). This condition is not of a new kind. It follows the absolute Siegel lemma of Roy and Thunder \cite{RT} and of Zhang \cite{Zha} for $\Qbar$, see \cite[Section~3]{GR}. Gaudron and Rémond studied the subfields of $\Qbar$ over which such a lemma holds, the Siegel fields \cite{GR17}. For adelic curves Chen and Moriwaki introduced the Minkowski property and the strong Minkowski property \cite[Definitions 4.3.72 and 4.3.78]{CM20}. The strong one bounds the differences between the slopes and the successive minima of adelic vector bundles by a multiple of the logarithm of the rank \cite[Proposition 4.3.79]{CM20}. For general adelic curves these properties can fail \cite[Remark 4.3.73]{CM20}. For the standard fields we prove the bound that we need in Appendix~\ref{app:bases}. We do not claim that fullness in the sense of \cite{Ben13M} or of \cite{Sz25W}, or the condition meant in \cite[p.~5]{BDHS}, is the same as (S): fullness is formulated with valued vector spaces and volumes, for fields without Archimedean absolute values in \cite{Ben13M}, and the Minkowskian condition concerns one small section and is asymptotic, while (S) bounds the sum of the heights of a whole basis in every finite rank. What Theorem~\ref{thm:I} adds is the equivalence with existential closedness, for all formulas without quantifiers and for all algebraically closed globally valued fields with an element of positive height, and the fact that an error of the form $C_K\,r\log(r+1)$, which does not depend on the ambient dimension, is enough to realize several bounds, from above and from below, at one and the same point.

\subsection{The model companion}

The bound $\rho\,r\log r$ of Theorem~\ref{thm:I} contains no unknown constant. For $r=2^k$ it is equal to $kr\hgt(2)$. This leads to axioms.

\begin{definition}\label{def:B}
Let $k\ge0$ and $m\ge r=2^k$ be integers. A globally valued field $K$ satisfies $(\mathrm B_{k,m})$ if for every matrix $B$ over $K$ with $m-r$ rows and $r$ columns
\begin{equation}\label{eq:B}
\inf_{C\in\mathrm{GL}_r(K)}\ \sum_{j=1}^rh\bigl((XC)_j\bigr)\le h(\wedge^rX)+kr\hgt(2),\qquad X=\begin{pmatrix}I_r\\B\end{pmatrix}.
\end{equation}
Here $I_r$ is the identity matrix, $(XC)_j$ is the $j$-th column of $XC$, and $\wedge^rX$ is the tuple of all $r\times r$ minors of $X$.
\end{definition}

The columns of the matrices $XC$ are the bases of the column space of $X$, and $h(\wedge^rX)$ is its Plücker height. So $(\mathrm B_{k,m})$ is the bound $\rho\,r\log r$ for those subspaces of dimension $2^k$ of $K^m$ on which the first $2^k$ coordinates are independent.

\begin{theorem}[The model companion]\label{thm:II}
Let $e\ge0$, and let $T^*_e$ be the common theory of the members of $\cS_e$, that is, the set of all conditions $\varphi=0$, with a sentence $\varphi$, that hold in every member of $\cS_e$.
\begin{enumerate}[label=(\alph*)]
\item $T^*_e$ is the model companion of $\GVF_e$. That is, every model of one of the two theories embeds into a model of the other, and every embedding between two models of $T^*_e$ is elementary.
\item For a model $K$ of $\GVF_e$ the following are equivalent: $K$ is a model of $T^*_e$; $K$ is existentially closed; $K$ is algebraically closed, contains an element of positive height, and satisfies $(\mathrm B_{k,m})$ for all $k\ge0$ and $m\ge2^k$.
\item The three properties at the end of \textup{(b)} are expressed by an explicit list of sentences (Proposition~\textup{\ref{prop:sentences}}). Together with $\GVF_e$ they axiomatize $T^*_e$.
\end{enumerate}
\end{theorem}

Only the inequality \eqref{eq:B} from one side is needed, and the axioms quantify over the bases of each subspace. So no constant such as $C_K$ has to be added to the language.

We searched for other proofs of Conjecture~\ref{conj:main}, for the equivalences of Theorem~\ref{thm:I} and for axioms as in Theorem~\ref{thm:II} on 28 December 2026, on arXiv and with web search engines. We found the predecessors named above, but none of these three. In \cite{Ben13M} the axiomatization is stated as a conjecture, and the statement for types in one variable as a theorem, for which slides 19 and 20 give the idea of a proof in one direction; we know no published proof of it. This search was not exhaustive.

\subsection{Consequences}

Sections~\ref{sec:main} and~\ref{sec:applications} contain consequences of the two theorems and of their proofs. We name four.
\begin{itemize}
\item For an algebraically closed model $K$ with an element of positive height, existential closedness can be read off from the growth of the defects: $K$ is existentially closed if and only if for every $\kappa>0$ there are infinitely many $r$ with $\Delta_r(K)\le r^{1+\kappa}$ (Corollary~\ref{cor:growth}). So for these fields there is a gap: the defects are at most $\rho\,r\log r$ for all $r$, or they grow faster than $r^{1+\kappa}$ for some $\kappa>0$.
\item A countable algebraically closed model with an element of positive height is existentially closed if and only if, for every projective embedding of a variety, the essential minimum of the height of points is the smallest value of the heights that extend the height of $K$ to the function field. This number is then an infimum of normalized arithmetic intersection numbers (Corollary~\ref{cor:essmin}).
\item The completions of $T^*_e$ are given by the characteristic and by the height of $2$ (Corollary~\ref{cor:completions}).
\item The value of a sentence in $Q_a$ tends to its value in $F_0$ as $a\to0$, and so does its value in $F_p$ as $p\to\infty$. If $\alpha$ runs through algebraic numbers whose Weil heights tend to infinity, and the height of $\Qbar$ is rescaled so that $\alpha$ has height one, then the values of formulas at $\alpha$ tend to their values at the element $t$ of $F_0$ (Corollary~\ref{cor:limits}).
\end{itemize}

\subsection{The idea of the proof}\label{subsec:idea}

The implications (1)$\Rightarrow$(2)$\Rightarrow$(3) of Theorem~\ref{thm:I} are short, once (S) is known for the standard fields with the error $\rho\,r\log r$. For number fields this follows from Zhang's theorem on successive minima in the form of Gaudron and Rémond \cite[Théorème 3.1]{GR}, and for function fields from the theorem of Riemann and Roch (Appendix~\ref{app:bases}). The work lies in (3)$\Rightarrow$(1). Suppose that a tuple $z$ in an extension of $K$ satisfies a system of equations and conditions on heights. We want a solution in $K$. There are three steps.

\emph{Step 1: from many conditions to one upper bound.} The system asks for a point at which several heights $h(a_1),\dots,h(a_p)$ lie in given intervals. We compare each $a_j$ with a tuple $c_j$ of elements of $K$ of almost the same height. A matrix $M_j$ that maps the monomials of degree $n$ in $a_j$ to a multiple of the $n$-th powers of $c_j$ gives the inequality $nh(c_j)\le nh(a_j)+h(M_j)$ up to a constant, and this inequality survives every specialization. Condition (S), in a large extension, provides matrices for which it is almost an equality. Then an upper bound for the height of the single tuple that consists of all products of the entries of the $a_j$ and the $M_j$ controls all heights $h(a_j)$ from both sides (Section~\ref{sec:matrix}). So it suffices to prove the following property (U) of $K$: for every variety $X$ over $K$, every height $\ell$ on its function field that extends the height of $K$, and every tuple $B$ of rational functions there are points $x\in X(K)$, outside any given proper closed subset, with $h(B(x))<\ell(B)+\eps$.

\emph{Step 2: from an intersection number to a point.} Let $d$ be the dimension of $X$, and let $A$ be a projective embedding of a variety that is birational to $X$. The normalized arithmetic intersection number
\[
h_A(B)=\frac{A^dB}{\deg(A^d)}
\]
bounds an average of heights of points: if $X$ is cut by $d$ suitable hypersurfaces, then the average of the heights $h(B(x))$ over the points $x$ of the intersection is at most $h_A(B)+\eps$. So some point has a height of at most $h_A(B)+\eps$ (Section~\ref{sec:heights}). Since only one height has to be bounded, and only from above, one point of the intersection is enough. It remains to find, for given $\ell$, an embedding $A$ with $h_A(B)\le\ell(B)+\eps$.

\emph{Step 3: variation by constants.} We choose $A$ so that $A^{d+1}/(\ell(A)+\eta)^{d+1}$ is almost maximal, for a small number $\eta>0$, among the embeddings that are dominated, in a geometric sense, by a fixed embedding $H$. At a maximum the derivatives in all admissible directions are at most zero. The direction $+B$ is admissible and bounds the numerator $A^dB$ from above. To bound the denominator $\deg(A^d)$ from below, we must also move in a negative direction, and here lies the difficulty of earlier approaches: $A-tB$ need not be an embedding, and a lower bound for its sections would be an inequality of Siu type. The point of the present proof is that it suffices to move in the direction $-c$ of a \emph{constant} tuple $c$ with $h(c)>0$. Subtracting a constant does not change the line bundle or its space of sections; it only lowers the weights of all sections by the same amount. So the Hilbert--Samuel formula for $A$ itself gives the sections of large weight, condition (S) gives a basis of them, and these define a new embedding $P$ that is dominated by $A$ and has at least the self-intersection number and at most the height that $A-c$ should have, up to small errors (Lemma~\ref{lem:reembed}). This is the hardest step of the paper.

Countability of $K$ is used in Steps~2 and~3, where heights are integrals over absolute values. The general case follows by passing to a countable subfield whose defects are not larger (Section~\ref{sec:main}).

\subsection{What we do not treat}

Two matters lie outside this paper.

\emph{Finitely many ranks.} The axioms of Theorem~\ref{thm:II} bound the defects $\Delta_r$ for all powers of two $r=2^k$. The proof of Theorem~\ref{thm:I} needs less: a bound $\Delta_r(K)\le r^{1+\kappa}$ along an unbounded sequence of ranks, for every $\kappa>0$ (Corollary~\ref{cor:growth}). Whether bounds for finitely many ranks suffice is not treated here.

\emph{Stability.} Which completions of the model companion are stable is not treated here either. The completions themselves are described in Corollary~\ref{cor:completions}.

\subsection{Organization}

The parts of the paper depend on each other as follows.
\begin{itemize}
\item Section~\ref{sec:logic} recalls heights as integrals, the logic and the standard fields. It embeds every model of $\GVF_e$ into an algebraically closed one with $\Delta_r\le\rho\,r\log r$ (Proposition~\ref{prop:big}), and proves (1)$\Rightarrow$(2)$\Rightarrow$(3) of Theorem~\ref{thm:I} (Proposition~\ref{prop:easy}). It uses \cite{BDHS,BH,Sz} and Appendix~\ref{app:bases}.
\item Section~\ref{sec:matrix} contains the auxiliary matrices and reduces existential closedness to property (U) (Proposition~\ref{prop:UtoEC}). It uses Proposition~\ref{prop:big}.
\item Section~\ref{sec:heights} defines the metrics, their intersection numbers and the heights $h_A$, and finds a point below the average (Proposition~\ref{prop:point}). It uses the theory of \cite{CMI}.
\item Section~\ref{sec:variation} is the variation by constants. It proves (U) from a bound for the defects (Theorem~\ref{thm:U}). It uses Section~\ref{sec:heights}, Proposition~\ref{prop:F} and \cite{CMH}.
\item Section~\ref{sec:main} proves Theorems~\ref{thm:I} and~\ref{thm:II} and Corollary~\ref{cor:growth}.
\item Section~\ref{sec:applications} contains the applications to heights of points, to completions and to limits.
\item Section~\ref{sec:example} gives a field for which (S) fails. It uses only Section~\ref{sec:logic}.
\end{itemize}
Appendix~\ref{app:bases} proves the bound for the defects of the standard fields. Appendix~\ref{app:sentences} writes the axioms as sentences. Appendix~\ref{app:external} lists the results of other authors that we use without proof, with the places where they are used. A reader who is mainly interested in the logic can take Theorem~\ref{thm:U} for granted and read Sections~\ref{sec:logic}, \ref{sec:matrix} and~\ref{sec:main}.

\subsection{Conventions}

Varieties are integral, separated and of finite type over a field; a projective variety is a variety with a closed embedding into a projective space. If $K$ is algebraically closed, then every nonempty open subset of a variety over $K$ contains a $K$-point, by the Nullstellensatz. We write $N=d+1$ when $d$ is the dimension of the variety under consideration. A height applied to several tuples, as in $h(a,\lambda b)$, is applied to their concatenation, and the height of a matrix is the height of the tuple of its entries. For a tuple $x$ and an integer $n\ge1$ we write $x^{[n]}$ for the tuple of the $n$-th powers of the entries of $x$. We write $z_+=\max(z,0)$ for a real number $z$. Theorems of papers with an arXiv number are cited as they are numbered in the version that is given in the bibliography. Tags such as 0B5T refer to the Stacks project \cite{Sta}.

The following notation is used in several sections. The integral $\int$ without a measure is taken over a family of absolute values that represents the height, $L_v(x)=\max_{x_i\ne0}\log\abs{x_i}_v$ for a nonzero tuple $x$, and $\chi_v$ is $1$ or $0$ depending on whether $v$ is Archimedean (Section~\ref{subsec:integrals}). Products such as $A^dB$ are arithmetic intersection numbers, $\deg(A^d)$ is a geometric one, and $D_A=\deg(A^d)$ (Section~\ref{subsec:intersection}). The weight $\wt(s)$ of a section and the number $\Phi(V)$ of a space of sections are defined in Section~\ref{sec:variation}.

\section{Heights, the logic, and the standard fields}\label{sec:logic}

This section collects what we need about heights and about the logic, and proves the easy implications of Theorem~\ref{thm:I}. We first recall that a height on a countable field is an integral of local terms, and fix the rules for estimates place by place (Section~\ref{subsec:integrals}). Then we recall the logic and the notion of existential closedness (Section~\ref{subsec:logic}), and prove three elementary facts on Plücker heights and defects (Section~\ref{subsec:plucker}). The standard fields enter in Section~\ref{subsec:standard}: every model of $\GVF_e$ embeds into an algebraically closed model in which every subspace of dimension $r$ has defect at most $\rho\,r\log r$ (Proposition~\ref{prop:big}). With this extension at hand, the implications (1)$\Rightarrow$(2)$\Rightarrow$(3) of Theorem~\ref{thm:I} take half a page (Proposition~\ref{prop:easy}).

\subsection{Heights as integrals}\label{subsec:integrals}

An absolute value is called trivial if its only values are $0$ and $1$.

\begin{fact}[{\cite[Theorem 7.7, Corollary 7.11 and Remark 5.15]{BDHS}}]\label{fact:repr}
Let $K$ be a countable globally valued field with height $h$. There are a measure space $(\Omega,\nu)$ and a family of nontrivial absolute values $\abs{\cdot}_v$ on $K$, for $v\in\Omega$, such that the following holds. For every $c\in K^\times$ the function $L_v(c)=\log\abs c_v$ of $v$ is integrable, and its integral is $0$. For every nonzero tuple $x$ of elements of $K$
\begin{equation}\label{eq:repr}
h(x)=\int_\Omega\max_{x_i\ne0}L_v(x_i)\,d\nu(v).
\end{equation}
If $\abs\cdot_v$ is Archimedean, then it is the restriction of the usual absolute value of $\C$ under an embedding of $K$ into $\C$.
\end{fact}

In \cite{BDHS} the measure lives on the set of all absolute values. The trivial absolute value contributes nothing to \eqref{eq:repr}, so we leave it out. The normalization of the Archimedean absolute values is \cite[Remark 5.15]{BDHS} together with Ostrowski's theorem.

Whenever we work over a countable globally valued field, we fix such a family. We write $\int f$ or $\int f(v)$ for the integral of $f$ over $\Omega$ with respect to $\nu$. We also extend the notation to nonzero tuples by
\[
L_v(x)=\max_{x_i\ne0}L_v(x_i),
\]
so that $h(x)=\int L_v(x)$. By definition $L_v(x\otimes y)=L_v(x)+L_v(y)$, and $L_v(\lambda x)=L_v(\lambda)+L_v(x)$ for $\lambda\in K^\times$. Hence $h(\lambda x)=h(x)$. Repeated entries and zero entries do not change $h(x)$, and $h(x)\ge0$ for every nonzero tuple $x$, because $h(x)\ge h(x_i)=0$ if $x_i\ne0$.

\emph{The Archimedean part.} Let $\chi_v=1$ if $\abs\cdot_v$ is Archimedean, and $\chi_v=0$ otherwise. We put $\rho=\int\chi_v$. Since $h(1,2)=\int\max(0,L_v(2))$, where the entry $2$ is left out if the characteristic is $2$, and since $\max(0,L_v(2))=\chi_v\log2$, we have
\begin{equation}\label{eq:rho}
\rho=\frac{\hgt(2)}{\log2}.
\end{equation}
For two tuples of the same length the entries of $x+y$ have absolute value at most $2^{\chi_v}$ times the largest absolute value of an entry of $(x,y)$. So axiom (v) of Definition~\ref{def:height} holds with $\hgt(2)$ in place of $e$. In the other direction, axiom (v) for $(1,2)=(1,1)+(0,1)$ gives $\hgt(2)\le h(1,1,0,1)+e=e$. Hence the models of $\GVF_e$ are the globally valued fields with $\hgt(2)\le e$, and in them $\rho\le e/\log2$. An extension of globally valued fields has the same number $\rho$. All this holds for uncountable fields as well, if $\rho$ is defined by \eqref{eq:rho}, because every finite tuple lies in a countable subfield.

\emph{Local estimates.} Many inequalities between the heights of finitely many tuples will be proved place by place, by an inequality between the functions $L_v$ that is then integrated. If the field is not countable, we first pass to a countable subfield that contains all elements in question, with the induced height, and choose a family of absolute values for this subfield. We will not repeat this. Three examples, which we use often, are the following. For a nonzero tuple $x$ and $n\ge1$ we have $L_v(x^{[n]})=nL_v(x)$, hence
\begin{equation}\label{eq:power}
h(x^{[n]})=n\,h(x).
\end{equation}
The height of a tuple does not change when some of its entries are multiplied by $-1$. And if $M$ is a matrix with $r$ columns and $b\in K^r$ is a column such that $Mb\ne0$, then every entry of $Mb$ is a sum of $r$ products, so $L_v(Mb)\le L_v(M)+L_v(b)+\chi_v\log r$ and
\begin{equation}\label{eq:matvec}
h(Mb)\le h(M)+h(b)+\rho\log r .
\end{equation}

\emph{Density of heights.} If $K$ is algebraically closed and contains an element $c$ of positive height, then the numbers $\hgt(\gamma)$ with $\gamma\in K^\times$ are dense in $[0,\infty)$. Indeed, if $\gamma^n=c^m$ with positive integers $m,n$, then $n\hgt(\gamma)=m\hgt(c)$ by \eqref{eq:power} for the tuples $(1,\gamma)$ and $(1,c)$.

\subsection{Unbounded continuous logic}\label{subsec:logic}

We recall the logic that we use from \cite[Section 11]{BDHS}; it goes back to \cite{Ben08}.

\emph{Formulas.} The language has the function symbols $+$ and $\cdot$, the constants $0$ and $1$, and for every $n\ge1$ a predicate symbol for the height of $n$-tuples. In a globally valued field we give the height of the tuple $(0,\dots,0)$ the value $-1$ instead of $-\infty$, because all values must be real numbers. There are two kinds of atomic formulas: $h(p_1(x),\dots,p_n(x))$, where the $p_i$ are polynomials with nonnegative integer coefficients in a tuple $x$ of variables, and equations $p(x)=q(x)$, with value $0$ if the equation holds and value $1$ if it does not hold. From formulas $\varphi_1,\dots,\varphi_n$ we form new ones in two ways. If $w\colon\R^n\to\R$ is continuous, then $w(\varphi_1,\dots,\varphi_n)$ is a formula. If $f\colon[0,\infty)\to\R$ is a continuous function with compact support, then
\[
\sup_x f(\hgt(x))\,\varphi(x,y)\qquad\text{and}\qquad\inf_x f(\hgt(x))\,\varphi(x,y)
\]
are formulas in the variables $y$; here $\hgt(x)$ is the maximum of the numbers $\hgt(x_j)$, a supremum with negative value is replaced by $0$, and so is an infimum with positive value. So a quantifier sees only elements of bounded height. A \emph{sentence} $\sigma$ is a formula without free variables. It has a real value $\sigma^F$ in every globally valued field $F$. A \emph{theory} is a set of conditions $\sigma=0$ with sentences $\sigma$, and the \emph{common theory} of a class of globally valued fields consists of all conditions $\sigma=0$ that hold in all its members. By \cite[Definition 11.8]{BDHS} the globally valued fields with Archimedean error at most $e$ are the models of a theory $\GVF_e$.

\emph{Ultraproducts.} Let $(F_i)_{i\in I}$ be a family of models of $\GVF_e$, and let $\cD$ be an ultrafilter on $I$. A statement holds \emph{for almost all $i$} if the set of all $i$ for which it holds belongs to $\cD$. We write $\lim_\cD$ for limits of bounded families of real numbers along $\cD$. The \emph{ultraproduct} $\prod_\cD F_i$ consists of the classes $[c_i]$ of families $(c_i)$ with $c_i\in F_i$ and $\sup_i\hgt(c_i)<\infty$, where two families are identified if they agree for almost all $i$. The field operations are defined componentwise, and heights of tuples are limits of the heights of the components along $\cD$. By the theorem of Łoś in the form of \cite[Theorem 11.10]{BDHS}, the value of a formula in the ultraproduct is the limit of its values in the factors along $\cD$. So the ultraproduct of models of a theory is again a model of this theory. If all $F_i$ are equal to $F$, it is called an \emph{ultrapower} of $F$. We point out that only families of bounded height are admitted. In general an ultraproduct in this sense is smaller than the ultraproduct of the fields $F_i$ in the sense of first-order logic.

\emph{Existential closedness.} Let $K$ be a globally valued field. A \emph{finite system of conditions} over $K$ in variables $x=(x_1,\dots,x_n)$ consists of finitely many equations $p(x)=0$ and inequations $q(x)\ne0$, with polynomials $p,q$ over $K$, and of finitely many conditions
\[
\alpha<h(p_1(x),\dots,p_k(x))<\beta
\]
with real numbers $\alpha<\beta$ and polynomials $p_1,\dots,p_k$ over $K$, where one of the inequations of the system is $p_j(x)\ne0$ for some $j$.

\begin{lemma}\label{lem:finite}
Let $K\subset L$ be an extension of models of $\GVF_e$. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item Every finite system of conditions over $K$ that has a solution in $L$ has a solution in $K$.
\item $K$ is existentially closed in $L$ in the sense of \cite[Definition 12.1]{BDHS}: if $\varphi(x)$ is a formula without quantifiers, with parameters in $K$, and $z$ is a tuple in $L$ with $\varphi(z)=0$ and $\hgt(z)\le r$, then for every $\eps>0$ there is a tuple $z'$ in $K$ with $\abs{\varphi(z')}\le\eps$ and $\hgt(z')\le r+\eps$.
\item There is an embedding over $K$ of $L$ into an ultrapower of $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
The equivalence of (b) and (c) is \cite[Lemma 12.2]{BDHS}. For (c)$\Rightarrow$(a) let $z=[z_i]$ be a solution in an ultrapower of $K$. Then $z_i$ is a solution in $K$ for almost all $i$. For (a)$\Rightarrow$(b) we note that $\varphi$ is a continuous function of finitely many atomic formulas. Consider the following system over $K$. For every equation that occurs in $\varphi$ it contains this equation or the corresponding inequation, depending on which of them holds at $z$. For every height of a tuple of polynomials that occurs in $\varphi$, and for the heights $h(1,x_j)$ of the variables, it contains the following: if all entries vanish at $z$, the corresponding equations; and otherwise the inequation for one entry that does not vanish at $z$, and the condition that the height differs from its value at $z$ by less than $\delta$. The tuple $z$ solves this system. If $\delta>0$ is small enough, then every solution $z'$ in $K$ satisfies (b).
\end{proof}

If the statements of the lemma hold, we say that $K$ is \emph{existentially closed in $L$}. So a model of $\GVF_e$ is existentially closed if and only if it is existentially closed in all its extensions that are models of $\GVF_e$.

\begin{lemma}\label{lem:ecclosed}
An existentially closed model $K$ of $\GVF_e$ is algebraically closed and contains an element of positive height.
\end{lemma}

\begin{proof}
The height of $K$ extends to a height on an algebraic closure of $K$ with the same value of $\hgt(2)$. For Galois extensions this is \cite[Proposition 10.5]{BDHS} and the remark after its proof. In characteristic $p>0$ we extend further to the purely inseparable part by $h(x)=p^{-j}h(x_1^{p^j},\dots,x_n^{p^j})$ for large $j$. So a polynomial over $K$ of positive degree has a zero in an extension of $K$, and hence in $K$. Now suppose that all elements of $K$ have height $0$. Then the height of $K$ is trivial on all nonzero tuples, since $h(1,c_2,\dots,c_n)\le\sum_j\hgt(c_j)$. By \cite[Lemma 10.1]{BDHS} the field $K(t)$ has a global height that is trivial on $K$ and satisfies $\hgt(t)=1$. The condition $\frac12<h(1,x)<2$ has a solution in $K(t)$ but not in $K$, a contradiction.
\end{proof}

We use the following facts about model companions.

\begin{fact}[{\cite[Lemmas 12.4 and 12.6]{BDHS}}]\label{fact:companion}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $T$ be a theory. Every embedding between models of $T$ is elementary if and only if every model of $T$ is existentially closed in all its extensions that are models of $T$.
\item If $\GVF_e$ has a model companion, then the models of the model companion are exactly the existentially closed models of $\GVF_e$.
\end{enumerate}
\end{fact}

For (b) one uses that the union of a chain of models of $\GVF_e$ is a model of $\GVF_e$.

\subsection{Plücker heights and defects}\label{subsec:plucker}

Let $K$ be a globally valued field. We prove three elementary facts about the notions of Definition~\ref{def:S}: a lower bound for the heights of a basis, a formula for the Plücker height of a kernel, and the monotonicity of the defects $\Delta_r(K)$ in $r$. A permutation of the coordinates of $K^m$ changes neither the heights of vectors nor the Plücker heights of subspaces, so it does not change defects.

\begin{lemma}\label{lem:plucker}
Let $W\subset K^m$ be a subspace of dimension $r\ge1$.
\begin{enumerate}[label=(\alph*)]
\item For every basis $u_1,\dots,u_r$ of $W$
\begin{equation}\label{eq:hadamard0}
h_\Pl(W)\le\sum_{j=1}^rh(u_j)+\rho\log(r!).
\end{equation}
\item Let $r<m$, and let $E$ be a matrix over $K$ with $m-r$ rows, $m$ columns and rank $m-r$ whose kernel is $W$. Then the minors of size $m-r$ of $E$ are, up to signs and one common nonzero factor, the minors of size $r$ of a matrix whose columns form a basis of $W$, taken at the complementary sets of indices. In particular $h_\Pl(W)$ is the height of the tuple of all minors of size $m-r$ of $E$.
\item $\Delta_r(K)\le\Delta_R(K)$ for all integers $1\le r\le R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A minor of size $r$ of the matrix with the columns $u_1,\dots,u_r$ is a sum of $r!$ products, each of which contains one entry of every $u_j$. So its absolute value at $v$ is at most $(r!)^{\chi_v}\prod_j\max_i\abs{u_{ij}}_v$. We take logarithms and integrate.

(b) After a permutation of the coordinates $W$ has a basis matrix of the form $\binom{I_r}{Y}$ with a matrix $Y$ with $m-r$ rows. Then $W$ is the set of all $x=(x',x'')$ with $x''=Yx'$, that is, the kernel of $E_0=(-Y\ \ I_{m-r})$. Every matrix $E$ as in (b) has the same row space as $E_0$, so $E=gE_0$ with an invertible matrix $g$, and its minors are those of $E_0$ times $\det g$. Now let $J\subset\{1,\dots,m\}$ have $r$ elements, and let $I=\{1,\dots,r\}$. The minor of $\binom{I_r}{Y}$ with the rows in $J$ is, up to sign, the minor of $Y$ with the rows in $J\setminus I$ and the columns in $I\setminus J$: expand along the rows of the identity matrix. The minor of $E_0$ with the columns outside $J$ is, up to sign, the same minor of $Y$: expand along the columns of the identity matrix. This proves the claim, and (b) follows.

(c) Let $W\subset K^m$ have dimension $r$, and let $\eps>0$. We may assume $\Delta_R(K)<\infty$. Put $W'=W\oplus K^{R-r}\subset K^{m+R-r}$. If the columns of $Y$ form a basis of $W$, then the columns of the block matrix with the diagonal blocks $Y$ and $I_{R-r}$ form a basis of $W'$. A minor of size $R$ of this matrix is zero unless it contains all of the last $R-r$ rows, and then it is, up to sign, a minor of size $r$ of $Y$. Hence $h_\Pl(W')=h_\Pl(W)$. There is a basis $u_1',\dots,u_R'$ of $W'$ with $\sum_jh(u_j')\le h_\Pl(W)+\Delta_R(K)+\eps$. The projections of the $u_j'$ to $K^m$ span $W$, so $r$ of them form a basis $u_1,\dots,u_r$ of $W$. A nonzero projection of a vector has at most the height of the vector, by axiom (iv), and the heights of the vectors that we leave out are nonnegative. So $\sum_jh(u_j)\le h_\Pl(W)+\Delta_R(K)+\eps$.
\end{proof}

By (a) the infimum in Definition~\ref{def:S}(b) is at least $h_\Pl(W)-\rho\log(r!)$. For $r=1$ a basis of $W$ is one vector $u$, and $h(u)=h_\Pl(W)$; so $\Delta_1(K)=0$ for every globally valued field.

\begin{lemma}\label{lem:transfer}
Let $(K_i)_{i\in I}$ be a family of models of $\GVF_e$, and let $\rho_i=\hgt(2)/\log2$ in $K_i$. If $\Delta_r(K_i)\le\rho_i\,r\log r$ for all $i$ and all $r\ge1$, then every ultraproduct $U$ of the $K_i$ satisfies $\Delta_r(U)\le\rho\,r\log r$ for all $r\ge1$, where $\rho=\hgt(2)/\log2$ in $U$.
\end{lemma}

\begin{proof}
The point is that the vectors of a basis of small height can be normalized so that their entries have bounded height. Let $U=\prod_\cD K_i$, let $W\subset U^m$ be a subspace of dimension $r$, given by a matrix with $r$ columns in $U^m$ that form a basis, and let $\eps>0$. We choose representatives of the entries of this matrix in the $K_i$. A minor of size $r$ that is not zero in $U$ is not zero for almost all $i$. So for almost all $i$ the representatives give a subspace $W_i\subset K_i^m$ of dimension $r$, and $h_\Pl(W)=\lim_\cD h_\Pl(W_i)$. By assumption there is a basis $u_{i,1},\dots,u_{i,r}$ of $W_i$ with $\sum_jh(u_{i,j})\le h_\Pl(W_i)+\rho_i\,r\log r+\eps$. We multiply every $u_{i,j}$ by a scalar so that its first nonzero entry is $1$. Then the height of every entry is at most $h(u_{i,j})$, and this is bounded for almost all $i$. For the remaining $i$ we put $u_{i,j}=0$. So the $u_{i,j}$ define vectors $u_1,\dots,u_r\in U^m$. That $u_1,\dots,u_r$ are linearly independent and lie in $W$ is expressed by minors, so it holds in $U$. Since $\rho=\lim_\cD\rho_i$, we get $\sum_jh(u_j)\le h_\Pl(W)+\rho\,r\log r+\eps$.
\end{proof}

\subsection{The standard fields}\label{subsec:standard}

We need two properties of the standard fields. The first is their existential closedness, which is due to Ben Yaacov and Hrushovski and to Szachniewicz. The second is a bound for their defects.

\begin{fact}[Ben Yaacov--Hrushovski, Szachniewicz]\label{fact:ec}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $k$ be an algebraically closed field and let $r>0$. The algebraic closure of $k(t)$ with the height that is trivial on $k$ and satisfies $\hgt(t)=r$ is an existentially closed model of $\GVF_e$ for every $e\ge0$ \cite[Theorem 2.1]{BH}.
\item If $a>0$ and $a\log2\le e$, then $Q_a$ is an existentially closed model of $\GVF_e$ \cite[Theorem 3.2.15]{Sz}.
\end{enumerate}
In particular all members of $\cS_e$ and the field $F_0$ are existentially closed models of $\GVF_e$.
\end{fact}

In \cite{BH} all absolute values are non-Archimedean. This is no restriction in (a), since every extension of the field in (a) has $\hgt(2)=0$. In \cite{Sz} the theorem is stated for $a=1$. The general case follows, because all heights of an extension can be multiplied by $1/a$. A solution of a finite system generates a countable extension of a countable subfield over which the system is defined, and in (a) this subfield can be taken as the algebraic closure of $k_0(t)$ for a countable algebraically closed subfield $k_0$ of $k$; so it suffices to apply the theorems to countable fields. In both papers the conditions concern integrals of tropical functions of the valuations $-\log\abs\cdot_v$ of finitely many elements. The heights of tuples are integrals of this form. A finite system of conditions in the sense above becomes a system of this form when one adds, for every entry of the tuples in question, the equation or the inequation that says whether it vanishes at the given solution; so both theorems give statement (a) of Lemma~\ref{lem:finite}, and hence existential closedness in the sense of \cite[Definition 12.1]{BDHS}.

\begin{proposition}\label{prop:standard}
Every standard field $K\in\cS_e$ satisfies $\Delta_r(K)\le\rho\,r\log r$ for all $r\ge1$. In particular it satisfies \textup{(S)} with $C_K=\rho$. For the fields $F_p$ this means $\Delta_r(F_p)=0$.
\end{proposition}

The proof is in Appendix~\ref{app:bases}. For the fields $Q_a$ it rests on Zhang's theorem on successive minima, and for the fields $F_p$ on the theorem of Riemann and Roch. The essential point is that the error does not depend on the ambient dimension $m$, nor on the number field or the curve over which the subspace is defined.

Existential closedness of the standard fields has the following consequence for all models. It is a variant of \cite[Corollary 12.8]{BDHS} that keeps track of the error $e$.

\begin{lemma}\label{lem:embedding}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $M$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height. If $\hgt(2)>0$, then the algebraic closure of $\Q$ in $M$ is $Q_a$ with $a=\hgt(2)/\log2$, and $Q_a\in\cS_e$. If $\hgt(2)=0$, then some ultrapower of $M$ contains $F_p$ if $M$ has characteristic $p>0$, and $F_0$ if $M$ has characteristic $0$.
\item Let $\cD$ be a nonprincipal ultrafilter on the set of all primes. Then $F_0$ embeds into $\prod_\cD F_p$.
\item Every model of $\GVF_e$ embeds into an ultraproduct of members of $\cS_e$, or into an ultrapower of such an ultraproduct. In particular it embeds into a model of $T^*_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note that an ultraproduct $U$ of algebraically closed globally valued fields is algebraically closed. For a zero $z$ of a polynomial $z^m+\sum_{j<m}a_jz^j$ over a globally valued field we have
\begin{equation}\label{eq:rootbound}
\hgt(z)\le h(1,a_0,\dots,a_{m-1})+\rho\log m .
\end{equation}
Indeed, if $\abs z_v>1$, then $\abs z_v^m\le m^{\chi_v}\max_j\abs{a_j}_v\,\abs z_v^{m-1}$, and we integrate the logarithm of $\max(1,\abs z_v)\le m^{\chi_v}\max(1,\abs{a_0}_v,\dots,\abs{a_{m-1}}_v)$. So the zeros in the factors form a family of bounded height and give a zero in $U$.

(a) If $\hgt(2)>0$, then the characteristic of $M$ is $0$. A number field has only one global height with a given value of $\hgt(2)$ \cite[Lemma 10.2]{BDHS}. Hence the algebraic closure of $\Q$ in $M$ is $Q_a$, and $a\log2=\hgt(2)\le e$.

Now let $\hgt(2)=0$, and let $k$ be the algebraic closure of the prime field in $M$. The height is trivial on $k$. In characteristic $p$ all elements of $k^\times$ are roots of unity, and $\hgt(c^n)=n\hgt(c)$. In characteristic $0$ we use the uniqueness that was just mentioned. Since $M$ is algebraically closed, the powers of an element of positive height with positive rational exponents have dense heights in $[0,\infty)$. So some ultrapower $M^*$ of $M$, which is again algebraically closed, contains an element $t'$ of height $1$. It is transcendental over $k$. The function field of a curve over $k$ has only one global height that is trivial on $k$ and has a given value at a given transcendental element \cite[Lemma 10.1]{BDHS}. We apply this to all finite extensions of $k(t')$. It follows that the algebraic closure of $k(t')$ in $M^*$ is isomorphic to $F_p$ or $F_0$, with $t'$ corresponding to $t$.

(b) The field $\prod_\cD F_p$ is algebraically closed, as we have just seen. It has characteristic $0$, the height of $2$ is $0$, and the class of the elements $t\in F_p$ has height $1$. As in (a) it follows that it contains $F_0$.

(c) Let $M$ be a model of $\GVF_e$. If all elements of $M$ have height $0$, we replace $M$ by $M(t)$ with $\hgt(t)=1$, as in the proof of Lemma~\ref{lem:ecclosed}. Then we replace $M$ by its algebraic closure. So we may assume that $M$ is algebraically closed and contains an element of positive height; the value of $\hgt(2)$ has not changed. By (a) the field $M$ or an ultrapower $M^*$ of $M$ contains a field $S$ that is a member of $\cS_e$ or is equal to $F_0$. By Fact~\ref{fact:ec} and Lemma~\ref{lem:finite} it embeds into an ultrapower of $S$. If $S=F_0$, we use (b) and embed the ultrapower of $F_0$ into an ultrapower of $\prod_\cD F_p$. By the theorem of Łoś all ultraproducts of members of $\cS_e$, and their ultrapowers, are models of $T^*_e$.
\end{proof}

\begin{proposition}\label{prop:big}
Every model $M$ of $\GVF_e$ embeds into a model $U$ of $\GVF_e$ with the following properties: $U$ is algebraically closed, it contains an element of positive height, and $\Delta_r(U)\le\rho\,r\log r$ for all $r\ge1$, where $\rho=\hgt(2)/\log2$ in $M$. One can take for $U$ an ultraproduct of members of $\cS_e$ or an ultrapower of such an ultraproduct.
\end{proposition}

\begin{proof}
Let $U$ be as in Lemma~\ref{lem:embedding}(c). It is algebraically closed by the remark at the beginning of the proof of that lemma. Every standard field contains an element whose height lies in $[1,2]$, and so does $U$. The bound for the defects follows from Proposition~\ref{prop:standard} and Lemma~\ref{lem:transfer}, which we apply once or twice. The number $\rho$ is the same in $M$ and in $U$.
\end{proof}

We point out that this proof uses the existential closedness of the single standard fields, but not of their ultraproducts. That ultraproducts of standard fields are existentially closed will be a consequence of Theorem~\ref{thm:II}.

\subsection{The easy implications}

\begin{proposition}\label{prop:easy}
Let $K$ be a model of $\GVF_e$. Then \textup{(1)} implies \textup{(2)} in Theorem~\textup{\ref{thm:I}}, and \textup{(2)} implies that $\Delta_r(K)\le\rho\,r\log r$ for all $r\ge1$. In particular \textup{(2)} implies \textup{(3)}.
\end{proposition}

\begin{proof}
(1)$\Rightarrow$(2). Let $L$, $D$ and $b$ be as in (2). A solution in $K$ is a solution in $L$, so the infimum over $L$ is at most the infimum over $K$. Conversely let $x\in L^n$ be a solution, let $\beta>h(x)$, and let $x_j\ne0$. The equations $Dx=b$, the inequation $x_j\ne0$ and the condition $-1<h(x)<\beta$ form a finite system of conditions over $K$. It has a solution in $L$, hence one in $K$. So the infimum over $K$ is at most $\beta$.

(2)$\Rightarrow$(3). The idea is to take a good basis in the extension $U$ of Proposition~\ref{prop:big} and to bring its vectors back to $K$ one after the other; each vector is brought back as a solution of a system of linear equations with a nonzero right side.

Let $W\subset K^m$ be a subspace of dimension $r$, and let $\eps>0$. We write $W$ as the kernel of a matrix $D$ over $K$. Let $U\supset K$ be as in Proposition~\ref{prop:big}. The kernel $W_U$ of $D$ in $U^m$ is spanned by $W$, so it has dimension $r$ and the same Plücker height. Hence there is a basis $v_1,\dots,v_r$ of $W_U$ with
\[
\sum_{j=1}^rh(v_j)\le h_\Pl(W)+\rho\,r\log r+\eps ,
\]
and we may assume $h(v_1)\le\dots\le h(v_r)$. We construct linearly independent vectors $u_1,\dots,u_r\in W$ with $h(u_j)<h(v_j)+\eps/r$ by induction on $j$. Suppose that $u_1,\dots,u_{j-1}$ are constructed, and let $W'\subset W$ be their span over $K$. The vectors $v_1,\dots,v_j$ are linearly independent over $U$, and the span of $W'$ over $U$ has dimension $j-1$. So there is $i\le j$ such that $v_i$ does not lie in this span. The linear forms on $U^m$ that vanish on $W'$ are spanned by those with coefficients in $K$. Hence there is a linear form $f$ with coefficients in $K$ that vanishes on $W'$ and satisfies $f(v_i)\ne0$. The system
\[
Dx=0,\qquad f(x)=1
\]
has coefficients in $K$ and a nonzero right side, and $v_i/f(v_i)$ is a solution in $U^m$ of height $h(v_i)\le h(v_j)$. By (2) there is a solution $u_j\in K^m$ with $h(u_j)<h(v_j)+\eps/r$. It lies in $W$, and not in $W'$, because $f(u_j)=1$. This completes the induction. The vectors $u_1,\dots,u_r$ form a basis of $W$ with $\sum_jh(u_j)<h_\Pl(W)+\rho\,r\log r+2\eps$.
\end{proof}

\section{The auxiliary matrix}\label{sec:matrix}

In this section we reduce existential closedness to a statement about one height and one inequality. A finite system of conditions asks for a point at which several heights lie in given intervals. We show that all these conditions follow from an upper bound for the height of one auxiliary tuple (Proposition~\ref{prop:UtoEC}).

\emph{The strategy.} Let $a$ be a tuple whose height we want to control, and let $c$ be a tuple of elements of the base field with $h(c)$ close to $h(a)$. If a matrix $M$ maps the monomials of degree $n$ in $a$ to a nonzero multiple of $c^{[n]}$, then $nh(c)\le nh(a)+h(M)+\rho\log r$, where $r$ is the number of monomials. This inequality is a consequence of the equation alone, so it remains true when $a$ and $M$ are replaced by a specialization (Lemma~\ref{lem:special}). So a small height of $M$ bounds $h(a)$ from below, at every specialization. The main step is to find $M$ with a height that is as small as this inequality allows, up to a constant. Here we use that the space of all admissible matrices has a basis of small height (Lemma~\ref{lem:matrix}). The same lemma, applied in the base field, shows that a tuple can be balanced against another one by a scalar (Proposition~\ref{prop:F}); this will be needed in Section~\ref{sec:variation}.

\subsection{The matrix lemma}

Let $K$ be a globally valued field. Let $a=(a_1,\dots,a_m)$ be a tuple of \emph{nonzero} elements of $K$, and let $k,N\ge1$ be integers. (In this section $N$ is an arbitrary positive integer; the convention $N=d+1$ applies from Section~\ref{sec:heights} on.) We put $n=kN$ and consider the following $r=1+(m-1)k$ monomials of degree $n$ in $a$:
\begin{equation}\label{eq:monomials}
b_{1}=a_1^{n},\qquad b_{i,j}=a_1^{N(k-j)}a_i^{Nj}\quad(2\le i\le m,\ 1\le j\le k).
\end{equation}
Let $b\in K^r$ be the column with these entries. We call it the \emph{monomial vector} of $a$ for $k$ and $N$. Its entries are not zero. It contains the powers $a_1^n=b_1$ and $a_i^n=b_{i,k}$, for $i\ge2$, of all entries of $a$, and all its entries are monomials of degree $n$. Hence $L_v(b)=nL_v(a)$ for all $v$, and
\begin{equation}\label{eq:hb}
h(b)=n\,h(a).
\end{equation}
For every $i$ the monomials $b_{i,0}=b_1,b_{i,1},\dots,b_{i,k}$ form a chain in which each one is obtained from the one before by replacing a factor $a_1^N$ by $a_i^N$. This is the reason for the choice \eqref{eq:monomials}: neighbouring monomials satisfy a relation with coefficients of height at most $Nh(a)$, which is small compared with $n\,h(a)$ if $k$ is large.

\begin{lemma}[The matrix]\label{lem:matrix}
Let $a$, $k$, $N$, $n$, $r$ and $b$ be as above, and let $c=(c_1,\dots,c_s)$ be a nonzero tuple of elements of $K$. Put $d_V=s(r-1)$ and assume $\Delta_{d_V+1}(K)<\infty$. Then there are a matrix $M$ over $K$ with $s$ rows and $r$ columns and an element $\lambda\in K^\times$ such that
\begin{equation}\label{eq:matrix}
Mb=\lambda\,c^{[n]},\qquad h(M)\le\max\bigl\{N\,h(a),\ n\bigl(h(c)-h(a)\bigr)+C\bigr\},
\end{equation}
where $C=1+\Delta_{d_V+1}(K)+\rho\log(d_V!)$. The number $C$ depends on $K$, $m$, $s$ and $k$, but not on $N$, $a$ and $c$.
\end{lemma}

\begin{proof}
We consider two spaces of matrices with $s$ rows and $r$ columns,
\[
V=\{M:Mb=0\}\subset W=\{M:Mb\in K\,c^{[n]}\}.
\]
We compute their Plücker heights, show that $V$ has a basis of small height, and then use a basis of $W$ of small height: one of its elements lies outside $V$, and its height is bounded by the difference of the two Plücker heights.

Put $g=c^{[n]}$. Since $b\ne0$, the map $M\mapsto Mb$ is surjective onto $K^s$. So $V$ has dimension $d_V=s(r-1)$, and $W$ has dimension $d_V+1$. If $d_V=0$, then $r=1$, the tuple $a$ has one entry, and $h(a)=0$; the matrix $M=g$ with $\lambda=b_1$ satisfies \eqref{eq:matrix}, because $h(g)=n\,h(c)$ by \eqref{eq:power}. So let $d_V\ge1$.

\emph{Step 1: the Plücker heights. We claim}
\begin{equation}\label{eq:twoheights}
h_\Pl(V)=s\,h(b),\qquad h_\Pl(W)=(s-1)\,h(b)+h(g).
\end{equation}
We identify a matrix $M$ with the vector of its entries $M_{pq}$ in $K^{sr}$; the entries of one row of $M$ form a block of $r$ coordinates. The space $V$ is the kernel of the matrix $E_V$ with $s$ rows whose $p$-th row contains $b$ in the $p$-th block and zeros elsewhere. A minor of size $s$ of $E_V$ is zero if two of its columns belong to the same block, and otherwise it is a product of $s$ entries of $b$, one for each block, which can be chosen freely. So the minors of $E_V$ are the entries of $b\otimes\dots\otimes b$ with $s$ factors, together with zeros, and Lemma~\ref{lem:plucker}(b) gives the first equation. For the second one let $s\ge2$, and let $G$ be a matrix with $s-1$ rows, $s$ columns and rank $s-1$ whose kernel is $Kg$. Then $W$ is the kernel of the matrix $E_W$ with $s-1$ rows whose entry in row $p$ and in the column $(i,q)$ is $G_{pi}b_q$. Again a minor of size $s-1$ of $E_W$ is zero if two of its columns belong to the same block. Otherwise it is the minor of $G$ with the columns of these blocks, times a product of $s-1$ entries of $b$ that can be chosen freely. By Lemma~\ref{lem:plucker}(b) for the line $Kg$, the minors of $G$ are the entries of $g$ up to signs and a common factor. So the minors of $E_W$ are, up to signs and a common factor, the entries of $g\otimes b\otimes\dots\otimes b$ with $s-1$ factors $b$, and zeros. This gives the second equation. If $s=1$, then $W$ is the whole space $K^r$, its Plücker height is $0$, and $h(g)=0$ because $g$ has one entry.

\emph{Step 2: a basis of $V$ of small height.} Let $e_1$ and $e_{i,j}$ be the unit row vectors of $K^r$ that belong to the monomials \eqref{eq:monomials}, and put $e_{i,0}=e_1$. For $2\le i\le m$ and $1\le j\le k$ the row vector
\[
\omega_{i,j}=a_i^N\,e_{i,j-1}-a_1^N\,e_{i,j}
\]
satisfies $\omega_{i,j}b=0$, because $a_i^Nb_{i,j-1}=a_1^Nb_{i,j}$. These $r-1$ vectors are linearly independent: in a linear relation the coefficient of $\omega_{i,k}$ is zero, because no other vector contains $e_{i,k}$, then the coefficient of $\omega_{i,k-1}$ is zero, and so on. So they form a basis of the space of all row vectors $\omega$ with $\omega b=0$. The matrices that have one row equal to some $\omega_{i,j}$ and all other rows equal to zero form a basis of $V$. Each of them has the height
\begin{equation}\label{eq:smallbasis}
h(a_i^N,a_1^N)=N\,h(a_i,a_1)\le N\,h(a).
\end{equation}

\emph{Step 3: the choice of $M$.} If some $M\in W\setminus V$ has $h(M)\le N\,h(a)$, then $Mb=\lambda g$ with $\lambda\ne0$, and we are done. So assume that every element of $W\setminus V$ has a height larger than $N\,h(a)$. By the definition of $\Delta_{d_V+1}(K)$ there is a basis $M_0,\dots,M_{d_V}$ of $W$ with
\[
\sum_{i=0}^{d_V}h(M_i)\le h_\Pl(W)+\Delta_{d_V+1}(K)+1 .
\]
Not all $M_i$ lie in $V$. We choose one that does not and call it $M$. We keep the $M_i$ that lie in $V$, and we discard the others except $M$; let $t$ be their number. The elements that we keep are $d_V-t$ linearly independent elements of $V$. We complete them to a basis of $V$ by $t$ elements of the basis of Step~2. By \eqref{eq:smallbasis} and by our assumption each of these has a smaller height than each discarded element. So we obtain a basis of $V$ whose heights have a sum of at most $\sum_ih(M_i)-h(M)$. By Lemma~\ref{lem:plucker}(a) this sum is at least $h_\Pl(V)-\rho\log(d_V!)$. Therefore
\[
h(M)\le h_\Pl(W)-h_\Pl(V)+\Delta_{d_V+1}(K)+1+\rho\log(d_V!)=h(g)-h(b)+C
\]
by \eqref{eq:twoheights}. Since $h(g)=n\,h(c)$ and $h(b)=n\,h(a)$, this is \eqref{eq:matrix}.
\end{proof}

The next lemma is the inequality that survives specialization. It needs no assumption on the field.

\begin{lemma}\label{lem:special}
Let $K$ be a globally valued field, let $a$, $n$, $r$ and $b$ be as above, let $c$ be a nonzero tuple of length $s$, and let $M$ be a matrix with $s$ rows and $r$ columns such that $Mb=\lambda\,c^{[n]}$ for some $\lambda\in K^\times$. Then
\begin{equation}\label{eq:special}
h(c)-h(a)\le\frac{h(M)+\rho\log r}n .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:power}, \eqref{eq:matvec} and \eqref{eq:hb} we have $n\,h(c)=h(\lambda\,c^{[n]})=h(Mb)\le h(M)+n\,h(a)+\rho\log r$.
\end{proof}

The right side of \eqref{eq:special} is not negative. So it is an upper bound for the positive part $(h(c)-h(a))_+$. If the defects are finite, then this bound can be made sharp, and for finitely many pairs at the same time:

\begin{corollary}\label{cor:sharp}
Let $K$ be a globally valued field with $\Delta_r(K)<\infty$ for all $r\ge1$. Let $a_1,\dots,a_p$ be tuples of nonzero elements of $K$, let $c_1,\dots,c_p$ be nonzero tuples of elements of $K$, and let $\delta>0$. Then there are integers $k,N\ge1$ and, for $n=kN$ and every $j$, a matrix $M_j$ and an element $\lambda_j\in K^\times$ such that $M_jb_j=\lambda_j\,c_j^{[n]}$, where $b_j$ is the monomial vector of $a_j$ for $k$ and $N$, and
\begin{equation}\label{eq:sharp}
\bigl(h(c_j)-h(a_j)\bigr)_+\le\frac{h(M_j)+\rho\log r_j}n<\bigl(h(c_j)-h(a_j)\bigr)_++\delta ,
\end{equation}
where $r_j$ is the length of $b_j$.
\end{corollary}

\begin{proof}
The first inequality is Lemma~\ref{lem:special}. For the second one we first choose $k$ with $h(a_j)/k<\delta/2$ for all $j$. This fixes the numbers $r_j$ and the constants $C_j$ of Lemma~\ref{lem:matrix} for the pairs $(a_j,c_j)$. Then we choose $N$ with $(C_j+\rho\log r_j)/(kN)<\delta/2$ for all $j$. For the matrices of Lemma~\ref{lem:matrix} we get
\[
\frac{h(M_j)+\rho\log r_j}n\le\max\Bigl\{\frac{h(a_j)}k+\frac{\rho\log r_j}{n},\ h(c_j)-h(a_j)+\frac{C_j+\rho\log r_j}n\Bigr\},
\]
and both terms are smaller than $(h(c_j)-h(a_j))_++\delta$.
\end{proof}

\subsection{Balancing by scalars}

\begin{definition}\label{def:F}
A globally valued field $K$ satisfies \textup{(F)} if for all nonzero tuples $a$ and $c$ of elements of $K$, of any lengths,
\[
\inf_{\mu\in K^\times}h(a,\mu c)=\max\{h(a),h(c)\}.
\]
\end{definition}

The inequality $\ge$ always holds, by axiom (iv) of Definition~\ref{def:height}. Condition (F) says that a scalar can balance the tuple $c$ against the tuple $a$ at all absolute values at the same time, up to an arbitrarily small error in the integral.

\begin{proposition}\label{prop:F}
Every algebraically closed globally valued field $K$ with $\Delta_r(K)<\infty$ for all $r\ge1$ satisfies \textup{(F)}.
\end{proposition}

\begin{proof}
Let $a$ and $c$ be nonzero tuples, and let $\delta>0$. Zero entries do not change the heights in question, so we may assume that all entries of $a$ and of $c$ are nonzero. Since $h(a,\mu c)=h(c,\mu^{-1}a)$, we may also assume $h(a)\ge h(c)$. We show that $h(a,\mu c)<h(a)+\delta$ for some $\mu\in K^\times$.

By Corollary~\ref{cor:sharp} for one pair there are $n$, $M$ and $\lambda$ with $Mb=\lambda\,c^{[n]}$ and $h(M)+\rho\log r<n\delta$. We divide $M$ and $\lambda$ by a nonzero entry of $M$. This does not change the equation or $h(M)$, and now $M$ has an entry $1$, so that $L_v(M)\ge0$ for all $v$. Since $K$ is algebraically closed, there is $\mu\in K$ with $\mu^n=\lambda$. Then $(a,\mu c)^{[n]}=(a^{[n]},Mb)$. The entries of $a^{[n]}$ are entries of $b$, and as in \eqref{eq:matvec}
\[
L_v(a^{[n]},Mb)\le L_v(b)+L_v(M)+\chi_v\log r .
\]
We integrate and use \eqref{eq:power} and \eqref{eq:hb}:
\[
n\,h(a,\mu c)\le n\,h(a)+h(M)+\rho\log r<n\,(h(a)+\delta).
\]
We have used only that $\lambda$ has an $n$-th root in $K$; it does not matter whether $n$ is divisible by the characteristic.
\end{proof}

\subsection{One upper bound suffices}

For a projective variety $X$ over a globally valued field $K$ let $\cH_X$ be the set of all global heights on the function field $K(X)$ that extend the height of $K$. A nonzero tuple $B$ of elements of $K(X)$ is \emph{defined and nonzero} on an open subset $V\subset X$ if all entries of $B$ are regular on $V$ and have no common zero there. Then $B(x)$ is a nonzero tuple of elements of $K$ for every $x\in V(K)$.

\begin{definition}\label{def:U}
An algebraically closed globally valued field $K$ satisfies \textup{(U)} if the following holds. Let $X$ be a projective variety over $K$, let $\ell\in\cH_X$, let $B$ be a nonzero tuple of elements of $K(X)$, let $V\subset X$ be a nonempty open subset on which $B$ is defined and nonzero, and let $\eps>0$. Then there is a point $x\in V(K)$ with
\[
h(B(x))<\ell(B)+\eps .
\]
\end{definition}

So (U) asks for one height, and for a bound from above only. An existentially closed field satisfies (U), because the generic point of $X$ in the field $K(X)$ with the height $\ell$ solves the corresponding system of conditions; we will not use this. The converse is the main result of this section.

\begin{proposition}\label{prop:UtoEC}
Let $K$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height and satisfies \textup{(U)}. Then $K$ is existentially closed.
\end{proposition}

\emph{The idea.} Let $z$ be a solution of a finite system in an extension. We enlarge the extension so that its defects are finite; this is possible by Proposition~\ref{prop:big}, and it needs no assumption on the given extension. There we choose the matrices of Corollary~\ref{cor:sharp}, which compare the tuples $a_j$ whose heights occur in the system with constant tuples $c_j$ from $K$. We apply (U) once, to the locus of $z$ together with all matrices, and to one tuple $Z$ that is built from the $a_j$ and the matrices. The elementary identity
\begin{equation}\label{eq:identity}
t+2\,(-t)_+=\abs t\qquad(t\in\R)
\end{equation}
turns the upper bound for $h(Z)$ into two-sided bounds for all $h(a_j)$. The hard point is that all conditions must hold at the same point; this is why everything is packed into one tuple.

\begin{proof}
Let $L\models\GVF_e$ be an extension of $K$, and let $z\in L^q$ be a solution of a finite system of conditions over $K$ in the variables $x=(x_1,\dots,x_q)$. By Proposition~\ref{prop:big} we may replace $L$ by a larger field. So we assume that $\Delta_r(L)\le\rho\,r\log r$ for all $r$.

\emph{Step 1: the data.} Let $\alpha_j<h(P_j(x))<\beta_j$, for $1\le j\le p$, be the conditions on heights in the system, with tuples $P_j$ of polynomials over $K$. Let $a_j$ be the tuple of the nonzero entries of $P_j(z)$; it is not empty. Let $\eps>0$ be smaller than the distances of the numbers $h(a_j)$ from $\alpha_j$ and $\beta_j$, and put $\delta=\eps/(3p+2)$. If $p=0$, then there are no matrices, $w=z$ in Step~2, and every point of the set $V(K)$ of Step~2 is a solution in $K$; so let $p\ge1$.

By the density of heights (Section~\ref{subsec:integrals}) there are $\gamma_j\in K^\times$ with $\abs{\hgt(\gamma_j)-h(a_j)}<\delta$. We put $c_j=(1,\gamma_j)$. We apply Corollary~\ref{cor:sharp} in the field $L$ to the pairs $(a_j,c_j)$ and to $\delta$. It gives integers $k$, $N$ and $n=kN$, matrices $M_j$ over $L$ and elements $\lambda_j\in L^\times$ with $M_jb_j=\lambda_j\,c_j^{[n]}$. We write
\[
\xi_j=h(a_j),\qquad \eta_j=h(c_j),\qquad u_j=\frac{h(M_j)+\rho\log r_j}n .
\]
Then $\abs{\xi_j-\eta_j}<\delta$ and $(\eta_j-\xi_j)_+\le u_j<(\eta_j-\xi_j)_++\delta$ by \eqref{eq:sharp}. By \eqref{eq:identity} for $t=\xi_j-\eta_j$
\begin{equation}\label{eq:before}
\xi_j-\eta_j+2u_j<\abs{\xi_j-\eta_j}+2\delta<3\delta .
\end{equation}
Finally let $Z$ be the tuple
\[
Z=\bigotimes_{j=1}^p\bigl(a_j^{[n]}\otimes M_j^{[2]}\bigr),
\]
where $M_j^{[2]}$ is the tuple of the squares of the entries of $M_j$. By axiom (iii) and \eqref{eq:power}
\begin{equation}\label{eq:hZ}
h(Z)=\sum_{j=1}^p\bigl(n\,\xi_j+2h(M_j)\bigr)=n\sum_{j=1}^p(\xi_j+2u_j)-2\rho\sum_{j=1}^p\log r_j .
\end{equation}

\emph{Step 2: one variety.} Let $w$ be the tuple that consists of $z$, of the entries of all matrices $M_j$, and of the elements $\lambda_j$. Let $Y_0$ be the locus of $w$ over $K$, that is, the affine variety that is defined by all polynomials over $K$ that vanish at $w$, and let $X$ be its projective closure. Then $K(X)=K(w)\subset L$, and the restriction $\ell$ of the height of $L$ to $K(X)$ belongs to $\cH_X$. We regard polynomials over $K$ in the coordinates of $w$ as elements of $K(X)$. The following hold on all of $Y_0$, because they hold at $w$: the equations of the system; the equations that say that an entry of $P_j$ vanishes, for the entries that vanish at $z$; and the equations $M_jb_j=\lambda_j\,c_j^{[n]}$, in which the entries of $b_j$ are monomials in the entries of $P_j$. Let $V\subset Y_0$ be the open subset on which the following are not zero: the polynomials of the inequations of the system, the entries of the $P_j$ that do not vanish at $z$, and the $\lambda_j$. It contains the generic point, so it is not empty. The entries of $Z$ are polynomials in the coordinates of $w$. At a point of $V$ the tuples $a_j$ have nonzero entries, and the matrices $M_j$ are not zero because $M_jb_j=\lambda_j\,c_j^{[n]}\ne0$. So $Z$ is defined and nonzero on $V$.

\emph{Step 3: one point.} By (U) there is a point $y\in V(K)$ with $h(Z(y))<\ell(Z)+\delta=h(Z)+\delta$. Let $z'$, $a_j'$, $M_j'$ and $\lambda_j'$ be the values of $z$, $a_j$, $M_j$ and $\lambda_j$ at $y$, and define $\xi_j'$ and $u_j'$ as above with $a_j'$ and $M_j'$. The numbers $\eta_j$ and $\rho$ have not changed. By Step~2 we have $M_j'b_j'=\lambda_j'\,c_j^{[n]}$ with $\lambda_j'\ne0$, where $b_j'$ is the monomial vector of $a_j'$. So Lemma~\ref{lem:special}, over $K$, gives $u_j'\ge(\eta_j-\xi_j')_+$, and by \eqref{eq:identity}
\[
\abs{\xi_j'-\eta_j}\le \xi_j'-\eta_j+2u_j'\qquad(1\le j\le p).
\]
Equation \eqref{eq:hZ} holds for $Z(y)$ as well. So the inequality $h(Z(y))<h(Z)+\delta$ and \eqref{eq:before} give
\[
\sum_{j=1}^p\abs{\xi_j'-\eta_j}\le\sum_{j=1}^p(\xi_j'-\eta_j+2u_j')<\sum_{j=1}^p(\xi_j-\eta_j+2u_j)+\frac\delta n<(3p+1)\,\delta .
\]
Hence $\abs{\xi_j'-\xi_j}\le\abs{\xi_j'-\eta_j}+\abs{\eta_j-\xi_j}<(3p+2)\,\delta=\eps$ for every $j$.

\emph{Step 4: conclusion.} The tuple $z'$ has entries in $K$. It satisfies the equations and the inequations of the system by Step~2. The tuple $P_j(z')$ has the same zero entries as $P_j(z)$, and its nonzero entries form the tuple $a_j'$. So $h(P_j(z'))=\xi_j'$ differs from $h(P_j(z))=\xi_j$ by less than $\eps$, and it lies between $\alpha_j$ and $\beta_j$. Hence $z'$ is a solution in $K$.
\end{proof}

In this proof the matrices are chosen in the large field $L$, and at the point of $V(K)$ only Lemma~\ref{lem:special} is used. So we do not need that $K$ satisfies (S).

\section{Intersection numbers and one point}\label{sec:heights}

In this section we define the heights $h_A$ of Section~\ref{subsec:idea} and bound the height of a suitable point from above by $h_A(B)$. We define the metrics that belong to tuples of rational functions, and recall the intersection numbers of Chen and Moriwaki. Then we prove two results. For every embedding metric $A$ the function $h_A$ is a global height on $K(X)$ that extends the height of $K$ (Proposition~\ref{prop:hA}). And every nonempty open subset of $X$ contains a point $x$ over $K$ with $h(B(x))\le h_A(B)+\eps$ (Proposition~\ref{prop:point}). No condition on the defects of $K$ is used in this section.

\subsection{Metrics given by coordinates}

In this section and in Section~\ref{sec:variation}, $K$ is a countable algebraically closed globally valued field with a fixed family of absolute values as in Fact~\ref{fact:repr}, $X$ is a projective variety over $K$ of dimension $d\ge1$, and $N=d+1$.

For $v\in\Omega$ let $K_v$ be the completion of $K$ with respect to $\abs\cdot_v$. It is algebraically closed, and it is $\C$ if $v$ is Archimedean. For a projective scheme $Y$ over $K$ let $Y_v^\an$ be the analytic space of $Y\otimes_KK_v$: the space of complex points if $v$ is Archimedean, and the space of Berkovich otherwise. We need only the following about it. A point $x$ of $Y_v^\an$ consists of a point of the scheme $Y\otimes_KK_v$ and an absolute value on its residue field that extends the absolute value of $K_v$. So $x$ gives a point of $Y$ with values in a field $F\supset K$ with an absolute value, and regular functions on $Y$ can be evaluated at $x$ with values in $F$.

\emph{Coordinate metrics.} Let $\mathcal L$ be a line bundle on a projective scheme $Y$ over $K$, and let $b_0,\dots,b_q$ be sections of $\mathcal L$ without a common zero. In a local frame of $\mathcal L$ the $b_i$ are regular functions, which we denote by the same letters. For a section $s$ of $\mathcal L$, which in the same frame is given by a function $s$, we put
\begin{equation}\label{eq:metric}
\norm{s(x)}_v=\frac{\abs{s(x)}_v}{\max_i\abs{b_i(x)}_v}\qquad(v\in\Omega,\ x\in Y_v^\an).
\end{equation}
This does not depend on the frame. The line bundle $\mathcal L$ together with these norms is called the \emph{coordinate metric} of $b_0,\dots,b_q$, and the $b_i$ are its \emph{coordinate sections}. By definition
\begin{equation}\label{eq:small}
\norm{b_i(x)}_v\le1
\end{equation}
for all $i$, $v$ and $x$. This inequality will be used many times.

Now let $B=(b_0,\dots,b_q)$ be a nonzero tuple of rational functions on $X$. It defines a rational map from $X$ to $\PP^q$. Let $Y$ be the closure of its graph, or any projective variety with a birational morphism to this closure. On $Y$ the rational map becomes a morphism. We pull back the line bundle $\cO(1)$ and its coordinates, and obtain a line bundle with sections without common zero; in suitable local frames, these sections are given by the functions $b_i$ up to a common factor. The coordinate metric of these sections is called the coordinate metric of $B$, and we denote it by the same letter $B$.

\emph{Models.} A \emph{model} of $X$ is a projective variety over $K$ whose function field is identified with $K(X)$ over $K$. Given finitely many models, the closure of the generic point in their product is a model that maps to all of them. We call it a common model. In this way finitely many tuples of rational functions have their coordinate metrics on one common model.

\emph{Sums and multiples.} We write tensor products of line bundles additively. By \eqref{eq:metric} the coordinate metric of $B\otimes B'$ is the sum $B+B'$, and the coordinate metric of the tuple of all monomials of degree $n$ in the entries of $B$ is $nB$. Geometrically these are the embeddings of Segre and of Veronese. A \emph{metric} is a finite sum of positive rational multiples of coordinate metrics, or zero. An \emph{embedding metric} is a positive rational multiple of the coordinate metric of a closed embedding of a model $Y$ into a projective space; we also say that it is an embedding metric on $Y$. We will often use the following fact.

\begin{lemma}\label{lem:perturb}
If $B$ is a metric that is defined on the model $Y$, and $A$ is an embedding metric on $Y$, then $B+tA$ is an embedding metric on $Y$ for every rational $t>0$.
\end{lemma}

\begin{proof}
After multiplication by a common denominator $B$ is given by a morphism $Y\to\PP^q$ and $tA$ by a closed embedding $Y\to\PP^r$. The two together give a closed embedding into $\PP^q\times\PP^r$, and the Segre embedding of this product is closed.
\end{proof}

\emph{Heights of metrics.} Let $\ell\in\cH_X$, that is, let $\ell$ be a global height on $K(X)$ that extends the height of $K$. For a nonzero tuple $B$ of rational functions the number $\ell(B)$ is defined. We have $\ell(B\otimes B')=\ell(B)+\ell(B')$, and the tuple of all monomials of degree $n$ in the entries of $B$ has height $n\ell(B)$, because it has the same entries as the $n$-fold product $B\otimes\dots\otimes B$ up to repetition. So $\ell$ extends by linearity to formal sums of positive rational multiples of tuples, with values $\ge0$. In this paper a metric is always given by such a \emph{presentation}; sums and multiples of metrics are presented by the sums and multiples of their presentations, with the tuples of products and of monomials as above, and $\ell(B)$ means the value of $\ell$ at the presentation of $B$. We do not need to know that this number depends only on the line bundle and its norms; the intersection numbers below do depend only on these. For a difference we put $\ell(A-B)=\ell(A)-\ell(B)$. A nonzero tuple $c$ of elements of $K$ gives a metric on the trivial line bundle, and $\ell(c)=h(c)$.

\subsection{Arithmetic intersection numbers}\label{subsec:intersection}

Chen and Moriwaki define intersection numbers for line bundles with a family of norms, under conditions on the dependence on $v$ and on positivity. We check these conditions for coordinate metrics, and then list the properties that we need.

\begin{lemma}\label{lem:semipositive}
Let $B$ be the coordinate metric of sections $b_0,\dots,b_q$ of a line bundle $\mathcal L$ on a projective scheme $Y$ over $K$.
\begin{enumerate}[label=(\alph*)]
\item For every $v\in\Omega$ the norm \eqref{eq:metric} is the quotient norm for the surjection $\cO_Y^{q+1}\to\mathcal L$ given by $b_0,\dots,b_q$, where $K_v^{q+1}$ has the maximum norm if $v$ is non-Archimedean, and the sum of the absolute values of the entries as norm if $v$ is Archimedean. The same holds for $nB$ and the monomials of degree $n$ in $b_0,\dots,b_q$, for every $n\ge1$.
\item $B$ is an adelic line bundle in the sense of \cite[Definition 4.1.9]{CMI}, its norms are semi-positive in the sense of \cite[Definition 3.2.6]{CMI} and of \cite[Section 0.14]{CMH}, and it is integrable in the sense of \cite[Definition 4.2.1]{CMI}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x\in Y^\an_v$, take a local frame, and let $\abs{b_j(x)}_v$ be the largest of the numbers $\abs{b_i(x)}_v$. If $\sum_i\lambda_ib_i(x)=1$, then $1\le\norm\lambda\cdot\abs{b_j(x)}_v$ for both norms, with equality if $\lambda_j=b_j(x)^{-1}$ and the other $\lambda_i$ are zero. So the quotient norm of the frame is $1/\max_i\abs{b_i(x)}_v$, as in \eqref{eq:metric}. For $nB$ apply this to the monomials.

(b) The norms on $K_v^{q+1}$ in (a) differ from the maximum norm at most by the factor $(q+1)^{\chi_v}$, and $\int\chi_v=\rho$ is finite. So the family of norms is dominated. Closed points of $Y$ are $K$-points, and at a $K$-point \eqref{eq:metric} is a measurable function of $v$. Since $\Omega$ contains no trivial absolute value, this is all that the definition of measurability requires. Semi-positivity follows from (a), because all multiples $nB$ are given by quotient norms. For the last claim choose a closed embedding of $Y$ into a projective space with coordinate metric $E$. As in Lemma~\ref{lem:perturb}, $B+E$ is the coordinate metric of a closed embedding as well. So $B=(B+E)-E$ is a difference of ample line bundles with semi-positive norms.
\end{proof}

By Lemma~\ref{lem:semipositive} the intersection theory of \cite{CMI} applies to metrics and to differences of metrics. The general assumptions of \cite[Chapter~4]{CMI} hold: the product formula, and a countable subfield that is dense in every completion, namely $K$ itself. We state what we need. A \emph{cycle} of dimension $k$ on $Y$ is a formal integral combination of closed subvarieties of dimension $k$. It is \emph{effective} if no coefficient is negative. For a nonzero rational section $s$ of a line bundle on a variety $Z$ we write $\divi_Z(s)$ for its \emph{divisor}, the cycle of its zeros minus the cycle of its poles, with multiplicities. For a cycle $Z$ of dimension $k$ on $Y$ and line bundles $\mathcal L_1,\dots,\mathcal L_k$ we write $\deg(\mathcal L_1\cdots\mathcal L_k\,|\,Z)$ for the geometric intersection number.

\begin{fact}[Chen and Moriwaki]\label{fact:CM}
Let $Y$ be a projective scheme over $K$, let $Z$ be a cycle of dimension $k$ on $Y$, and let $C_0,\dots,C_k$ be rational linear combinations of coordinate metrics on $Y$. There is a real number $(C_0\cdots C_k\,|\,Z)$, the \emph{arithmetic intersection number}, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item It is symmetric and linear in $C_0,\dots,C_k$ and additive in $Z$ \cite[Proposition 4.4.4\,(1) and Definition 4.4.8]{CMI}.
\item If $k=0$, $Z$ is a point $z\in Y(K)$ and $C_0$ is an integral combination of coordinate metrics, then $(C_0\,|\,z)=-\int\log\norm{s}_v$ for every nonzero element $s$ of the fibre at $z$ of the line bundle of $C_0$ \cite[(3.12) and Definition 4.2.12]{CMI}.
\item \emph{Induction formula.} Let $k\ge1$, let $Z$ be a variety, let $C_0,\dots,C_{k-1}$ be metrics, let $C_k$ be an integral linear combination of coordinate metrics, and let $s$ be a nonzero rational section on $Z$ of the line bundle of $C_k$. Then
\begin{equation}\label{eq:induction}
\begin{aligned}
(C_0\cdots C_k\,|\,Z)&=(C_0\cdots C_{k-1}\,|\,\divi_Z(s))\\
&\quad-\int_\Omega\int_{Z_v^\an}\log\norm{s(x)}_v\,d\mu_v(x)\,d\nu(v).
\end{aligned}
\end{equation}
Here $\mu_v$ is a positive measure on $Z_v^\an$. It depends on $C_0,\dots,C_{k-1}$, but not on $C_k$ and $s$, and its total mass is the geometric number $\deg(C_0\cdots C_{k-1}\,|\,Z)$ \cite[Proposition 4.4.4\,(3), Section 3.4 and Proposition 3.5.6]{CMI}.
\item \emph{Projection formula.} If $f\colon Y'\to Y$ is a morphism of projective schemes and $Z'$ is a cycle of dimension $k$ on $Y'$, then by \cite[Theorem 4.4.9]{CMI}
\[
(f^*C_0\cdots f^*C_k\,|\,Z')=(C_0\cdots C_k\,|\,f_*Z').
\]
\end{enumerate}
\end{fact}

If $Y$ is a model of $X$ and $Z=Y$, then we write $C_0\cdots C_d$ for $(C_0\cdots C_d\,|\,Y)$. By (d) this number does not change if we pull the metrics back to a model that maps to $Y$. So the number $C_0\cdots C_d$ is defined for metrics that live on different models, by passing to a common one. The same holds for the geometric numbers $\deg(C_1\cdots C_d)$. In a product like $A^dB$ there are $d$ factors $A$ and one factor $B$. For a metric $A$ we put $D_A=\deg(A^d)$. If $A$ is an embedding metric, then $D_A>0$, because $A$ is ample on its model. The arithmetic intersection numbers are defined by means of the fixed family of absolute values. We do not need to know whether they depend only on the height of $K$: all statements below hold for every choice of the family.

\subsection{The heights defined by metrics}

\begin{lemma}\label{lem:nonneg}
Let $Y$ be a projective scheme over $K$, let $Z$ be an effective cycle of dimension $k$ on $Y$, and let $C_0,\dots,C_k$ be metrics on $Y$. Then $(C_0\cdots C_k\,|\,Z)\ge0$.
\end{lemma}

\begin{proof}
By linearity we may assume that $Z$ is a variety and that all $C_i$ are coordinate metrics. We use induction on $k$. If $k=0$, then $Z$ is a point $z\in Y(K)$. Let $c_0(z)$ be the tuple of the values at $z$ of the coordinate sections of $C_0$, in a frame of the fibre. By Fact~\ref{fact:CM}(b) we have $(C_0\,|\,z)=\int L_v(c_0(z))=h(c_0(z))\ge0$. If $k\ge1$, choose a coordinate section $s$ of $C_k$ that does not vanish identically on $Z$. Its divisor is effective, and $\norm{s(x)}_v\le1$ by \eqref{eq:small}. So both terms on the right side of \eqref{eq:induction} are nonnegative, the first one by induction.
\end{proof}

\begin{proposition}\label{prop:hA}
Let $A$ be a metric with $D_A>0$, for example an embedding metric. For nonzero tuples $B$ of elements of $K(X)$ put
\[
h_A(B)=\frac{A^dB}{D_A},
\]
and let $h_A(B)=-\infty$ for $B=(0,\dots,0)$. Then $h_A$ is a global height on $K(X)$ that extends the height of $K$. Its Archimedean error is at most $\hgt(2)$.
\end{proposition}

\begin{proof}
We first compute $h_A$ for tuples of constants, and then prove axioms (iv) and (v) of Definition~\ref{def:height} by one argument: the difference of the two metrics in question has a section of small norm.

\emph{Constants.} Let $c$ be a nonzero tuple of elements of $K$, and let $c_i\ne0$. We apply \eqref{eq:induction} on a model on which $A$ is defined, with $C_k=c$ and the coordinate section $c_i$. It has no zeros, and $-\log\norm{c_i}_v=L_v(c)-L_v(c_i)$ is constant on the analytic space. So
\begin{equation}\label{eq:constants}
A^dc=D_A\int\bigl(L_v(c)-L_v(c_i)\bigr)=D_A\,h(c),
\end{equation}
by the product formula. Hence $h_A$ extends $h$. A tuple $(f)$ with one entry $f\ne0$ defines the same metric as the tuple $(1)$, so $h_A(f)=0$. Axioms (ii) and (iii) of Definition~\ref{def:height} are clear from the definition of the metrics and from linearity.

\emph{Monotonicity and the triangle inequality.} Let $T$ be one of the two maps $(x,y)\mapsto x$ or, for $x$ and $y$ of the same length, $(x,y)\mapsto x+y$. Put $c_v(T)=1$ in the first case and $c_v(T)=2^{\chi_v}$ in the second. Let $u$ be a tuple of rational functions with $u\ne0$ and $Tu\ne0$. We claim that
\begin{equation}\label{eq:operation}
A^dB_{Tu}\le A^dB_u+D_A\int\log c_v(T),
\end{equation}
where $B_u$ and $B_{Tu}$ are the coordinate metrics of $u$ and $Tu$. Since $\int\log2^{\chi_v}=\rho\log2=\hgt(2)$, the claim gives axioms (iv) and (v) with $e=\hgt(2)$; if $Tu=0$, they are trivial.

To prove the claim we use a common model $Y$ on which $A$, $B_u$ and $B_{Tu}$ are defined. The dual of the line bundle of $B_u$ is a line subbundle $\mathcal T_u$ of the trivial bundle $\cO_Y^m$: over a point it is the line that is spanned by the vector of coordinates $u$. The norm of $\mathcal T_u$ that is dual to \eqref{eq:metric} is the restriction of the maximum norm. The same holds for $\mathcal T_{Tu}\subset\cO_Y^{m'}$. The linear map $T\colon\cO_Y^m\to\cO_Y^{m'}$ maps $\mathcal T_u$ into $\mathcal T_{Tu}$ at the generic point. The quotient $\cO_Y^{m'}/\mathcal T_{Tu}$ is locally free and $Y$ is integral, so $T$ maps $\mathcal T_u$ into $\mathcal T_{Tu}$ everywhere. This gives a nonzero morphism $\mathcal T_u\to\mathcal T_{Tu}$, that is, a nonzero regular section $\theta$ of the line bundle of $B_u-B_{Tu}$, and $\norm{\theta(x)}_v\le c_v(T)$ for all $v$ and $x$. The induction formula \eqref{eq:induction} for $C_k=B_u-B_{Tu}$ and the section $\theta$ gives
\[
A^d(B_u-B_{Tu})\ge(A^d\,|\,\divi_Y(\theta))-D_A\int\log c_v(T).
\]
The divisor of $\theta$ is effective, so the first term on the right is nonnegative by Lemma~\ref{lem:nonneg}. This proves \eqref{eq:operation}.
\end{proof}

\begin{remark}\label{rem:closed}
The set $\cH_X$ of all global heights on $K(X)$ that extend the height of $K$ is convex, and it is closed for pointwise convergence on the nonzero tuples. Indeed, all its members satisfy the triangle inequality with the same error $\hgt(2)$, since $2\in K$ or $2=0$. The axioms are then equations and weak inequalities, and these pass to convex combinations and to limits. By Proposition~\ref{prop:hA} we have $h_A\in\cH_X$ for every embedding metric $A$. In particular $\cH_X$ is not empty.
\end{remark}

\subsection{A point below the average}

The number $A^dB$ can be computed by cutting $X$ with $d$ hypersurfaces. If the hypersurfaces are given by sections of small norm, then the average of the heights $h(B(x))$ over the points $x$ of the intersection is at most $h_A(B)$, up to a small error. So one of these points has a height that is at most $h_A(B)$ plus this error. The proof below makes this precise. The sections are linear combinations of powers of the coordinates with roots of unity as coefficients, because these have absolute value $1$ at all $v$.

\begin{proposition}\label{prop:point}
Let $A$ be an embedding metric on a model of $X$, let $B$ be a nonzero tuple of elements of $K(X)$, let $V\subset X$ be a nonempty open subset on which $B$ is defined and nonzero, and let $\eps>0$. Then there is a point $x\in V(K)$ with
\[
h(B(x))\le h_A(B)+\eps .
\]
\end{proposition}

\begin{proof}
\emph{Preparations.} The height $h_A$ does not change if $A$ is multiplied by a positive rational number. So we may assume that $A$ is the coordinate metric of a closed embedding of a model of $X$, with the coordinate sections $a_1,\dots,a_q$. Let $Y$ be a common model of this model and of the closure of the graph of $B$. On $Y$ the $a_i$ are sections of the line bundle of $A$ without a common zero, and $B$ is the coordinate metric of sections of a line bundle without a common zero. The varieties $Y$ and $X$ contain isomorphic nonempty open subsets. We choose such a subset $V'\subset Y$ whose image in $X$ lies in $V$, and put $F=Y\setminus V'$. For $x\in V'(K)$ the tuple of the values at $x$ of the coordinate sections of $B$ is the tuple $B(x)$, up to a common factor. So by Fact~\ref{fact:CM}(b), as in the proof of Lemma~\ref{lem:nonneg},
\begin{equation}\label{eq:pointheight}
(B\,|\,x)=h(B(x))\qquad(x\in V'(K)).
\end{equation}

\emph{The sections.} Let $l\ge1$ be an integer. For $\zeta\in K^q$ let $s_\zeta=\sum_i\zeta_ia_i^l$; this is a section of the line bundle of $lA$ on $Y$. If $T\subset Y$ is a closed subvariety, then the $\zeta$ for which $s_\zeta$ vanishes identically on $T$ form a proper linear subspace of $K^q$, because the sections $a_i^l$ have no common zero. Let $\mu\subset K^\times$ be the group of roots of unity. It is infinite, so $\mu^q$ is dense in $K^q$ for the Zariski topology, and it is not contained in a finite union of proper linear subspaces. Hence for finitely many closed subvarieties $T$ there is $\zeta\in\mu^q$ such that $s_\zeta$ vanishes identically on none of them. For $\zeta\in\mu^q$ we have $\abs{\zeta_i}_v=1$ for all $v$, and therefore, by the definition \eqref{eq:metric} of the norms of $lA$,
\begin{equation}\label{eq:rootsofunity}
\log\norm{s_\zeta(x)}_v\le\chi_v\log q\qquad(v\in\Omega,\ x\in Y_v^\an).
\end{equation}

\emph{Cutting.} We construct effective cycles $Z_0,\dots,Z_d$ on $Y$, where $Z_j$ has dimension $d-j$, and closed subsets $F=F_0\supset F_1\supset\dots\supset F_d$. Let $Z_0=Y$. If $Z_{j-1}$ and $F_{j-1}$ are constructed, we choose $\zeta\in\mu^q$ such that $s_j=s_\zeta$ vanishes identically on no component of $Z_{j-1}$ and on no irreducible component of $F_{j-1}$. Let $Z_j$ be the sum of the divisors $\divi_T(s_j)$ over the components $T$ of $Z_{j-1}$, with the multiplicities of $Z_{j-1}$, and let $F_j$ be the set of zeros of $s_j$ in $F_{j-1}$. Every irreducible component of $F_j$ has a smaller dimension than some component of $F_{j-1}$. Since $\dim F\le d-1$, the set $F_d$ is empty. The support of $Z_d$ lies in the common zeros of $s_1,\dots,s_d$, so it does not meet $F$. Hence $Z_d$ is a sum of points of $V'(K)$ with positive multiplicities. For the geometric degrees we have, for line bundles $\mathcal L_1,\dots,\mathcal L_{d-j}$,
\begin{equation}
\deg(\mathcal L_1\cdots\mathcal L_{d-j}\,|\,Z_j)=l\,\deg(A\cdot\mathcal L_1\cdots\mathcal L_{d-j}\,|\,Z_{j-1}),
\end{equation}
because $Z_j$ is cut out of $Z_{j-1}$ by a section of $lA$. In particular $Z_d$ has the degree $l^dD_A>0$, and $\deg(A^{d-j}B\,|\,Z_{j-1})=l^{j-1}\deg(A^{d-1}B)$.

\emph{The average.} Put $I_j=(A^{d-j}B\,|\,Z_j)$, so that $I_0=A^dB$. We apply the induction formula \eqref{eq:induction} on every component of $Z_{j-1}$, with the metrics $A,\dots,A,B$ and with the section $s_j$ of $lA$. By \eqref{eq:rootsofunity} the integrand $-\log\norm{s_j(x)}_v$ is at least $-\chi_v\log q$, and the total mass of the measures is $\deg(A^{d-j}B\,|\,Z_{j-1})$. Since $\int\chi_v=\rho$, we get
\[
l\,I_{j-1}\ge I_j-\rho\log q\cdot l^{j-1}\deg(A^{d-1}B)\qquad(1\le j\le d).
\]
By induction $I_d\le l^d\,A^dB+d\,\rho\log q\cdot l^{d-1}\deg(A^{d-1}B)$. By \eqref{eq:pointheight} the number $I_d=(B\,|\,Z_d)$ is the sum of the numbers $h(B(x))$ over the points $x$ of $Z_d$, with multiplicities whose sum is $l^dD_A$. So there is a point $x\in V'(K)$ with
\[
h(B(x))\le\frac{I_d}{l^dD_A}\le h_A(B)+\frac{d\,\rho\log q}{l}\cdot\frac{\deg(A^{d-1}B)}{D_A}.
\]
The last term is smaller than $\eps$ if $l$ is large. The image of $x$ in $X$ is the point that we want.
\end{proof}

We take only one point of the cycle $Z_d$, and we bound only one height. An average does not give one point that is good for several heights at the same time; this is the reason for the reduction to one upper bound in Section~\ref{sec:matrix}.

\section{Variation by constants}\label{sec:variation}

In this section we prove property (U) of Definition~\ref{def:U} for countable fields whose defects do not grow too fast (Theorem~\ref{thm:U}). By Proposition~\ref{prop:point} it suffices to find, for a height $\ell\in\cH_X$ and a tuple $B$, an embedding metric $A$ with $h_A(B)\le\ell(B)+\eps$.

\emph{The strategy.} Suppose for a moment that the quotient $A^N/\ell(A)^N$ had a maximum $M$ over all embedding metrics $A$, attained at $A$ with $\ell(A)=1$. If we could move from $A$ in a direction $E$, then the derivative of $A^N-M\ell(A)^N$ in this direction would be at most zero:
\[
N\,A^dE\le N\,M\,\ell(E).
\]
For $E=B$ this bounds $A^dB$ from above by $M\ell(B)$. For $E=-c$ with a constant tuple $c$ it gives $D_Ah(c)\ge Mh(c)$, because $A^dc=D_Ah(c)$ and $\ell(c)=h(c)$; so it bounds $D_A$ from below by $M$. Together, $h_A(B)=A^dB/D_A\le\ell(B)$. Three things are missing in this argument. The supremum need not be finite; we replace $\ell(A)$ by $\ell(A)+\eta$ and restrict $A$ to the embedding metrics below a fixed one. The supremum need not be attained; we use metrics that almost attain it. And $A-c$ need not be a metric. Here lies the main work of the section: we construct embedding metrics $P$ whose self-intersection numbers are in the limit at least, and whose heights are in the limit at most, what $A-c$ should have (Lemma~\ref{lem:reembed}). The construction uses the space of sections of $nA$ for large $n$. Subtracting $c$ lowers the weights of all these sections by the same amount; we take a basis of sections whose weights are as large as the Hilbert--Samuel formula allows, keep those whose weight is still positive, and use them as new coordinates.

The first five subsections prepare this: sections and their weights, determinants of values and the Hilbert--Samuel formula, and two statements about tuples with weights that depend on the absolute value. They are needed to pass from a determinant to a basis and from a basis to one tuple of coordinates.

\emph{Hypotheses.} In addition to the conventions of Section~\ref{sec:heights}, we assume in this section that $K$ contains an element of positive height. The hypothesis on the defects in this section is that $K$ has defects of slow growth (Definition~\ref{def:S}(c)). Then $\Delta_r(K)<\infty$ for all $r$ by Lemma~\ref{lem:plucker}(c). A reader who is interested only in Theorem~\ref{thm:I} can assume the stronger condition (S) throughout and read $C_K\,r\log(r+1)$ for $\Delta_r(K)$; the weaker hypothesis is used for Corollary~\ref{cor:growth}. We say where the hypothesis on the defects is used.

\subsection{Suprema of sections}\label{subsec:suprema}

In Sections~\ref{subsec:suprema} to~\ref{subsec:basis}, $A$ and $B$ are coordinate metrics of closed embeddings of the same model of $X$, and we denote this model by $X$ again. Their coordinate sections are $a_0,a_1,\dots$ and $b_1,b_2,\dots$; we leave out coordinates that vanish identically.

Let $L=uA+kB$ with integers $u>0$ and $k$, where $k$ may be negative. Let $w$ be an absolute value on an extension field $F$ of $K$ and let $x\in X(F)$. For a section $s$ of $L$ we put, in local frames,
\[
\norm{s(x)}_w=\abs{s(x)}_w\cdot\bigl(\max_i\abs{a_i(x)}_w\bigr)^{-u}\cdot\bigl(\max_j\abs{b_j(x)}_w\bigr)^{-k}.
\]
For an absolute value $v$ on $K$, whether it belongs to $\Omega$ or not, we define the \emph{supremum} of $s\ne0$, and with the integral over $\Omega$ its \emph{weight}, by
\[
\norm s_v=\sup_{x\in X(K)}\norm{s(x)}_v,\qquad \wt(s)=-\int\log\norm s_v .
\]
A section of large weight is a section that is small on average. By the product formula $\wt(cs)=\wt(s)$ for $c\in K^\times$. If $s$ and $s'$ are sections of two such line bundles, then $\norm{ss'}_v\le\norm s_v\norm{s'}_v$, and therefore $\wt(ss')\ge\wt(s)+\wt(s')$. Coordinate sections have weight at least $0$ by \eqref{eq:small}.

The next lemma says that the weight is a real number, and that values at points over larger fields do not exceed the supremum over $X(K)$. We need this for the points of the analytic spaces $X_v^\an$, and in Section~\ref{subsec:reembed} for the generic point of $X$.

\begin{lemma}\label{lem:sup}
Let $s\ne0$ be a section of $L$.
\begin{enumerate}[label=(\alph*)]
\item The function $v\mapsto\log\norm s_v$ is integrable over $\Omega$.
\item Let $w$ be an absolute value on an extension field $F$ of $K$ whose restriction $v$ to $K$ is not trivial; if $w$ is Archimedean, let $\abs2_w=2$. Then $\norm{s(x)}_w\le\norm s_v$ for all $x\in X(F)$, where $\norm s_v$ is again the supremum over $X(K)$.
\item If the restriction of $w$ to $K$ is trivial, then $\norm{s(x)}_w\le1$ for all $x\in X(F)$.
\end{enumerate}
In particular $\norm s_v=\sup_{x\in X_v^\an}\norm{s(x)}_v$ for all $v\in\Omega$.
\end{lemma}

\begin{proof}
The idea is that a power of $s$, multiplied by coordinates of $B$, is a polynomial in the coordinates of $A$. This gives an upper bound by finitely many coefficients. For (b) we use that a value over a larger field can be brought back to $K$ by quantifier elimination or by density.

If $k\ge0$, then $L$ is itself the coordinate metric of a closed embedding, and we may replace $A$ by $L$. So we may assume $L=uA-kB$ with $k\ge0$.

\emph{A bound by coefficients.} Let $l$ be a large integer. The products $s^lb_j^{kl}$ are sections of $luA$. By Serre's vanishing theorem for the ideal sheaf of $X$ in the projective space of $A$ (Tags 0B5T and 01XT), such a section is a homogeneous polynomial $P_j$ of degree $ul$ in the sections $a_i$, with coefficients in $K$. Let $n_0$ be the number of monomials of this degree, and let $\chi_w=1$ if $w$ is Archimedean and $\chi_w=0$ otherwise. Then
\begin{equation}\label{eq:coeffbound}
\norm{s(x)}_w^l=\max_j\frac{\abs{P_j(a(x))}_w}{\max_i\abs{a_i(x)}_w^{ul}}\le n_0^{\chi_w}\,\max_c\abs c_w ,
\end{equation}
where $c$ runs through the nonzero coefficients of all $P_j$. If $w$ is trivial on $K$, then it is non-Archimedean and all $\abs c_w$ are $1$. This proves (c).

(a) The function is measurable, because $X(K)$ is countable. By \eqref{eq:coeffbound} it is bounded from above by an integrable function. If $x_0\in X(K)$ is a point with $s(x_0)\ne0$, then $\log\norm{s(x_0)}_v$ is an integrable lower bound.

(b) \emph{The non-Archimedean case.} Suppose that $\norm{s(x)}_w>\norm s_v$ for some $x\in X(F)$. The group $\abs{K^\times}_v$ is divisible and not trivial, so it is dense in the positive real numbers. Hence there is $c\in K^\times$ with $\norm{s(x)}_w>\abs c_v>\norm s_v$. We extend $w$ to an algebraic closure $\overline F$ of $F$ \cite[Theorem 3.24]{Mar}. The statement that there is a point $x$ with $\norm{s(x)}>\abs c$ is a finite disjunction of existential statements about valued fields with parameters in $K$: for some indices $i$ and $j$ there is a point of the affine chart $a_i\ne0$ whose coordinates $a_{i'}/a_i$ have absolute value at most $1$, and at which the regular function $sb_j^k/a_i^u$ has absolute value larger than $\abs c$. The theory of algebraically closed fields with a nontrivial valuation has quantifier elimination \cite[Theorem 4.4]{Mar}. So $K$ is an elementary substructure of $\overline F$, and there is such a point in $X(K)$. This contradicts $\abs c_v>\norm s_v$.

\emph{The Archimedean case.} By Ostrowski's theorem we may assume $K\subset F\subset\C$ with the usual absolute value. We show that $X(K)$ is dense in $X(\C)$ for the usual topology; then the claim follows by continuity. The smooth points form a nonempty Zariski open subset of $X$ (Tag 0B8X), and its complex points are dense in $X(\C)$. Near a smooth point there is an étale map, defined over $K$, from an open subset of $X$ to the affine space of dimension $d$. It is a local homeomorphism on complex points. The field $K$ is dense in $\C$, and a complex point of $X$ that is mapped to a point with coordinates in $K$ lies in a finite fibre that is defined over $K$, so it is a $K$-point.

The last claim follows from (b), because a point of $X_v^\an$ is a point of $X$ over an extension field with an absolute value that extends $\abs\cdot_v$.
\end{proof}

\subsection{Evaluation determinants}

Let $V$ be a vector space of sections of $L$ of finite dimension $r$, with a basis $s=(s_1,\dots,s_r)$. For points $x_1,\dots,x_r\in X(K)$ the determinant $\det(s_i(x_j))$ is an element of the tensor product of the fibres of $L$ at $x_1,\dots,x_r$, and this product carries the product norm. We put
\[
\ev_v(s)=\sup_{x_1,\dots,x_r\in X(K)}\norm{\det(s_i(x_j))}_v,\qquad \Phi(V)=\int\log\ev_v(s).
\]
For $V=0$ the empty determinant is $1$ and $\Phi(V)=0$. A section that vanishes at all points of $X(K)$ is zero. So the evaluations at points span the dual space of $V$, and there are points for which the determinant is not zero. This gives an integrable lower bound for $\log\ev_v(s)$. The expansion of the determinant gives the upper bound
\begin{equation}\label{eq:hadamard}
\ev_v(s)\le(r!)^{\chi_v}\prod_{i=1}^r\norm{s_i}_v .
\end{equation}
A change of the basis by a matrix $g\in\mathrm{GL}_r(K)$ multiplies $\ev_v(s)$ by $\abs{\det g}_v$. By the product formula $\Phi(V)$ does not depend on the basis. By \eqref{eq:hadamard}
\begin{equation}\label{eq:weights}
-\Phi(V)\ge\sum_{i=1}^r\wt(s_i)-\rho\log(r!)\qquad\text{for every basis }s_1,\dots,s_r\text{ of }V .
\end{equation}
So $-\Phi(V)$ is large if $V$ has a basis of sections of large weight. A converse needs a bound for the defect of $K$; it is Lemma~\ref{lem:basis}.

\subsection{Multiples of one embedding}

\begin{lemma}\label{lem:HS}
Let $C$ be the coordinate metric of a closed embedding of $X$. Then for $n\to\infty$
\begin{equation}
-\Phi(H^0(X,nC))=\frac{C^N}{N!}\,n^N+o(n^N).
\end{equation}
\end{lemma}

\begin{proof}
This is the Hilbert--Samuel formula of Chen and Moriwaki. We only have to compare $\ev_v$ with the norm that is used there. Let $V=H^0(X,nC)$ and $r=\dim V$, and let $s=(s_1,\dots,s_r)$ be a basis. Chen and Moriwaki use the determinant norm: for $v\in\Omega$ let
\[
\norm{s_1\wedge\dots\wedge s_r}_{v,\det}=\inf\,\norm{t_1}_v\cdots\norm{t_r}_v ,
\]
where $(t_1,\dots,t_r)$ runs through the bases of $V\otimes_KK_v$ with $t_1\wedge\dots\wedge t_r=s_1\wedge\dots\wedge s_r$, and $\norm{t_i}_v$ is the supremum over $X_v^\an$. We claim that
\begin{equation}\label{eq:detnorm}
(r!)^{-\chi_v}\,\ev_v(s)\le\norm{s_1\wedge\dots\wedge s_r}_{v,\det}\le\ev_v(s).
\end{equation}
For the first inequality let $t_1,\dots,t_r$ be as above. Then $\det(s_i(x_j))=\det(t_i(x_j))$ for all points $x_j\in X(K)$, and the expansion of the second determinant gives $\ev_v(s)\le(r!)^{\chi_v}\prod_i\norm{t_i}_v$.

For the second inequality let $0<\eps<1$ and choose points $x_1,\dots,x_r\in X(K)$ with $\norm{\det(s_i(x_j))}_v\ge(1-\eps)\ev_v(s)>0$. Let $e_j$ be a nonzero element of the fibre at $x_j$. There is a basis $t_1,\dots,t_r$ of $V$ with $t_i(x_j)=e_j$ if $i=j$ and $t_i(x_j)=0$ otherwise. Let $g$ be the determinant of the matrix that expresses $s$ by $t$, so that $\norm{\det(s_i(x_j))}_v=\abs g_v\prod_j\norm{e_j}_v$. If we replace the point $x_i$ by an arbitrary point $x\in X(K)$, then the determinant has norm $\abs g_v\,\norm{t_i(x)}_v\prod_{j\ne i}\norm{e_j}_v$, and this is at most $\ev_v(s)$. Hence $\norm{t_i}_v\le\norm{e_i}_v/(1-\eps)$. By Lemma~\ref{lem:sup} this supremum can be taken over $X_v^\an$ as well. So
\[
\norm{s_1\wedge\dots\wedge s_r}_{v,\det}\le\abs g_v\prod_i\norm{t_i}_v\le\frac{\abs g_v\prod_i\norm{e_i}_v}{(1-\eps)^r}\le\frac{\ev_v(s)}{(1-\eps)^r},
\]
and \eqref{eq:detnorm} follows as $\eps\to0$.

The arithmetic degree of $V$ is $\adeg V=-\int\log\norm{s_1\wedge\dots\wedge s_r}_{v,\det}$. By \eqref{eq:detnorm} we have $0\le\Phi(V)+\adeg V\le\rho\log(r!)$. Since $K$ is algebraically closed and countable, $C$ is ample with semi-positive norms (Lemma~\ref{lem:semipositive}), and $X$ is integral, the Hilbert--Samuel formula \cite[Theorem 4.5.1 and Corollary 4.5.2]{CMH}, with the trivial line bundle as auxiliary bundle, says that
\[
\lim_{n\to\infty}\frac{\adeg H^0(X,nC)}{n^N/N!}=C^N .
\]
Finally $r=O(n^d)$, so $\log(r!)=O(n^d\log n)=o(n^N)$.
\end{proof}

\subsection{Two statements with weights}

The scalars of condition (F) and the bases of small height are statements about finite tuples over $K$. We need them with weights that depend on the absolute value. In Lemmas~\ref{lem:tropical} and~\ref{lem:weights} we use only that $K$ is a countable algebraically closed globally valued field.

A \emph{tropical function} is a function of $v$ that is obtained from finitely many functions $L_v(c)$, with $c\in K^\times$, by linear combinations with rational coefficients and by finite maxima and minima. Tropical functions are integrable over $\Omega$. They make sense for all absolute values $v$ on $K$, and they vanish at the trivial one.

\begin{lemma}\label{lem:tropical}
Every tropical function has the form $L_v(a)-L_v(b)$ with nonzero tuples $a$ and $b$ of elements of $K$. Its integral is $h(a)-h(b)$.
\end{lemma}

\begin{proof}
The functions of this form contain the functions $L_v(c)$. The sum of $L_v(a)-L_v(b)$ and $L_v(a')-L_v(b')$ is $L_v(a\otimes a')-L_v(b\otimes b')$. Multiplication by a positive integer $n$ replaces the entries by their $n$-th powers, and division by $n$ replaces them by $n$-th roots, which exist in $K$. Multiplication by $-1$ exchanges $a$ and $b$. The maximum of the two functions is $L_v(a\otimes b',a'\otimes b)-L_v(b\otimes b')$, and minima are obtained from maxima by the sign. The integral is given by \eqref{eq:repr}.
\end{proof}

\begin{lemma}\label{lem:weights}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Condition \textup{(F)} holds if and only if for every tropical function $g$
\begin{equation}\label{eq:Fprime}
\inf_{\lambda\in K^\times}\int\abs{g(v)+L_v(\lambda)}=\Bigl|\int g\Bigr| .
\end{equation}
\item Let $r\ge1$ with $\Delta_r(K)<\infty$, let $\lambda_1,\dots,\lambda_m$ be nonzero linear forms on $K^r$, of which the first $r$ are the coordinate forms, and let $g_1,\dots,g_m$ be tropical functions. For $x\in K^r\setminus\{0\}$ put
\[
M_v(x)=\max_ie^{g_i(v)}\abs{\lambda_i(x)}_v,\qquad J_v=\max_I\Bigl(\sum_{i\in I}g_i(v)+L_v\bigl(\det(\lambda_i)_{i\in I}\bigr)\Bigr),
\]
where $I$ runs through the $r$-element subsets of $\{1,\dots,m\}$ for which the determinant is not zero. Then for every $\eps>0$ there is a basis $u_1,\dots,u_r$ of $K^r$ with
\begin{equation}
\sum_{j=1}^r\int\log M_v(u_j)\le\int J_v+\Delta_r(K)+\eps .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Condition (F) is Definition~\ref{def:F}. Let $g(v)=L_v(a)-L_v(b)$ and let $c\in K^\times$. The absolute value of a difference of two real numbers is twice their maximum minus their sum. So
\begin{equation}
\int\abs{g(v)-L_v(c)}=\int\abs{L_v(a)-L_v(cb)}=2h(a,cb)-h(a)-h(b).
\end{equation}
With $\lambda=c^{-1}$ the infimum in \eqref{eq:Fprime} is therefore $2\inf_ch(a,cb)-h(a)-h(b)$. It is equal to $\abs{h(a)-h(b)}$ if and only if $\inf_ch(a,cb)=\max\{h(a),h(b)\}$. By Lemma~\ref{lem:tropical} all tropical functions, and all pairs $a,b$, are covered.

(b) By Lemma~\ref{lem:tropical} we can write $g_i(v)=L_v(a_i)-L_v(b)$ with nonzero tuples $a_i=(a_{ik})_k$ and one common tuple $b$: multiply $a_i$ and its denominator by the denominators of the other functions. We may leave out zero entries of the $a_i$. We remove the weights by repeating the linear forms. The linear map
\[
\Lambda\colon K^r\to K^{m'},\qquad x\mapsto(a_{ik}\lambda_i(x))_{i,k}
\]
is injective, because the first $r$ forms are the coordinates. Let $W$ be its image. For $x\ne0$
\[
L_v(\Lambda(x))=\max_i\bigl(L_v(a_i)+\log\abs{\lambda_i(x)}_v\bigr)=\log M_v(x)+L_v(b).
\]
Now consider the $r\times r$ minors of the matrix of $\Lambda$. A minor with two rows that belong to the same $i$ is zero, because these rows are proportional. If the rows belong to different indices $i\in I$, then the minor is $\prod_{i\in I}a_{ik_i}\cdot\det(\lambda_i)_{i\in I}$, and the $k_i$ can be chosen freely. So the maximum of the logarithms of the absolute values of all nonzero minors is $J_v+rL_v(b)$. This gives $h_\Pl(W)=\int J_v+r\,h(b)$. The definition of $\Delta_r(K)$, applied to $W$, gives a basis $u_1,\dots,u_r$ of $K^r$ with
\[
\sum_{j=1}^r\Bigl(\int\log M_v(u_j)+h(b)\Bigr)=\sum_{j=1}^rh(\Lambda(u_j))\le\int J_v+r\,h(b)+\Delta_r(K)+\eps .
\]
The terms $r\,h(b)$ cancel. Note that the error does not depend on the number $m'$ of rows.
\end{proof}

Both sides of \eqref{eq:Fprime} change by at most $\int\abs{g-g'}$ if $g$ is replaced by $g'$. So if (F) holds, then \eqref{eq:Fprime} holds for every function $g$ that is a limit in $L^1(\Omega,\nu)$ of tropical functions.

\subsection{A basis of sections of large weight}\label{subsec:basis}

\begin{lemma}\label{lem:basis}
Let $L=uA+kB$ be as in Section~\textup{\ref{subsec:suprema}}, and let $V$ be a space of sections of $L$ of finite dimension $r>0$ with $\Delta_r(K)<\infty$. For every $\eps>0$ there is a basis $s_1,\dots,s_r$ of $V$ with
\begin{equation}\label{eq:basis}
\sum_{i=1}^r\wt(s_i)\ge-\Phi(V)-\Delta_r(K)-\rho\,r\log r-\eps .
\end{equation}
\end{lemma}

\emph{The idea.} The norm $\norm s_v$ is a supremum over infinitely many points, but the defect concerns finitely many coordinates. So we replace the supremum by the maximum over finitely many points. We must make sure that this causes a small error for all sections at the same time, because the basis that we obtain depends on the chosen points. The determinants take care of this.

\begin{proof}
We enumerate the points of $X(K)$ at which not all sections in $V$ vanish as $x_1,x_2,\dots$, such that the evaluations at the first $r$ points are linearly independent on $V$. We choose a nonzero element $e_i$ of the fibre of $L$ at $x_i$ and write $s(x_i)=\lambda_i(s)e_i$ for $s\in V$, with a linear form $\lambda_i$. We identify $V$ with $K^r$ by the basis $s^0=(s^0_1,\dots,s^0_r)$ that is dual to $\lambda_1,\dots,\lambda_r$. So the first $r$ forms are the coordinate forms. The function $g_i(v)=\log\norm{e_i}_v$ is a tropical function by the definition of the norms, and $\norm{s(x_i)}_v=e^{g_i(v)}\abs{\lambda_i(s)}_v$.

For $m\ge r$ let $M_{v,m}(s)=\max_{i\le m}\norm{s(x_i)}_v$, and let
\[
J_{v,m}=\max_I\,\log\norm{\det(s^0_k(x_i))_{i\in I}}_v ,
\]
where $I$ runs through the $r$-element subsets of $\{1,\dots,m\}$ with nonzero determinant. These are the functions of Lemma~\ref{lem:weights}(b) for $\lambda_1,\dots,\lambda_m$ and $g_1,\dots,g_m$. For $m\to\infty$ the numbers $J_{v,m}$ increase to $J_{v,\infty}=\log\ev_v(s^0)$. We claim that for all nonzero $s\in V$ and all $v\in\Omega$
\begin{equation}\label{eq:cramer}
\log\norm s_v\le\log M_{v,m}(s)+(J_{v,\infty}-J_{v,m})+\chi_v\log r .
\end{equation}
To see this let $I$ be a set for which the maximum $J_{v,m}$ is attained, and let $x_l$ be any point of the enumeration. By Cramer's rule $\lambda_l=\sum_{i\in I}c_i\lambda_i$, where $c_i$ is the quotient of the determinant that is obtained from the determinant for $I$ by putting $\lambda_l$ in the place of $\lambda_i$, by the determinant for $I$. If the numerator is zero, then $c_i=0$. Otherwise, if we include the weights, it has logarithmic size at most $J_{v,\infty}$. In both cases we get $e^{g_l(v)-g_i(v)}\abs{c_i}_v\le e^{J_{v,\infty}-J_{v,m}}$. Hence
\[
\norm{s(x_l)}_v\le r^{\chi_v}\max_{i\in I}e^{g_l(v)-g_i(v)}\abs{c_i}_v\,\norm{s(x_i)}_v\le r^{\chi_v}e^{J_{v,\infty}-J_{v,m}}M_{v,m}(s),
\]
and \eqref{eq:cramer} follows.

The functions $J_{v,r}$ and $J_{v,\infty}$ are integrable, and $J_{v,r}\le J_{v,m}\uparrow J_{v,\infty}$. By monotone convergence there is $m$ with $\int(J_{v,\infty}-J_{v,m})<\eps/(2r)$. For this $m$ we use Lemma~\ref{lem:weights}(b) with $\eps/2$ and get a basis $s_1,\dots,s_r$ of $V$ with
\begin{align*}
\sum_{i=1}^r\int\log M_{v,m}(s_i)&\le\int J_{v,m}+\Delta_r(K)+\frac\eps2\\
&\le\Phi(V)+\Delta_r(K)+\frac\eps2 .
\end{align*}
By \eqref{eq:cramer} the sum of the numbers $-\wt(s_i)=\int\log\norm{s_i}_v$ is larger by at most $\eps/2+\rho\,r\log r$. This gives \eqref{eq:basis}.
\end{proof}

\subsection{The re-embedding lemma}\label{subsec:reembed}

From now on metrics live on arbitrary models of $X$ again. We need a relation between metrics that is purely geometric: it concerns the line bundles and not the norms.

\begin{definition}\label{def:preceq}
Let $A$ and $H$ be metrics. We write $A\preceq H$ if on some common model there is an integer $m\ge1$ such that $mA$ and $mH$ are integral combinations of coordinate metrics and the line bundle of $mH-mA$ has a nonzero global section.
\end{definition}

The relation is transitive: pull the two sections back to a common model of the three metrics, raise them to powers so that they belong to the same multiple $m$, and multiply them. If $A\preceq H$ and $A'\preceq H$, then $tA+(1-t)A'\preceq H$ for every rational $t\in[0,1]$: if $s$ and $s'$ are sections for the same $m$, and $t=a/b$, then $s^a(s')^{b-a}$ is a nonzero section of $bm(H-tA-(1-t)A')$. If $H-A$ is a metric, then $A\preceq H$, because a coordinate metric has coordinate sections. And $A\preceq H$ if the line bundles of $A$ and $H$ agree, for example if the two metrics differ by a constant tuple. We stress that $A\preceq H$ says nothing about the norms; in particular it does not imply $\ell(A)\le\ell(H)$.

\begin{lemma}[Re-embedding]\label{lem:reembed}
Let $K$ have defects of slow growth. Let $A$ be an embedding metric on a model of $X$, and let $s\ge0$ be a real number with
\[
R=A^N-N\,s\,D_A>0 .
\]
Then there is a sequence of embedding metrics $P_1,P_2,\dots$ on models of $X$ that map to the model of $A$, such that $P_i\preceq A$ for all $i$ and
\begin{equation}\label{eq:reembed}
\liminf_{i}P_i^N\ge R\quad\text{and}\quad\limsup_{i}\ell(P_i)\le\ell(A)-s
\end{equation}
for every $\ell\in\cH_X$.
\end{lemma}

The sequence does not depend on $\ell$. To see that the numbers in \eqref{eq:reembed} are natural, suppose that there were a constant tuple $c$ with $h(c)=s$ such that $A-c$ were a metric. Then $(A-c)^N=A^N-NA^dc=R$, because $A^dc=D_A\,h(c)$ by \eqref{eq:constants} and intersection numbers with two constant factors vanish by the induction formula; and $\ell(A-c)=\ell(A)-s$. So the lemma says that for the purpose of approximation $A-c$ behaves like an embedding metric below $A$.

The proof has six steps. In Steps~1 and~2 we choose sections of $nA$ and scalars, for a large number $n$. They define a projective map. In Step~3 we show that its height is small, and in Step~4 that its metric lies below $nA$. In Step~5 we show that the corresponding embedding has many independent sections of large weight. In Step~6 this gives a lower bound for the self-intersection number, and we let $n$ tend to infinity. The hypothesis on the defects is used in Steps~1 and~2.

\begin{proof}
\emph{Preparations.} Let $k$ be a positive integer such that $kA$ is the coordinate metric of a closed embedding. If the metrics $P_i$ are as required for $kA$ and $ks$, then the metrics $P_i/k$ are as required for $A$ and $s$, because intersection numbers of $N$ factors are homogeneous of degree $N$, the number $D_A$ is homogeneous of degree $d$, and heights are linear. So we assume that $A$ is the coordinate metric of a closed embedding of a model, which we call $X$ again, with coordinate sections $a_0,\dots,a_q$; we leave out coordinates that vanish identically, so that $a_0\ne0$. We write $\log^+t=\max(0,\log t)$.

For $n\ge1$ let $W_n=H^0(X,nA)$ and $r_n=\dim W_n$. Multiplication with $a_0$ embeds $W_n$ into $W_{n+1}$, so $r_n$ is nondecreasing. By the theory of the Hilbert polynomial
\begin{equation}\label{eq:hilbert}
r_n=\frac{D_A}{d!}\,n^d+O(n^{d-1}).
\end{equation}

\emph{The shift.} We fix an element $\varpi\in K^\times$ with $\hgt(\varpi)=\theta>0$. For $n\ge1$ let $m_n$ be the largest integer with $m_n\theta\le ns$, and put
\[
C_n=(1,\varpi^{m_n}),\qquad \sigma_n=h(C_n)=m_n\theta .
\]
Then $ns-\theta<\sigma_n\le ns$, and $L_v(C_n)=m_n\log^+\abs\varpi_v$. The constant tuple $C_n$ plays the role of $nc$ above. It is a tuple of elements of $K$ for every $n$, and $\sigma_n/n$ differs from $s$ by less than $\theta/n$; so no element of height exactly $s$ is needed.

\emph{The admissible $n$.} Put $\kappa=1/(2d)$. We call $n$ \emph{admissible} if $\Delta_{r_n}(K)\le(r_{n+1})^{1+\kappa}$. There are infinitely many admissible $n$. Indeed, there are infinitely many $t$ with $\Delta_t(K)\le t^{1+\kappa}$. For such a $t\ge r_1$ let $n$ be the largest integer with $r_n\le t$; it exists, because $r_n\to\infty$ by \eqref{eq:hilbert}. Then $t<r_{n+1}$, and $\Delta_{r_n}(K)\le\Delta_t(K)\le t^{1+\kappa}$ by Lemma~\ref{lem:plucker}(c); and $n$ tends to infinity with $t$. If $K$ satisfies (S), then all large $n$ are admissible. By \eqref{eq:hilbert}, for admissible $n$
\begin{equation}\label{eq:admissible}
\Delta_{r_n}(K)+\rho\,r_n\log r_n=O(n^{d+1/2})=o(n^N).
\end{equation}
In the rest of the proof $n$ is admissible, and $o(\,\cdot\,)$ refers to $n\to\infty$ through the admissible numbers.

\emph{Step 1: sections of positive shifted weight.} By Lemma~\ref{lem:basis} with $\eps=1$ and by \eqref{eq:admissible} the space $W_n$ has a basis $f_1,\dots,f_{r_n}$ with
\[
\sum_{i=1}^{r_n}\wt(f_i)\ge-\Phi(W_n)-o(n^N)=\bigl(A^N-o(1)\bigr)\frac{n^N}{N!};
\]
the equality is Lemma~\ref{lem:HS}. We subtract $\sigma_n$ from every weight and put $w_i=\wt(f_i)-\sigma_n$. Since $\sigma_n\le ns$, and $ns\,r_n=N\,s\,D_A\,n^N/N!+O(n^d)$ by \eqref{eq:hilbert},
\[
\sum_{i=1}^{r_n}w_i\ge\bigl(A^N-N\,s\,D_A-o(1)\bigr)\frac{n^N}{N!}=\bigl(R-o(1)\bigr)\frac{n^N}{N!}.
\]
This is the point where subtracting a constant is easy: the space of sections is the same, the Hilbert--Samuel formula is used for $A$ itself, and the shift costs exactly $N\,s\,D_A$. We keep only the basis elements with $w_i>0$. Let $f_1,\dots,f_r$ be these elements, in such an order that $w_1\ge w_2\ge\dots\ge w_r>0$. Leaving out nonpositive terms does not decrease the sum, so
\begin{equation}\label{eq:sumw}
\sum_{i=1}^rw_i\ge\bigl(R-o(1)\bigr)\frac{n^N}{N!} .
\end{equation}
In particular $r\ge1$ if $n$ is large, because $R>0$.

\emph{Step 2: scalars.} By the density of heights (Section~\ref{subsec:integrals}) we can choose for every $i$ an element $\gamma_i\in K^\times$ with
\begin{equation}\label{eq:gamma}
0<w_i-\hgt(\gamma_i)<\min\Bigl(w_i,\frac1{3r}\Bigr).
\end{equation}
Consider the function
\[
g_i(v)=\log^+\abs{\gamma_i}_v+\log\norm{f_i}_v+L_v(C_n).
\]
It is defined for every absolute value $v$ on $K$. Its integral over $\Omega$ is $\hgt(\gamma_i)-\wt(f_i)+\sigma_n=\hgt(\gamma_i)-w_i$, and this has absolute value less than $1/(3r)$. The function $g_i$ is a limit in $L^1$ of an increasing sequence of tropical functions: in the supremum $\norm{f_i}_v$ we take only the first $k$ points of an enumeration of the points of $X(K)$ at which $f_i$ does not vanish, and let $k$ grow. The field $K$ satisfies (F) by Proposition~\ref{prop:F}. So by Lemma~\ref{lem:weights}(a) and the remark after its proof there are $\lambda_1,\dots,\lambda_r\in K^\times$ with
\begin{equation}\label{eq:lambda}
\sum_{i=1}^r\int\abs{L_v(\lambda_i)+g_i(v)}<1 .
\end{equation}

\emph{Step 3: a projective map of small height.} The $2r$ sections $\lambda_if_i$ and $\lambda_i\gamma_if_i$ of $nA$ define a rational map from $X$ to $\PP^{2r-1}$. Let $Y$ be the closure of its graph, with projection $\pi\colon Y\to X$, and let $Q$ be the coordinate metric of this tuple on $Y$.

\begin{claim}\label{cl:height}
We have $\ell(Q)\le n\,\ell(A)-\sigma_n+1$ for every $\ell\in\cH_X$.
\end{claim}

\begin{proof}
Let $\ell\in\cH_X$. The field $K(X)$ is countable, and we take a measure space $(\Omega',\nu')$ and absolute values $\abs\cdot_w$, for $w\in\Omega'$, as in Fact~\ref{fact:repr} for $K(X)$ with the height $\ell$. Let $x_\gen\in X(K(X))$ be the generic point. In a local frame at $x_\gen$ the coordinate sections of $A$ and the sections $f_i$ are elements of $K(X)$. By the definition of $\norm{f_i(x_\gen)}_w$ we have
\[
\ell(Q)-n\,\ell(A)=\int_{\Omega'}\max_i\bigl(L_w(\lambda_i)+\log^+\abs{\gamma_i}_w+\log\norm{f_i(x_\gen)}_w\bigr)\,d\nu'(w).
\]
The tuple $C_n$ has entries in $K$, so $\int_{\Omega'}L_w(C_n)\,d\nu'(w)=\ell(C_n)=\sigma_n$. We add this equation. The term $L_w(C_n)$ does not depend on $i$, so it can be moved into the maximum:
\begin{align*}
&\ell(Q)-n\,\ell(A)+\sigma_n\\
&\quad=\int_{\Omega'}\max_i\bigl(L_w(\lambda_i)+\log^+\abs{\gamma_i}_w+\log\norm{f_i(x_\gen)}_w+L_w(C_n)\bigr)\,d\nu'(w).
\end{align*}
Let $v$ be the restriction of $\abs\cdot_w$ to $K$. By Lemma~\ref{lem:sup}(b) and (c) we have $\norm{f_i(x_\gen)}_w\le\norm{f_i}_v$; note that $\norm{f_i}_v=1$ if $v$ is trivial, because then $\norm{f_i(x)}_v=1$ at every point $x\in X(K)$ with $f_i(x)\ne0$. So the integrand is at most $g(v)$ for the function
\[
g(v)=\max_i\bigl(L_v(\lambda_i)+g_i(v)\bigr),
\]
which is defined for all absolute values $v$ on $K$ and vanishes at the trivial one. It remains to integrate $g$ over $\Omega'$. As in Step~2, $g$ is the pointwise limit of an increasing sequence $g^{(1)}\le g^{(2)}\le\cdots$ of tropical functions, for all absolute values $v$ on $K$. By Lemma~\ref{lem:tropical} each $g^{(k)}$ has the form $L_v(a)-L_v(b)$ with tuples $a,b$ over $K$. Its integral over $\Omega'$ is $\ell(a)-\ell(b)=h(a)-h(b)$, and this is also its integral over $\Omega$. We apply the theorem of monotone convergence to $g^{(k)}-g^{(1)}$ on $\Omega'$ and on $\Omega$, and conclude that $g$ has the same integral over $\Omega'$ and over $\Omega$. By \eqref{eq:lambda} this integral is at most $\sum_i\int\abs{L_v(\lambda_i)+g_i(v)}<1$.
\end{proof}

\emph{Step 4: the new metric lies below $nA$.}

\begin{claim}\label{cl:below}
We have $Q\preceq n\,\pi^*A$.
\end{claim}

\begin{proof}
Let $F_1,\dots,F_{2r}$ be the sections $\lambda_if_i$ and $\lambda_i\gamma_if_i$ of $nA$, and let $q_1,\dots,q_{2r}$ be the corresponding coordinate sections of $Q$ on $Y$. At the generic point of $Y$ the tuples $(q_k)_k$ and $(\pi^*F_k)_k$ are proportional. So there is a nonzero rational section $\vartheta$ of the line bundle of $n\,\pi^*A-Q$ with $\pi^*F_k=\vartheta\,q_k$ for all $k$. The open sets on which one $q_k$ does not vanish cover $Y$, and on such a set $\vartheta=\pi^*F_k/q_k$ is regular. So $\vartheta$ is a nonzero global section.
\end{proof}

\emph{Step 5: many independent sections.} Consider
\[
G=Q+d\,\pi^*A .
\]
This is the coordinate metric of a closed embedding of $Y$. Indeed $Y$ is a closed subvariety of $X\times\PP^{2r-1}$, and $G$ is given by the Veronese embedding of degree $d\ge1$ of the projective space of $A$ and by the Segre embedding. Suprema and weights of sections of $Q$, $\pi^*A$ and $lG$ on $Y$ are defined as in Section~\ref{subsec:suprema}. If $E$ is the coordinate metric of a closed embedding of $Y$, then $Q=(Q+E)-E$ and $\pi^*A=(\pi^*A+E)-E$, so Lemma~\ref{lem:sup} applies.

Let $\tau_i$ be the coordinate section of $Q$ that belongs to $\lambda_if_i$, divided by $\lambda_i$. Then $\lambda_i\tau_i$ and $\lambda_i\gamma_i\tau_i$ are both coordinate sections of $Q$, so they have norm at most $1$. It follows that $\norm{\tau_i}_v\le\bigl(\abs{\lambda_i}_v\max(1,\abs{\gamma_i}_v)\bigr)^{-1}$, and by the product formula and \eqref{eq:gamma}
\begin{equation}
\wt(\tau_i)\ge\int\bigl(L_v(\lambda_i)+\log^+\abs{\gamma_i}_v\bigr)=\hgt(\gamma_i)>w_i-\frac1{3r}.
\end{equation}
This is the reason for the second coordinate $\lambda_i\gamma_if_i$ of every pair.

Let $l\ge1$ be an integer. For $1\le j\le r$ let $\cF_j$ be the set of all products of $l$ factors from $\{\tau_1,\dots,\tau_j\}$ and one monomial of degree $dl$ in the coordinate sections of $A$. These are sections of $lG$. Since the weight is superadditive and $w_i\ge w_j$ for $i\le j$, every element of $\cF_j$ has weight at least $l\,(w_j-1/(3r))$.

\begin{claim}\label{cl:dimension}
The dimension of the span of $\cF_j$ is at least $j\,l^d$.
\end{claim}

\begin{proof}
We compare sections by their first terms at a point. Let $o\in X(K)$ be a smooth point, and let $a_0(o)\ne0$ after a permutation of the coordinates. Since $A$ is a closed embedding, the functions $a_i/a_0-(a_i/a_0)(o)$ generate the maximal ideal of the local ring $\cO_{X,o}$. So we find $z_1,\dots,z_d$ among them that form a regular system of parameters. The associated graded ring of $\cO_{X,o}$ is the polynomial ring $K[Z_1,\dots,Z_d]$ (Tag 00NO). For a nonzero element of $\cO_{X,o}$ take its part of lowest degree in this ring; it exists by Krull's intersection theorem (Tag 00IP). The exponent in $\Z_{\ge0}^d$ of the lexicographically first monomial of this part is called the leading exponent. The leading exponent of a product is the sum of the leading exponents. For sections of line bundles we use a local frame at $o$; the choice of the frame does not matter. If two sections have the same leading exponent, then a suitable linear combination of them, with two nonzero coefficients, is zero or has a leading exponent that comes later; here exponents are ordered first by their degree and then lexicographically. We replace one of the two sections by this combination, and repeat this. If we start with a basis of a finite-dimensional space of sections, then we always keep a basis, and the process ends: by Krull's theorem some power of the maximal ideal contains no nonzero element of the space, so only finitely many leading exponents occur, and every step replaces one of them by a later one. So every finite-dimensional space of sections has a basis with pairwise different leading exponents.

Let $f_1^*,\dots,f_j^*$ be such a basis of $\spn(f_1,\dots,f_j)$, with leading exponents $\alpha_1,\dots,\alpha_j$. At the generic point of $Y$ the coordinates of $Q$ are proportional to the tuple of the sections $\lambda_if_i$ and $\lambda_i\gamma_if_i$. So $\tau_i=\psi f_i$ with one rational section $\psi$ that does not depend on $i$. Consider the $j\,l^d$ sections
\[
\psi^l\,(f_i^*)^l\,a_0^{dl}\,z^\beta\qquad(1\le i\le j,\ \beta\in\Z^d,\ 0\le\beta_1,\dots,\beta_d<l).
\]
They lie in the span of $\cF_j$. Indeed $\psi^l(f_i^*)^l$ is a linear combination of products of $l$ factors from $\{\tau_1,\dots,\tau_j\}$. Moreover $a_0^{dl}z^\beta$ is a homogeneous polynomial of degree $dl$ in the coordinate sections of $A$, because $\beta_1+\dots+\beta_d\le dl$. After division by the common factor $\psi^la_0^{dl}$ the leading exponents are $l\alpha_i+\beta$. They are pairwise different, because in every coordinate $\beta$ is the remainder and $\alpha_i$ the quotient of the division by $l$. So the sections are linearly independent.
\end{proof}
\emph{Step 6: conclusion.} We have $\cF_1\subset\cF_2\subset\dots\subset\cF_r$. By Claim~\ref{cl:dimension} we can choose linearly independent sections successively: $l^d$ sections in $\cF_1$, then $l^d$ further ones in $\cF_2$, and so on up to $\cF_r$. If $l$ is large, then $H^0(Y,lG)$ is spanned by the monomials of degree $l$ in the coordinate sections of $G$. We complete the chosen sections by such monomials, which have weight at least $0$, to a basis of $H^0(Y,lG)$. By \eqref{eq:weights}
\begin{align*}
-\Phi\bigl(H^0(Y,lG)\bigr)&\ge\sum_{j=1}^rl^d\cdot l\Bigl(w_j-\frac1{3r}\Bigr)-O_n\bigl(l^d\log(l+1)\bigr)\\
&=l^N\Bigl(\sum_{j=1}^rw_j-\frac13\Bigr)-O_n\bigl(l^d\log(l+1)\bigr).
\end{align*}
For fixed $n$ and $l\to\infty$ Lemma~\ref{lem:HS}, applied to $Y$ and $G$, gives
\[
G^N\ge N!\Bigl(\sum_{j=1}^rw_j-\frac13\Bigr).
\]
Now put
\[
P_n=\frac1{n+d}\,G=\frac{Q+d\,\pi^*A}{n+d}.
\]
This is an embedding metric on $Y$. By Claim~\ref{cl:below} we have $G\preceq(n+d)\,\pi^*A$, that is, $P_n\preceq A$. The denominator $n+d$, instead of $n$, is what makes this true. By \eqref{eq:sumw}
\[
P_n^N\ge\frac{N!}{(n+d)^N}\Bigl(\sum_{j=1}^rw_j-\frac13\Bigr)\ge\bigl(R-o(1)\bigr)\Bigl(\frac n{n+d}\Bigr)^N-o(1),
\]
and by Claim~\ref{cl:height} and $\sigma_n>ns-\theta$
\[
\ell(P_n)=\frac{\ell(Q)+d\,\ell(A)}{n+d}\le\ell(A)-\frac{\sigma_n-1}{n+d}\le\ell(A)-s+\frac{d\,s+\theta+1}{n+d}
\]
for every $\ell\in\cH_X$. We let $n$ run through the admissible numbers, and take the metrics $P_n$ as the sequence $P_1,P_2,\dots$. This proves \eqref{eq:reembed}. Note the order of the limits: for every fixed $n$ we let $l$ tend to infinity on the variety $Y$, which depends on $n$, and only then $n$ tends to infinity.
\end{proof}

Heights of metrics are nonnegative. So the lemma has the following consequence, which bounds the self-intersection number of an embedding by its height and its degree.

\begin{corollary}\label{cor:bound}
Let $K$ have defects of slow growth. Then $A^N\le N\,\ell(A)\,D_A$ for every embedding metric $A$ and every $\ell\in\cH_X$.
\end{corollary}

\begin{proof}
Suppose that $A^N>N\,\ell(A)\,D_A$. Since $D_A>0$, there is a real number $s$ with $\ell(A)<s<A^N/(ND_A)$. Then $R=A^N-N\,s\,D_A>0$, and Lemma~\ref{lem:reembed} gives metrics $P_i$ with $\limsup_i\ell(P_i)\le\ell(A)-s<0$. This contradicts $\ell(P_i)\ge0$.
\end{proof}

\subsection{The maximum}

We now carry out the strategy from the beginning of this section, for finitely many tuples at once.

\begin{lemma}\label{lem:degree}
If $A$ and $H$ are metrics with $A\preceq H$, then $D_A\le D_H$.
\end{lemma}

\begin{proof}
On a common model $Y$ let $\sigma$ be a nonzero section of the line bundle of $m(H-A)$. We have
\begin{align*}
m\,(D_H-D_A)&=\sum_{i=0}^{d-1}\deg\bigl(m(H-A)\cdot H^i\cdot A^{d-1-i}\bigr)\\
&=\sum_{i=0}^{d-1}\deg\bigl(H^i\cdot A^{d-1-i}\,|\,\divi_Y(\sigma)\bigr).
\end{align*}
The divisor of $\sigma$ is effective, and positive multiples of the line bundles of $H$ and $A$ are generated by global sections. So all terms are nonnegative.
\end{proof}

\begin{proposition}\label{prop:maximum}
Let $K$ have defects of slow growth. Let $\ell\in\cH_X$, let $B_1,\dots,B_p$ be nonzero tuples of elements of $K(X)$, and let $\eps>0$. Then there is an embedding metric $A$ on a model of $X$ with
\[
h_A(B_j)\le\ell(B_j)+\eps\qquad(1\le j\le p).
\]
\end{proposition}

\begin{proof}
\emph{The range of the maximum.} Let $Y_0$ be a model of $X$ on which all $B_j$ are defined as coordinate metrics, let $H_0$ be an embedding metric on $Y_0$, and put
\[
H=H_0+B_1+\dots+B_p .
\]
This is an embedding metric on $Y_0$ by Lemma~\ref{lem:perturb}. Let $\mathcal A$ be the set of all embedding metrics $A$ on models of $X$ that map to $Y_0$ with $A\preceq H$. Since $H-B_j$ is a metric, we have $B_j\preceq H$. Hence for $A\in\mathcal A$ and rational $t>0$
\begin{equation}\label{eq:plusrange}
\frac{A+tB_j}{1+t}\in\mathcal A ;
\end{equation}
it is an embedding metric by Lemma~\ref{lem:perturb}, and it lies below $H$ by the remarks after Definition~\ref{def:preceq}. If $A\in\mathcal A$, then the metrics $P_i$ of Lemma~\ref{lem:reembed} belong to $\mathcal A$ as well: their models map to the model of $A$, hence to $Y_0$, and $P_i\preceq H$ by transitivity.

\emph{The maximum.} Let $\eta>0$. For $A\in\mathcal A$ we put
\[
u_A=\ell(A)+\eta,\qquad v_j=\ell(B_j)+\eta,\qquad M=\sup_{A\in\mathcal A}\frac{A^N}{u_A^N}.
\]
We claim $0<M<\infty$. By Corollary~\ref{cor:bound} and Lemma~\ref{lem:degree} we have $A^N\le N\,\ell(A)\,D_H$ for $A\in\mathcal A$, and $\ell(A)\le u_A$ and $u_A\ge\eta$. So $M\le N\,D_H/\eta^d$. For the lower bound let $c$ be a tuple of elements of $K$ with $h(c)>0$. Then $H+c$ is an embedding metric on $Y_0$ by Lemma~\ref{lem:perturb}, with the same line bundle as $H$, so it belongs to $\mathcal A$. By Lemma~\ref{lem:nonneg} all terms in the expansion of $(H+c)^N$ are nonnegative, and one of them is $N\,H^dc=N\,D_H\,h(c)>0$ by \eqref{eq:constants}. So $M>0$.

\emph{Two inequalities.} Let $A\in\mathcal A$. For rational $t>0$ we apply the definition of $M$ to the metric \eqref{eq:plusrange}, whose height is $(\ell(A)+t\ell(B_j))/(1+t)$. We multiply by $(1+t)^N$ and use Lemma~\ref{lem:nonneg} for the mixed terms of $(A+tB_j)^N$:
\begin{equation}\label{eq:plus}
A^N+N\,t\,A^dB_j\le(A+tB_j)^N\le M\,(u_A+t\,v_j)^N .
\end{equation}
Both sides are continuous in $t$, so this holds for all real $t\ge0$. Next let $s\ge0$ be real. We claim
\begin{equation}\label{eq:minus}
A^N-N\,s\,D_A\le M\,\bigl((u_A-s)_+\bigr)^N .
\end{equation}
If the left side is at most $0$, this is clear. Otherwise let $P_i$ be the metrics of Lemma~\ref{lem:reembed}. Since $\ell(P_i)\ge0$, the second part of \eqref{eq:reembed} gives $\ell(A)-s\ge0$. We have $P_i^N\le M(\ell(P_i)+\eta)^N$ for all $i$, and \eqref{eq:reembed} gives \eqref{eq:minus} in the limit.

\emph{The quotient.} Let $0<\tau<1$. By the definition of $M$ there is $A\in\mathcal A$ with
\[
r_A=\frac{A^N}{M\,u_A^N}\ge1-\tau^2 .
\]
We use \eqref{eq:plus} with $t=\tau u_A/v_j$ and \eqref{eq:minus} with $s=\tau u_A$, and divide by $M\,u_A^N$:
\[
\frac{N\,\tau\,A^dB_j}{M\,u_A^{N-1}\,v_j}\le(1+\tau)^N-r_A,\qquad\frac{N\,\tau\,D_A}{M\,u_A^{N-1}}\ge r_A-(1-\tau)^N .
\]
The right side of the second inequality is positive, because $(1-\tau)^N\le1-\tau<1-\tau^2\le r_A$. So we can divide the first inequality by the second:
\begin{align*}
h_A(B_j)=\frac{A^dB_j}{D_A}&\le v_j\,\frac{(1+\tau)^N-r_A}{r_A-(1-\tau)^N}\\
&\le\bigl(\ell(B_j)+\eta\bigr)\,\frac{(1+\tau)^N-1+\tau^2}{1-\tau^2-(1-\tau)^N}
\end{align*}
for all $j$, with the same $A$. As $\tau\to0$, the numerator and the denominator of the last fraction are both $N\tau+O(\tau^2)$, so the fraction tends to $1$. We choose $\eta$ and then $\tau$ so small that the right side is at most $\ell(B_j)+\eps$ for all $j$. The case $\ell(B_j)=0$ is included.
\end{proof}

The numerator $A^dB_j$ is bounded by moving in the direction $B_j$, and the denominator $D_A$ by moving in the direction of a constant. The same metric $A$ is used in both inequalities, so no lower bound for $D_A$ along a maximizing sequence is needed.

\subsection{Property (U)}

\begin{theorem}\label{thm:U}
Let $K$ be a countable algebraically closed globally valued field that contains an element of positive height and has defects of slow growth, for example a field with \textup{(S)}. Then $K$ satisfies \textup{(U)}.
\end{theorem}

\begin{proof}
Let $X$, $\ell$, $B$, $V$ and $\eps$ be as in Definition~\ref{def:U}. If $X$ has dimension $0$, then it is one point $x$ over $K$, and $\ell(B)=h(B(x))$. Let $X$ have dimension $d\ge1$. By Proposition~\ref{prop:maximum} there is an embedding metric $A$ with $h_A(B)\le\ell(B)+\eps/3$, and by Proposition~\ref{prop:point} there is a point $x\in V(K)$ with $h(B(x))\le h_A(B)+\eps/3$.
\end{proof}

\section{The main theorems}\label{sec:main}

In this section we prove Theorems~\ref{thm:I} and~\ref{thm:II}. What is left to do for Theorem~\ref{thm:I} is to remove the countability of the field from Theorem~\ref{thm:U}; this is a standard argument with countable subfields. For Theorem~\ref{thm:II} we show that the bound of Theorem~\ref{thm:I} for the ranks $2^k$ implies (S), and then the theorem follows from Theorem~\ref{thm:I} by the general facts on model companions. At the end we note what the proof gives for fields whose defects are bounded only along a sequence of ranks (Corollary~\ref{cor:growth}).

\subsection{Countable subfields and the proof of Theorem~\ref{thm:I}}

\begin{lemma}\label{lem:countable}
Let $K$ be an algebraically closed globally valued field, and let $S\subset K$ be a countable subset. Then there is a countable algebraically closed subfield $K_0$ of $K$ that contains $S$ and satisfies $\Delta_r(K_0)\le\Delta_r(K)$ for all $r\ge1$.
\end{lemma}

\begin{proof}
We construct an increasing sequence of countable subfields $K^{(0)}\subset K^{(1)}\subset\cdots$ of $K$. Let $K^{(0)}$ be the field generated by $S$. Suppose that $K^{(i)}$ is constructed. There are countably many matrices over $K^{(i)}$. For every such matrix $Y$ with $m$ rows, $r$ columns and rank $r$ such that $\Delta_r(K)<\infty$, and for every integer $j\ge1$, we choose a basis $u_1,\dots,u_r$ of the column space $W_K\subset K^m$ of $Y$ over $K$ with
\[
\sum_{i=1}^rh(u_i)\le h_\Pl(W_K)+\Delta_r(K)+\frac1j .
\]
Let $K^{(i+1)}$ be the algebraic closure in $K$ of the field that is generated by $K^{(i)}$ and by the entries of all these vectors. Let $K_0$ be the union of the fields $K^{(i)}$. It is countable, and it is algebraically closed because it is algebraically closed in $K$. Now let $W\subset K_0^m$ be a subspace of dimension $r$ with $\Delta_r(K)<\infty$. It is the column space over $K_0$ of a matrix $Y$ over some $K^{(i)}$. The vectors $u_1,\dots,u_r$ that were chosen for $Y$ and $j$ have entries in $K_0$, they are linearly independent, and they lie in $W_K\cap K_0^m=W$. So they form a basis of $W$. The Plücker heights of $W$ and $W_K$ are equal, because they are computed from the minors of $Y$. Hence the defect of $W$ is at most $\Delta_r(K)+1/j$ for every $j$.
\end{proof}

\begin{proposition}\label{prop:slow}
Let $K$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height and has defects of slow growth (Definition~\textup{\ref{def:S}(c)}). Then $K$ is existentially closed.
\end{proposition}

\begin{proof}
Let $L\models\GVF_e$ be an extension of $K$, and consider a finite system of conditions over $K$ that has a solution in $L$. Let $S\subset K$ consist of the coefficients of the system and of one element of positive height, and let $K_0$ be as in Lemma~\ref{lem:countable}. Then $K_0$ is a countable algebraically closed model of $\GVF_e$ that contains an element of positive height, and it has defects of slow growth, because $\Delta_r(K_0)\le\Delta_r(K)$. By Theorem~\ref{thm:U} it satisfies (U), and by Proposition~\ref{prop:UtoEC} it is existentially closed. The field $L$ is an extension of $K_0$ as well. So the system has a solution in $K_0\subset K$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:I}}]
By Proposition~\ref{prop:easy}, (1) implies (2), and (2) implies $\Delta_r(K)\le\rho\,r\log r$ for all $r$, hence (3). A field with (S) has defects of slow growth, so (3) implies (1) by Proposition~\ref{prop:slow}.
\end{proof}

\subsection{The axioms}

We show that the conditions $(\mathrm B_{k,m})$ of Definition~\ref{def:B} say, for each power of two $r$, that $\Delta_r(K)\le\rho\,r\log r$, that together they imply (S) with an explicit constant, and that they can be expressed by sentences. The converse, from (S) to the conditions $(\mathrm B_{k,m})$, holds for algebraically closed fields with an element of positive height, by Theorem~\ref{thm:I}; we do not claim it for other fields.

\begin{lemma}\label{lem:two}
Let $K$ be a globally valued field, and let $\rho=\hgt(2)/\log2$.
\begin{enumerate}[label=(\alph*)]
\item Let $k\ge0$ and $r=2^k$. Then $K$ satisfies $(\mathrm B_{k,m})$ for all $m\ge r$ if and only if $\Delta_r(K)\le\rho\,r\log r$.
\item If $K$ satisfies $(\mathrm B_{k,m})$ for all $k\ge0$ and $m\ge2^k$, then $\Delta_r(K)\le4\rho\,r\log(r+1)$ for all $r\ge1$. In particular $K$ satisfies \textup{(S)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $kr\hgt(2)=\rho\,r\log r$ for $r=2^k$. Let $W\subset K^m$ be a subspace of dimension $r$. After a permutation of the coordinates, which does not change heights, the first $r$ coordinates are independent on $W$. Then $W$ is the column space of a matrix $X$ as in \eqref{eq:B}, its bases are the tuples of columns of the matrices $XC$ with $C\in\mathrm{GL}_r(K)$, and $h(\wedge^rX)=h_\Pl(W)$. So \eqref{eq:B} for all $B$ says that every such $W$ has defect at most $\rho\,r\log r$.

(b) Let $r\ge1$, and let $R=2^k$ be the smallest power of two with $R\ge r$. By Lemma~\ref{lem:plucker}(c) and by (a) we have $\Delta_r(K)\le\Delta_R(K)\le\rho\,R\log R$. Since $R<2r$ and $2r\le(r+1)^2$, this is at most $4\rho\,r\log(r+1)$.
\end{proof}

\begin{proposition}\label{prop:sentences}
There is an explicit countable set $\Sigma$ of sentences such that a model $K$ of $\GVF_e$ satisfies $\sigma^K=0$ for all $\sigma\in\Sigma$ if and only if $K$ is algebraically closed, contains an element of positive height, and satisfies $(\mathrm B_{k,m})$ for all $k\ge0$ and $m\ge2^k$.
\end{proposition}

The sentences and the proof are in Appendix~\ref{app:sentences}. Two points need care there. The quantifiers of the logic see only elements of bounded height, so we need a bound for the heights of the entries of a matrix $C$ that almost attains the infimum in \eqref{eq:B}. And the existence of matrices $C$ that almost attain the infimum is written as a supremum that is equal to $1$, with an indicator of invertibility. An infimum of the violation, cut off at large heights, would not do: by the convention for quantifiers the infimum of a nonnegative formula times a nonnegative cut-off is $0$ in every structure.

We write $T^{\mathrm B}_e$ for the theory that consists of $\GVF_e$ and of the conditions $\sigma=0$ for $\sigma\in\Sigma$.

\subsection{Proof of Theorem~\ref{thm:II}}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:II}}]
\emph{Step 1: the models of $T^{\mathrm B}_e$ are exactly the existentially closed models of $\GVF_e$.} Let $K$ be an existentially closed model of $\GVF_e$. It is algebraically closed and contains an element of positive height by Lemma~\ref{lem:ecclosed}. By Theorem~\ref{thm:I} we have $\Delta_r(K)\le\rho\,r\log r$ for all $r$, and by Lemma~\ref{lem:two}(a) all conditions $(\mathrm B_{k,m})$ hold. So $K$ is a model of $T^{\mathrm B}_e$ by Proposition~\ref{prop:sentences}. Conversely let $K$ be a model of $T^{\mathrm B}_e$. It is algebraically closed, contains an element of positive height, and satisfies (S) by Lemma~\ref{lem:two}(b). So it is existentially closed by Theorem~\ref{thm:I}.

\emph{Step 2: $T^{\mathrm B}_e$ is a model companion of $\GVF_e$.} By Step~1 every model of $T^{\mathrm B}_e$ is existentially closed in all its extensions that are models of $\GVF_e$, in particular in those that are models of $T^{\mathrm B}_e$. By Fact~\ref{fact:companion}(a) every embedding between models of $T^{\mathrm B}_e$ is elementary. Every model of $T^{\mathrm B}_e$ is a model of $\GVF_e$. In the other direction, every model $M$ of $\GVF_e$ embeds into a field $U$ that is an ultraproduct of members of $\cS_e$ or an ultrapower of such an ultraproduct (Lemma~\ref{lem:embedding}(c)). The members of $\cS_e$ are existentially closed (Fact~\ref{fact:ec}), so they are models of $T^{\mathrm B}_e$ by Step~1, and so is $U$ by the theorem of Łoś.

\emph{Step 3: $T^{\mathrm B}_e$ and $T^*_e$ have the same models.} Every condition of $T^{\mathrm B}_e$ holds in all members of $\cS_e$, so it belongs to $T^*_e$. Hence every model of $T^*_e$ is a model of $T^{\mathrm B}_e$. Conversely let $M$ be a model of $T^{\mathrm B}_e$, and let $M\subset U$ be as in Step~2. Then $U$ is a model of $T^{\mathrm B}_e$ and of $T^*_e$, by the theorem of Łoś. By Step~2 the embedding of $M$ into $U$ is elementary. So every sentence has the same value in $M$ and in $U$, and $M$ is a model of $T^*_e$.

Steps~2 and~3 give (a), Steps~1 and~3 and Proposition~\ref{prop:sentences} give (b) and (c).
\end{proof}

\begin{remark}
By Fact~\ref{fact:ec} the field $F_0$ is a model of $T^*_e$ for every $e\ge0$, although it does not belong to $\cS_e$. By Theorem~\ref{thm:II}(b) and the theorem of Łoś every ultraproduct of existentially closed models of $\GVF_e$ is existentially closed. This is the concrete form of the conjecture in \cite[Conjecture 2.5.6]{Hul}.
\end{remark}

\subsection{The growth of the defects}

The proof of Theorem~\ref{thm:I} did not use (S) for all ranks. It used that the defects are finite and that they are small along some sequence of ranks, in the sense of Section~\ref{sec:variation}. This gives the following statement.

\begin{corollary}\label{cor:growth}
Let $K$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height. The following are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item $K$ is existentially closed.
\item For every $\kappa>0$ there are infinitely many $r$ with $\Delta_r(K)\le r^{1+\kappa}$.
\item $\Delta_r(K)\le\rho\,r\log r$ for all $r\ge1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) implies (3) by Theorem~\ref{thm:I}. (3) implies (2), because $\rho\,r\log r\le r^{1+\kappa}$ for large $r$. (2) says that $K$ has defects of slow growth, so it implies (1) by Proposition~\ref{prop:slow}.
\end{proof}

Condition (2) can also be written as
\[
\liminf_{r\to\infty}\frac{\log(1+\Delta_r(K))}{\log r}\le1 .
\]
So for an algebraically closed model with an element of positive height there are two cases: all defects are at most $\rho\,r\log r$, or there are $\kappa>0$ and $r_0$ with $\Delta_r(K)>r^{1+\kappa}$ for all $r\ge r_0$. If $\hgt(2)=0$ and $K$ is existentially closed, then $\Delta_r(K)=0$ for all $r$: the infimum of the sums of the heights of the bases of a subspace is equal to its Plücker height. We do not claim that this infimum is attained.

\section{Applications}\label{sec:applications}

In this section we derive four corollaries. The first two describe the heights of the points of a variety over an existentially closed field; they use Theorem~\ref{thm:I} and Proposition~\ref{prop:maximum}. The last two are about the theory $T^*_e$ and use Theorem~\ref{thm:II}. The method is the same in most proofs: a height on a function field is realized by a sequence of points, and an ultraproduct turns the sequence into one generic point.

\subsection{Heights of points and heights of extensions}

Let $K$ be a countable existentially closed model of $\GVF_e$, and let $X\subset\PP^r$ be a closed subvariety over $K$ of dimension $d\ge1$. We write $H=B_0$ for the coordinate metric of this embedding. Let $B_1,\dots,B_s$ be nonzero tuples of rational functions on $X$, and let $V\subset X$ be a nonempty open subset on which they are all defined and nonzero. For $x\in V(K)$ we define a point $\mathbf h(x)$, and then a set $\cC$, by
\begin{gather*}
\mathbf h(x)=\bigl(h(B_0(x)),\dots,h(B_s(x))\bigr)\in\R^{s+1},\\
\cC=\bigcap_{\varnothing\ne U\subset V\text{ open}}\overline{\{\mathbf h(x):x\in U(K)\}} .
\end{gather*}
So $\cC$ consists of the tuples of real numbers that can be approximated by the heights at one point of $X(K)$, where any proper closed subset of $X$ may be excluded in advance. We have included the coordinates $H$ of the embedding, because then points $x$ with bounded $\mathbf h(x)$ have coordinates of bounded height. As before, $\cH_X$ is the set of all global heights on $K(X)$ that extend the height of $K$. Let $\cI\subset\R^{s+1}$ be the set of all tuples $(h_A(B_0),\dots,h_A(B_s))$, where $A$ runs through the embedding metrics on models of $X$.

\begin{corollary}\label{cor:cluster}
The set $\cC$ is nonempty, closed and convex, and
\[
\cC=\bigl\{(\ell(B_0),\dots,\ell(B_s)):\ell\in\cH_X\bigr\}.
\]
Moreover $\overline{\cI}\subset\cC$, and for every $c\in\cC$ there is $c'\in\overline{\cI}$ with $c'_j\le c_j$ for all $j$. In particular every element of $\cC$ that is minimal for the order by components belongs to $\overline{\cI}$.
\end{corollary}

\begin{proof}
\emph{From heights to points.} Let $\ell\in\cH_X$. Then $K(X)$ with the height $\ell$ is a model of $\GVF_e$, because $\hgt(2)\le e$. Let $U\subset V$ be nonempty and open, and let $\eps>0$. We may shrink $U$ to an affine variety. Let $z$ be the tuple of its affine coordinates, regarded as elements of $K(X)$. For every $j$ there is a nonzero element $g_j\in K[z]$ such that all entries of $g_jB_j$ are in $K[z]$, and multiplication with $g_j$ does not change heights. The equations of $U$, the inequations $g_j\ne0$, one inequation for a nonzero entry of every $g_jB_j$, and the conditions that $h(g_jB_j)$ differs from $\ell(B_j)$ by less than $\eps$ form a finite system over $K$ with the solution $z$ in $K(X)$. A solution in $K$ is a point $x\in U(K)$ with $\abs{h(B_j(x))-\ell(B_j)}<\eps$ for all $j$. Hence $(\ell(B_0),\dots,\ell(B_s))\in\cC$.

\emph{From points to heights.} Let $c\in\cC$. The field $K$ is countable. Let $P_1,P_2,\dots$ be an enumeration of the homogeneous polynomials over $K$ that do not vanish identically on $X$. For every $n\ge1$ there is a point $x_n\in V(K)$ with $P_1(x_n)\ne0,\dots,P_n(x_n)\ne0$ such that all entries of $\mathbf h(x_n)-c$ have absolute value less than $1/n$. We pass to a subsequence for which the same homogeneous coordinate of $x_n$ is not zero for all $n$, and normalize this coordinate to $1$. The heights of the other coordinates are at most $h(H(x_n))$, and these numbers are bounded. So the sequence defines a point $x=[x_n]$ of $X$ over an ultrapower of $K$ along a nonprincipal ultrafilter. No $P_j$ vanishes at $x$, so $x$ is a generic point of $X$ over $K$, and $K(x)$ is isomorphic to $K(X)$ over $K$. The height of the ultrapower induces an element $\ell\in\cH_X$ with $\ell(B_j)=\lim_nh(B_j(x_n))=c_j$ for all $j$.

The set $\cC$ is closed by definition. It is convex because $\cH_X$ is convex, and it is not empty because $\cH_X$ is not empty (Remark~\ref{rem:closed}).

\emph{Intersection numbers.} For every embedding metric $A$ we have $h_A\in\cH_X$ by Proposition~\ref{prop:hA}. So $\cI\subset\cC$, and $\overline{\cI}\subset\cC$ because $\cC$ is closed. Now let $c\in\cC$, and let $\ell\in\cH_X$ with $c_j=\ell(B_j)$ for all $j$. The field $K$ is countable and algebraically closed, contains an element of positive height, and satisfies (S), by Lemma~\ref{lem:ecclosed} and Theorem~\ref{thm:I}. By Proposition~\ref{prop:maximum} there is for every $i\ge1$ an embedding metric $A_i$ with $h_{A_i}(B_j)\le c_j+1/i$ for all $j$. The corresponding elements of $\cI$ have entries in $[0,c_j+1]$, so a subsequence converges to some $c'\in\overline{\cI}$, and $c'_j\le c_j$ for all $j$. If $c$ is minimal in $\cC$, then $c'=c$.
\end{proof}

Proposition~\ref{prop:maximum} gives only this one-sided statement about $\overline{\cI}$. We do not prove here that $\cC$ is equal to $\overline{\cI}$; this would need an approximation of the heights $\ell\in\cH_X$ by the heights $h_A$ from both sides.

\subsection{The essential minimum}

Let $K$ be an algebraically closed globally valued field, and let $X\subset\PP^r$ be a closed subvariety with coordinate metric $H$. The \emph{essential minimum} of this embedding is the number
\[
\mu_{\mathrm{ess}}(H)=\sup_{\varnothing\ne U\subset X\text{ open}}\ \inf_{x\in U(K)}h(H(x)).
\]

\begin{corollary}\label{cor:essmin}
Let $K$ be an algebraically closed model of $\GVF_e$ that contains an element of positive height.
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be countable and existentially closed, and let $X\subset\PP^r$ be a closed subvariety of dimension $d\ge1$ with coordinate metric $H$. Then
\[
\mu_{\mathrm{ess}}(H)=\min_{\ell\in\cH_X}\ell(H)=\inf_A\frac{A^dH}{\deg(A^d)},
\]
where $A$ runs through the embedding metrics on models of $X$.
\item Conversely, if $\mu_{\mathrm{ess}}(H)\le\ell(H)$ for every closed subvariety $X$ of a projective space over $K$, with coordinate metric $H$, and every $\ell\in\cH_X$, then $K$ is existentially closed.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We use Corollary~\ref{cor:cluster} for $H$ alone, that is, for $s=0$ and $V=X$. If $c\in\cC$, then $\inf_{x\in U(K)}h(H(x))\le c$ for all $U$, and hence $\mu_{\mathrm{ess}}(H)\le c$. In particular $\mu_{\mathrm{ess}}(H)$ is finite. Let $P_1,P_2,\dots$ be an enumeration of the homogeneous polynomials over $K$ that do not vanish identically on $X$. For every $n\ge1$ there is a point $x_n\in X(K)$ at which $P_1,\dots,P_n$ do not vanish and with $h(H(x_n))<\mu_{\mathrm{ess}}(H)+1/n$. The numbers $h(H(x_n))$ are nonnegative and bounded, so they have a limit point $c$, and $c\le\mu_{\mathrm{ess}}(H)$. Every nonempty open subset of $X$ contains the set where a suitable $P_j$ does not vanish, and so it contains $x_n$ for all large $n$. Therefore $c\in\cC$. We conclude that $\mu_{\mathrm{ess}}(H)=c=\min\cC$. By Corollary~\ref{cor:cluster} this is the smallest value of $\ell(H)$ for $\ell\in\cH_X$, and since the minimal element of $\cC\subset\R$ lies in $\overline{\cI}$, it is also the infimum of the numbers $h_A(H)$.

(b) By Proposition~\ref{prop:UtoEC} it suffices to prove (U). Let $X$, $\ell$, $B$, $V$ and $\eps$ be as in Definition~\ref{def:U}. We may assume $\dim X\ge1$. Let $X'$ be the closure of the graph of $B$, embedded into a projective space, with coordinate metric $H'$. It is a model of $X$, so $\cH_{X'}=\cH_X$, and on $X'$ the tuple $B$ is given by sections $b_i$ of a line bundle without a common zero. Let $V'\subset X'$ be a nonempty open subset that is isomorphic to an open subset of $V$. For $n\ge1$ the products of the coordinates of $H'$ with the monomials of degree $n$ in the $b_i$ define a closed embedding of $X'$ with the coordinate metric $H'+nB$, and for $x\in X'(K)$
\[
h\bigl((H'+nB)(x)\bigr)=h(H'(x))+n\,h(B(x)).
\]
By assumption, for the open set $V'$, there is a point $x\in V'(K)$ with
\[
h(H'(x))+n\,h(B(x))<\ell(H'+nB)+1=\ell(H')+n\,\ell(B)+1 .
\]
Since $h(H'(x))\ge0$, we get $h(B(x))<\ell(B)+(\ell(H')+1)/n$, and this is smaller than $\ell(B)+\eps$ if $n$ is large. The image of $x$ in $V$ is the point that (U) asks for.
\end{proof}

In (a) the minimum over $\cH_X$ is attained. We do not claim that the infimum over the embedding metrics is attained. By (b), for countable fields the first equality in (a), for all projective varieties, characterizes existential closedness.

Over $\Qbar$ the approximation of several heights by the heights of points is \cite[Theorem A]{Sz}. For arithmetic $\R$-divisors with big generic part over number fields, the first equality in Corollary~\ref{cor:essmin}(a) corresponds to \cite[Theorem D]{Sz}; see the text after that theorem for the related work of Qu and Yin.

\subsection{The completions of the model companion}

A \emph{completion} of $T^*_e$ is the theory of one model of $T^*_e$, that is, the map that sends every sentence $\sigma$ to its value in this model. We give the set of completions the topology of pointwise convergence.

\begin{corollary}\label{cor:completions}
Let $e\ge0$.
\begin{enumerate}[label=(\alph*)]
\item Two models of $T^*_e$ have the same theory if and only if they have the same characteristic and the same value of $\hgt(2)$.
\item In characteristic $0$ the possible values of $\hgt(2)$ are the numbers $r\in[0,e]$. The corresponding completion is the theory of $Q_{r/\log2}$ if $r>0$, and the theory of $F_0$ if $r=0$. For every prime $p$ there is exactly one completion of characteristic $p$, the theory of $F_p$.
\item The completions of characteristic $0$ form a closed subspace that is homeomorphic to the interval $[0,e]$ by the value of $\hgt(2)$. The completions of prime characteristic are isolated points. Every sequence of completions whose characteristics are pairwise distinct primes converges to the theory of $F_0$.
\end{enumerate}
\end{corollary}

\begin{proof}
The characteristic is $p$ if and only if the sentence $p\cdot1=0$ has the value $0$, and $\hgt(2)$ is the value of a sentence. So the theory determines both. By Fact~\ref{fact:ec} and Theorem~\ref{thm:II}(b) the fields $Q_{r/\log2}$ with $0<r\le e$, $F_0$ and $F_p$ are models of $T^*_e$. Conversely let $M$ be a model of $T^*_e$. It is existentially closed by Theorem~\ref{thm:II}(b). By Lemma~\ref{lem:ecclosed} and Lemma~\ref{lem:embedding}(a) one of the fields in (b), with the same characteristic and the same value of $\hgt(2)$, embeds into $M$ or into an ultrapower of $M$. By Theorem~\ref{thm:II} this embedding is elementary. This proves (a) and (b).

For (c) let $r_n\to r$ in $[0,e]$, and let $M_n$ and $M$ be the fields of characteristic $0$ in (b) with $\hgt(2)=r_n$ and $\hgt(2)=r$. Every ultraproduct of the $M_n$ along a nonprincipal ultrafilter $\cD$ on the positive integers is a model of $T^*_e$ of characteristic $0$ with $\hgt(2)=r$. By (a) and the theorem of Łoś $\lim_\cD\sigma^{M_n}=\sigma^M$ for every sentence $\sigma$. The values of $\sigma$ are bounded, and this holds for all nonprincipal $\cD$. So $\sigma^{M_n}\to\sigma^M$. Hence the map from $[0,e]$ to the completions is continuous. Its inverse is the evaluation of a sentence, so it is continuous too. The completions of characteristic $0$ are those for which $p\cdot1=0$ has the value $1$ for all primes $p$; this is a closed condition. The condition that the value of $p\cdot1=0$ is less than $\frac12$ is open and holds for only one completion. Finally let $p_1,p_2,\dots$ be pairwise distinct primes. Every nonprincipal ultraproduct of the fields $F_{p_n}$ has characteristic $0$ and $\hgt(2)=0$. As before it follows that $\sigma^{F_{p_n}}\to\sigma^{F_0}$ for every $\sigma$.
\end{proof}

By (c), applied to all $e\ge0$, the value of a sentence in $Q_a$ is a continuous function of $a>0$.

\subsection{Limits of values of formulas}

Let $h_W$ be the absolute logarithmic Weil height on $\Qbar$. If $\alpha$ is an algebraic number with $h_W(\alpha)>0$, then $\alpha$ has the height $1$ in the field $Q_a$ with $a=1/h_W(\alpha)$.

\begin{corollary}\label{cor:limits}
Let $\sigma$ be a sentence, and let $\varphi(x)$ be a formula with one free variable, both without parameters. Then
\[
\lim_{a\to0}\sigma^{Q_a}=\sigma^{F_0}=\lim_{p\to\infty}\sigma^{F_p},
\]
\[
\lim_{h_W(\alpha)\to\infty}\varphi^{Q_{1/h_W(\alpha)}}(\alpha)=\varphi^{F_0}(t)=\lim_{p\to\infty}\varphi^{F_p}(t).
\]
Here $p$ runs through the primes, and $\alpha$ runs through all algebraic numbers, without any restriction of the degree.
\end{corollary}

\begin{proof}
We fix some $e>0$ and use $T^*_e$; for the equalities on the right one can also use $T^*_0$. The first line is contained in Corollary~\ref{cor:completions}. For the second line let $\alpha_1,\alpha_2,\dots$ be algebraic numbers with $h_W(\alpha_n)\to\infty$, and let $a_n=1/h_W(\alpha_n)$. We may assume $h_W(\alpha_n)>0$ and $a_n\log2\le e$ for all $n$. Let $U$ be the ultraproduct of the fields $Q_{a_n}$ along a nonprincipal ultrafilter $\cD$. It is a model of $T^*_e$ of characteristic $0$ with $\hgt(2)=0$. So its height is trivial on $\Qbar$, and the element $z=[\alpha_n]$ of height $1$ is transcendental over $\Qbar$. As in the proof of Lemma~\ref{lem:embedding}(a) there is an embedding of $F_0$ into $U$ that maps $t$ to $z$. By Theorem~\ref{thm:II} it is elementary. Hence
\[
\varphi^{F_0}(t)=\varphi^U(z)=\lim_\cD\varphi^{Q_{a_n}}(\alpha_n).
\]
The values $\varphi^{Q_{a_n}}(\alpha_n)$ are bounded, because the $\alpha_n$ have height $1$ in $Q_{a_n}$. Since the equality holds for all nonprincipal ultrafilters, the left equality in the second line follows. For the right one we argue in the same way with $F_{p_n}$ and the element $t$ of $F_{p_n}$, where $p_n\to\infty$.
\end{proof}

There is no restriction on the number of quantifiers in $\sigma$ and $\varphi$.

\section{An example}\label{sec:example}

In this section we construct a countable algebraically closed globally valued field $K$ with an element of positive height for which $\Delta_2(K)=\infty$. So condition (S) does not follow from the other hypotheses of Theorem~\ref{thm:I}, and by that theorem $K$ is not existentially closed. We also see directly that condition (2) of the theorem fails. Other algebraically closed globally valued fields that are not existentially closed are in \cite[Remarque 3.4.3]{CL} and \cite[Example 2.6.4 and Remark 2.6.9]{Hul}. This section uses only Section~\ref{sec:logic}.

\emph{The idea.} We take a plane in $K^3$ that contains a vector of height zero over an extension of $K$, but such that every nonzero vector over $K$ in it has height at least $1$. The lower bound comes from an identity between polynomials that expresses that the vector lies in the plane.

\subsection{The construction}

Let $k=\Qbar$, let $s,\alpha,\beta$ be algebraically independent over $k$, and put
\[
t=\alpha+s\beta .
\]
Let $L$ be the algebraic closure of $k(\alpha,\beta)(s)$ with the height that is trivial on $k(\alpha,\beta)$ and satisfies $\hgt(s)=1$. Let $K$ be the algebraic closure of $k(s,t)$ in $L$, with the induced height. Then $K$ is countable and algebraically closed, and it contains the element $s$ of height $1$. All absolute values that occur are non-Archimedean. Consider the linear equation
\begin{equation}\label{eq:zero}
x_0+s\,x_1+t\,x_2=0
\end{equation}
over $K$. The vector $(\alpha,\beta,-1)\in L^3$ is a solution, and it has height $0$, because the height of $L$ is trivial on $k(\alpha,\beta)$.

\subsection{A lower bound for vectors over $K$}

\begin{proposition}\label{prop:lower}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Every nonzero solution $x\in K^3$ of \eqref{eq:zero} has height $h(x)\ge1$.
\item For $n\ge1$ let $W_n=\{x\in K^3:x_0+s^nx_1+t^nx_2=0\}$. Then $h_\Pl(W_n)=n$, and every nonzero $x\in W_n$ has height $h(x)\ge n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) is the lower bound in (b) for $n=1$. We fix $n$ and put $S=s^n$ and $T=t^n$. Let $Y=(Y_0,Y_1,Y_2)$ and $Z=(Z_0,Z_1,Z_2)$ be tuples of variables, and write $x\cdot Z=x_0Z_0+x_1Z_1+x_2Z_2$.

\emph{Step 1: heights of tuples over $k(S,T)$. Let $P_1,\dots,P_m\in k[Y]$ be homogeneous of the same degree $a$, not all zero and without a common factor. Then $h\bigl(P_1(1,S,T),\dots,P_m(1,S,T)\bigr)=na$.} Let $P_j'(Y)=P_j(Y_0^n,Y_1^n,Y_2^n)$. The common zeros of the $P_j$ in $\PP^2$ are finitely many points over $k$, and so are the common zeros of the $P_j'$, because the map $[Y_0:Y_1:Y_2]\mapsto[Y_0^n:Y_1^n:Y_2^n]$ has finite fibres. The line $Y_2=\alpha Y_0+\beta Y_1$ contains no point with coordinates in $k$, since $1,\alpha,\beta$ are linearly independent over $k$. So the binary forms $P_j'(Y_0,Y_1,\alpha Y_0+\beta Y_1)$ of degree $na$ over $k(\alpha,\beta)$ have no common zero. The height of a tuple of binary forms of degree $na$ without common zeros at $(1,s)$ is $na$, because $\hgt(s)=1$ and the height is trivial on the coefficients. Since $t=\alpha+s\beta$, the values are the numbers $P_j(1,S,T)$.

\emph{Step 2: conjugates.} The field $K$ is a Galois extension of $k(S,T)$. We claim that every automorphism $\tau$ of $K$ over $k(S,T)$ preserves heights. We have $\tau(s)=\zeta s$ and $\tau(t)=\eta t$ with $\zeta^n=\eta^n=1$. Since $\beta$ is transcendental over $K$, we can extend $\tau$ to $K(\beta)$ by $\tau(\beta)=(\eta/\zeta)\beta$, and then to the algebraic closure $L$. Then $\tau(\alpha)=\tau(t-s\beta)=\eta\alpha$. So $\tau$ maps $k(\alpha,\beta)$ to itself, and $\hgt(\tau(s))=1$. The uniqueness of the height of $L$ \cite[Lemma 10.1]{BDHS} shows that $h\circ\tau=h$.

\emph{Step 3: a polynomial.} Let $x\in W_n$ be nonzero. We multiply $x$ by a scalar so that one coordinate is $1$. Let $x^{(1)},\dots,x^{(b)}$ be the distinct conjugates of $x$ over $k(S,T)$. The coefficients of the product $\prod_i(x^{(i)}\cdot Z)$ lie in $k(S,T)$. We multiply by a common denominator, divide by common factors, and make the coefficients homogeneous. So there is a polynomial $P(Y,Z)$ over $k$, homogeneous of some degree $a$ in $Y$ and of degree $b$ in $Z$, whose coefficients as a polynomial in $Z$ have no common factor, such that
\begin{equation}\label{eq:product}
P\bigl((1,S,T),Z\bigr)=c\prod_{i=1}^b(x^{(i)}\cdot Z)\qquad\text{with }c\in k(S,T)^\times .
\end{equation}
By Step~1 the height of the tuple of coefficients on the left side is $na$. By the lemma of Gauss for every absolute value, the product formula and Step~2, the height of the coefficients on the right side is $\sum_ih(x^{(i)})=b\,h(x)$. So
\begin{equation}\label{eq:degrees}
na=b\,h(x).
\end{equation}

\emph{Step 4: $a\ge b$.} The conjugates $x^{(i)}$ lie in $W_n$, so $x^{(i)}\cdot(1,S,T)=0$. Hence the right side of \eqref{eq:product} does not change if a multiple of $(1,S,T)$ is added to $Z$. Since $S$ and $T$ are algebraically independent over $k$ and $P$ is homogeneous in $Y$, it follows that $P(Y,Z+\lambda Y)=P(Y,Z)$ for a new variable $\lambda$. Let $Y'=(Y'_0,Y_1',Y_2')$ be a further tuple of variables. We put $Y'+\lambda Z$ in the place of $Y$, and use $Y'=(Y'+\lambda Z)-\lambda Z$. This gives
\[
P(Y'+\lambda Z,Y')=P(Y'+\lambda Z,-\lambda Z)=(-\lambda)^bP(Y'+\lambda Z,Z).
\]
The left side has degree at most $a$ in $\lambda$. The right side is not zero, since $P(Y',Z)\ne0$, and it is divisible by $\lambda^b$. So $a\ge b$, and $h(x)=na/b\ge n$ by \eqref{eq:degrees}.

Finally, the $2\times2$ minors of a basis of $W_n$ are the entries of $(1,S,T)$, up to signs and a common factor. So $h_\Pl(W_n)=h(1,S,T)=n$ by Step~1 with $P_j=Y_j$.
\end{proof}

\subsection{What fails}

\emph{Condition} (S). By Proposition~\ref{prop:lower}(b) every basis of the plane $W_n$ has a sum of heights of at least $2n$, while $h_\Pl(W_n)=n$. So the defect of $W_n$ is at least $n$, and $\Delta_2(K)=\infty$. By Lemma~\ref{lem:plucker}(c) we have $\Delta_r(K)=\infty$ for all $r\ge2$.

\emph{Condition} (2) \emph{of Theorem}~\ref{thm:I}. The system that consists of \eqref{eq:zero} and of the equation $x_2=-1$ has a nonzero right side. In $L$ it has the solution $(\alpha,\beta,-1)$ of height $0$, and in $K$ every solution has height at least $1$ by Proposition~\ref{prop:lower}(a). In $K$ the infimum is equal to $1$: the vectors $(-s-\gamma t,1,\gamma)$ with $\gamma\in k$ solve \eqref{eq:zero} and have height $1$ by Step~1 of the proof above, and they can be rescaled to solutions of the system if $\gamma\ne0$.

\emph{The essential minimum.} Let $X\subset\PP^2$ be the line that is defined by \eqref{eq:zero}, with coordinate metric $H$. The element $\beta$ is transcendental over $K$. So $[\alpha:\beta:-1]$ is a generic point of $X$ over $K$, and the height of $L$ induces a height $\ell\in\cH_X$ with $\ell(H)=0$. On the other hand $\mu_{\mathrm{ess}}(H)=1$ by Proposition~\ref{prop:lower}(a) and the points just mentioned. So the first equality of Corollary~\ref{cor:essmin}(a) fails for this field.

\appendix

\section{Small bases over the standard fields}\label{app:bases}

In this appendix we prove Proposition~\ref{prop:standard}: every standard field $K\in\cS_e$ satisfies $\Delta_r(K)\le\rho\,r\log r$ for all $r\ge1$.

\emph{The strategy.} A subspace $W\subset K^m$ is defined over a number field or over the function field of a curve, where there are countably many places with explicit weights. We choose at every place $r$ of the $m$ coordinates that dominate all others on $W$. This removes $m$ from the problem: what remains is a vector bundle of rank $r$, and we need a basis with small successive heights. For number fields we use Zhang's theorem on absolute successive minima. For function fields the Riemann--Roch theorem gives a basis, with an error that depends on the genus of the curve. We remove this error by Frobenius: we apply the bound to the pull-back under the $p^b$-th power map and then take $p^b$-th roots.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:standard}}]
We fix some notation. Let $E$ be a finite extension of $\Q$, respectively of $\Fp(t)$, in $K$. In the first case let $\mu_v=a[E_v:\Q_{v_0}]/[E:\Q]$ for a place $v$ of $E$, as in Example~\ref{ex:standard}. In the second case let $E=\Fq(C)$ with a smooth projective curve $C$ over the full field of constants $\Fq$ of $E$ (Tags 0BY1 and 0BY3), let $\delta=[E:\Fq(t)]$, and put $\mu_v=\deg(v)/\delta$ and $L_v=-\ord_v$ for the closed points $v$ of $C$. In both cases $L_v(x)=\max_{x_i\ne0}L_v(x_i)$ for a nonzero tuple $x$ over $E$, and by Example~\ref{ex:standard}
\begin{equation}\label{eq:sum}
h(x)=\sum_v\mu_v\,L_v(x).
\end{equation}
In this proof ``almost all places'' means all but finitely many.

\emph{The dominating coordinates.} Let $W\subset K^m$ be a subspace of dimension $r$. Let $U$ be an $m\times r$ matrix whose columns form a basis of $W$. After a change of the basis some $r\times r$ submatrix of $U$ is the identity matrix. Let $E$ be so large that the entries of $U$ lie in $E$. For every place $v$ of $E$ let $B_v$ be an $r\times r$ submatrix of $U$ whose determinant has the largest absolute value at $v$ among all $r\times r$ submatrices. For almost all $v$ all entries of $U$ have absolute value at most $1$, so we can choose the identity matrix. The numbers $\det B_v$ are minors of $U$, and $L_v(\det B_v)$ is the value of $L_v$ at the tuple of all minors. So by \eqref{eq:sum}
\begin{equation}\label{eq:plucker}
\sum_v\mu_vL_v(\det B_v)=h_\Pl(W).
\end{equation}
By Cramer's rule every row of $U$ is a linear combination of the rows of $B_v$ whose coefficients are quotients of two $r\times r$ minors with the denominator $\det B_v$. So these coefficients have absolute value at most $1$ at $v$. For $y\in K^r$ and every extension of the absolute value from $E$ to $K$ it follows that
\begin{equation}\label{eq:dominate}
\max_{1\le i\le m}\abs{(Uy)_i}_v
\begin{cases}
=\norm{B_vy}_{v,\infty}&\text{if $v$ is non-Archimedean},\\
\le\sqrt r\,\norm{B_vy}_{v,2}&\text{if $v$ is Archimedean},
\end{cases}
\end{equation}
where $\norm\cdot_{v,\infty}$ is the maximum norm and $\norm\cdot_{v,2}$ is the Euclidean norm.

\emph{Number fields.} We first let $a=1$, so that the $\mu_v$ are the weights of the usual Weil height and $\rho=1$. The space $E^r$ with the norms $\norm{B_vy}_{v,\infty}$ at the finite places and $\norm{B_vy}_{v,2}$ at the infinite places is a Hermitian adelic bundle in the sense of \cite[Definition 2.1]{GR}. For $y\in\Qbar^r\setminus\{0\}$ let $H(y)$ be its height, the product of the local norms of $y$ with the weights of the Weil height. For $1\le j\le r$ let $Z_j$ be the infimum of all $R>0$ for which the Zariski closure of $\{y\in\Qbar^r\setminus\{0\}:H(y)\le R\}$ has dimension at least $j$. These numbers are the successive minima of Zhang. By his theorem in the form of \cite[Théorème 3.1]{GR} and by \eqref{eq:plucker}
\[
\sum_{j=1}^r\log Z_j\le h_\Pl(W)+\frac r2(\sigma_r-1),\qquad\sigma_r=\sum_{k=1}^r\frac1k .
\]
Let $\eps>0$. We choose linearly independent vectors $y_1,\dots,y_r\in\Qbar^r$ with $\log H(y_j)\le\log Z_j+\eps$ one after the other. This is possible: the set of all $y$ with $\log H(y)\le\log Z_j+\eps$ has a Zariski closure of dimension at least $j$, so it is not contained in the span of $y_1,\dots,y_{j-1}$. The vectors $u_j=Uy_j$ form a basis of $W$. By \eqref{eq:dominate} we have $h(u_j)\le\log H(y_j)+\frac12\log r$. Since $\sigma_r-1\le\log r$, we get
\[
\sum_{j=1}^rh(u_j)\le h_\Pl(W)+\frac r2(\sigma_r-1)+\frac r2\log r+r\eps\le h_\Pl(W)+r\log r+r\eps .
\]
For arbitrary $a$ all heights are multiplied by $a$, and the error becomes $a\,(r\log r+r\eps)$ with $a=\rho$. So $\Delta_r(K)\le\rho\,r\log r$.

\emph{Function fields.} Here $\rho=0$, so we have to show that the infimum of the sums $\sum_jh(u_j)$ over the bases of $W$ is at most $h_\Pl(W)$. Let $g_C$ be the genus of $C$. We fix an effective divisor $D$ on $C$ of degree $\alpha>0$.

\begin{claim}\label{cl:bundle}
Let $\mathcal G$ be a vector bundle of rank $r$ on $C$ with generic fibre $E^r$. There are a basis $y_1,\dots,y_r$ of $E^r$ and integers $k_1\le\dots\le k_r$ such that $y_j\in H^0(C,\mathcal G(k_jD))$ for all $j$ and
\begin{equation}\label{eq:RR}
\alpha\sum_{j=1}^rk_j\le-\deg\mathcal G+r(g_C+\alpha-1).
\end{equation}
\end{claim}

\begin{proof}
For $k\in\Z$ let $r_k$ be the dimension of the subspace of $E^r$ that is spanned by $H^0(C,\mathcal G(kD))$. By comparison with direct sums of line bundles, $r_k=0$ if $k$ is very small and $r_k=r$ if $k$ is large. Let $k_j$ be the smallest $k$ with $r_k\ge j$. Then we can choose linearly independent $y_j\in H^0(C,\mathcal G(k_jD))$ one after the other. It remains to prove \eqref{eq:RR}.

Let $\mathcal G_k\subset\mathcal G(kD)$ be the largest subsheaf of rank $r_k$ that contains all global sections, that is, the saturation of the subsheaf that they generate. It is a vector bundle (Tag 0CC4), and $H^0(C,\mathcal G_k)=H^0(C,\mathcal G(kD))$. Since $\mathcal G_k(-D)$ is contained in $\mathcal G((k-1)D)$, the restriction to $D$ gives
\[
\dim H^0(C,\mathcal G(kD))-\dim H^0(C,\mathcal G((k-1)D))\le\dim H^0(D,\mathcal G_k|_D)=\alpha\,r_k .
\]
We add these inequalities for all $k\le l$, where $l\ge k_r$. Since $\sum_{k\le l}r_k=\sum_j(l+1-k_j)$, the theorem of Riemann and Roch (Tags 0BS6, 0AYR, 0AYX, 0DJ5, 0AYY, 0HCR) gives
\[
\deg\mathcal G+r\,l\,\alpha+r(1-g_C)\le\dim H^0(C,\mathcal G(lD))\le\alpha\sum_{j=1}^r(l+1-k_j),
\]
and this is \eqref{eq:RR}.
\end{proof}

Let $b\ge0$ be an integer, and let $B_v^{(b)}$ be the matrix whose entries are the $p^b$-th powers of the entries of $B_v$. Let $\mathcal G$ be the vector bundle on $C$ with generic fibre $E^r$ whose sections near $v$ are the vectors $y\in E^r$ with $\norm{B_v^{(b)}y}_{v,\infty}\le1$; this is well defined, because $B_v$ is the identity matrix for almost all $v$. (For $b=0$ this bundle describes the subspace $W$, and in general it is the pull-back of that bundle under the $p^b$-th power map of $C$.) The determinant of $B_v^{(b)}$ is the $p^b$-th power of $\det B_v$. So by \eqref{eq:plucker}
\[
\deg\mathcal G=\sum_v\deg(v)\ord_v\bigl(\det B_v^{(b)}\bigr)=-\delta\,p^b\,h_\Pl(W).
\]
Let $y_1,\dots,y_r$ and $k_1,\dots,k_r$ be as in Claim~\ref{cl:bundle}. If $D=\sum_vn_vv$, then $L_v(B_v^{(b)}y_j)\le k_jn_v$ for all $v$, and therefore
\[
\sum_{j=1}^r\sum_v\mu_vL_v(B_v^{(b)}y_j)\le\frac\alpha\delta\sum_{j=1}^rk_j\le p^b\,h_\Pl(W)+\frac{r(g_C+\alpha-1)}\delta .
\]
Let $y_j'\in K^r$ be the vector of the $p^b$-th roots of the entries of $y_j$. Then the entries of $B_vy_j'$ are the $p^b$-th roots of the entries of $B_v^{(b)}y_j$, so $L_v(B_vy_j')=p^{-b}L_v(B_v^{(b)}y_j)$. The vectors $y_1',\dots,y_r'$ are linearly independent, because the $p^b$-th power map is an automorphism of the field $K$. By \eqref{eq:dominate} the basis $u_j=Uy_j'$ of $W$ satisfies
\[
\sum_{j=1}^rh(u_j)=\sum_{j=1}^r\sum_v\mu_vL_v(B_vy_j')\le h_\Pl(W)+\frac{r(g_C+\alpha-1)}{\delta\,p^b}.
\]
Here $E$, $C$, $g_C$, $\delta$ and $\alpha$ do not depend on $b$. Letting $b$ tend to infinity we get $\Delta_r(K)=0$.
\end{proof}

\section{The axioms as sentences}\label{app:sentences}

In this appendix we prove Proposition~\ref{prop:sentences}. We write three families of sentences, for algebraic closedness, for the element of positive height and for the conditions $(\mathrm B_{k,m})$, and we show for each family that a model of $\GVF_e$ gives all its sentences the value $0$ if and only if it has the corresponding property; for the second family this holds for algebraically closed fields. The set $\Sigma$ is the union of the three families.

\emph{Notation.} For an integer $R\ge0$ let $\phi_R\colon[0,\infty)\to[0,1]$ be the continuous function that is $1$ on $[0,R]$, linear on $[R,R+1]$ and $0$ on $[R+1,\infty)$. For a tuple $y$ of variables, $\hgt(y)$ is the maximum of the numbers $\hgt(y_i)$, as in Section~\ref{subsec:logic}; for the empty tuple it is $0$. All quantifiers below have the form $\sup_y\phi_R(\hgt(y))\,\varphi$ with a formula $\varphi\ge0$, so the convention that a supremum with negative value is replaced by $0$ plays no role. For terms $t_1,t_2$ the atomic formula $t_1=t_2$ has the value $0$ if the equation holds and $1$ otherwise; we write $[t_1\ne t_2]$ for this formula and $[t_1=t_2]$ for $1-[t_1\ne t_2]$. The terms of the language are polynomials with nonnegative integer coefficients. In particular $2$ stands for the term $1+1$, and $\hgt(2)$ is the value of the atomic formula $h(1,1+1)$. There is no term for $-1$. We use a variable $z$ with the condition $z+1=0$ instead.

\emph{Algebraic closedness.} For integers $n,L\ge1$ let $\alpha_{n,L}$ be the sentence
\[
\sup_{a}\ \phi_L(\hgt(a))\,\phi_L(\hgt(2))\,\Bigl(1-\sup_x\phi_{2n(L+1)}(\hgt(x))\,\bigl[p_a(x)=0\bigr]\Bigr),
\]
where $a=(a_0,\dots,a_{n-1})$ and $p_a(x)=x^n+a_{n-1}x^{n-1}+\dots+a_0$. \emph{A model $K$ of $\GVF_e$ is algebraically closed if and only if $\alpha_{n,L}^K=0$ for all $n$ and $L$.} Let $K$ be algebraically closed, and let $a$ be a tuple with $\phi_L(\hgt(a))\,\phi_L(\hgt(2))>0$. Then $\hgt(a_i)<L+1$ for all $i$ and $\hgt(2)<L+1$. The polynomial has a zero $x\in K$, and by \eqref{eq:rootbound}
\[
\hgt(x)\le h(1,a_0,\dots,a_{n-1})+\rho\log n\le\sum_i\hgt(a_i)+\hgt(2)\,\frac{\log n}{\log2}\le2n(L+1).
\]
So the inner supremum is $1$, and the sentence has the value $0$. Conversely let all $\alpha_{n,L}^K$ be $0$, and let $a$ be the tuple of the coefficients of a monic polynomial of degree $n$ over $K$. We choose $L$ larger than $\hgt(2)$ and all $\hgt(a_i)$. Then the two factors in front are $1$, so the inner supremum is $1$. Hence the formula in the inner supremum is positive for some $x$, and this $x$ is a zero of the polynomial.

\emph{An element of positive height.} Let $\iota$ be the sentence
\[
1-\sup_x\phi_2(\hgt(x))\,\bigl(1-\min\{1,\abs{\hgt(x)-1}\}\bigr).
\]
\emph{An algebraically closed model $K$ of $\GVF_e$ contains an element of positive height if and only if $\iota^K=0$.} If $\iota^K=0$, then there is $x$ with $\abs{\hgt(x)-1}<1$, so $\hgt(x)>0$. Conversely, if $K$ is algebraically closed and contains an element of positive height, then there are elements whose heights are arbitrarily close to $1$, by the density of heights (Section~\ref{subsec:integrals}), and the supremum is $1$.

\emph{The conditions $(\mathrm B_{k,m})$.} Let $k\ge0$, $r=2^k$ and $m\ge r$. We use variables $B=(B_{il})$ for a matrix with $m-r$ rows and $r$ columns, $C=(C_{lj})$ for a matrix with $r$ rows and $r$ columns, and $z$. Let $X$ be the matrix with the rows of the identity matrix $I_r$ above the rows of $B$; its entries are variables and the constants $0$ and $1$. The entries of $XC$ are terms. For a square matrix of terms let $\det_z$ be the term that is obtained from the Leibniz formula for the determinant when every sign $-1$ is replaced by the factor $z$. Let $\wedge^r_zX$ be the tuple of the terms $\det_z$ of all submatrices of $X$ with $r$ rows. If $z=-1$, these are the determinant and the minors. We define the formulas
\begin{align*}
E(B,C,z)&=\max\Bigl\{0,\ \sum_{j=1}^rh\bigl((XC)_j\bigr)-h\bigl(\wedge^r_zX\bigr)-kr\hgt(2)\Bigr\},\\
P_L(B,z)&=\sup_C\ \phi_{J}(\hgt(C))\,\bigl[\det\nolimits_zC\ne0\bigr]\,\bigl(1-\min\{1,E(B,C,z)\}\bigr),
\end{align*}
where $L\ge1$ is an integer and $J=J(k,m,L)=(mr+r^2+kr)(L+1)+1$. So $E$ is the amount by which the columns of $XC$ violate \eqref{eq:B}, and $P_L$ measures how well \eqref{eq:B} can be attained by an invertible matrix $C$ whose entries have height at most about $J$. Let $\beta_{k,m,L}$ be the sentence
\[
\sup_{B,z}\ \phi_L(\hgt(B,z))\,\phi_L(\hgt(2))\,[z+1=0]\,\bigl(1-P_L(B,z)\bigr).
\]
If $m=r$, there are no variables $B$.

\begin{claim}
A model $K$ of $\GVF_e$ satisfies $(\mathrm B_{k,m})$ if and only if $\beta_{k,m,L}^K=0$ for all $L\ge1$.
\end{claim}

\begin{proof}
Let $K$ satisfy $(\mathrm B_{k,m})$, and let $L\ge1$. Let $B$ and $z$ be such that the three factors in front of $1-P_L(B,z)$ are positive. Then $z=-1$, and $\hgt(2)$ and the heights of all entries of $B$ are smaller than $L+1$. We show $P_L(B,z)=1$; then the sentence has the value $0$. We first bound the right side of \eqref{eq:B}. A minor of size $r$ of $X$ is a sum of at most $r!$ products of entries of $X$, and every entry of $B$ occurs at most once in each product. So its absolute value at $v$ is at most $(r!)^{\chi_v}\prod_{i,l}\max(1,\abs{B_{il}}_v)$, and
\[
h(\wedge^rX)\le\sum_{i,l}\hgt(B_{il})+\rho\log(r!)\le(mr+r^2)(L+1),
\]
because $\rho\log(r!)=\hgt(2)\log(r!)/\log2\le r^2(L+1)$. Now let $0<\eps<1$. By $(\mathrm B_{k,m})$ there is $C\in\mathrm{GL}_r(K)$ with
\[
\sum_{j=1}^rh\bigl((XC)_j\bigr)\le h(\wedge^rX)+kr\hgt(2)+\eps\le J .
\]
We multiply every column of $C$ by a scalar so that one entry of the corresponding column of $XC$ is $1$. This does not change the heights of the columns. Now every entry of $(XC)_j$ has a height of at most $h((XC)_j)$, and this is at most $J$, because the heights of the other columns are not negative. The entries of $C$ are the entries of the first $r$ rows of $XC$. So $\hgt(C)\le J$, hence $\phi_J(\hgt(C))=1$; moreover $\det C\ne0$ and $E(B,C,z)\le\eps$. The formula in the supremum $P_L$ has a value of at least $1-\eps$ at $C$. Hence $P_L(B,z)=1$.

Conversely let $\beta_{k,m,L}^K=0$ for all $L$, and let $B$ be a matrix over $K$. Let $z=-1$, and choose $L$ larger than $\hgt(2)$ and the heights of all entries of $B$. Then the three factors in front are $1$, so $P_L(B,z)=1$. For $0<\eps<1$ there is a matrix $C$ over $K$ at which the formula in the supremum has a value larger than $1-\eps$. Then $\det C\ne0$ and $E(B,C,z)<\eps$. Since $\eps$ is arbitrary, \eqref{eq:B} holds. We did not need that the supremum is attained.
\end{proof}

In a field of characteristic $2$ the condition $z+1=0$ gives $z=1$, and the argument is the same. If a column of $XC$ is zero, then its height has the value $-1$ by the convention of the logic; this happens only for singular $C$, where the factor $[\det_zC\ne0]$ is $0$.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:sentences}}]
Let $\Sigma$ consist of the sentences $\alpha_{n,L}$, $\iota$ and $\beta_{k,m,L}$. The claim follows from the three statements above.
\end{proof}

\section{Results that are used without proof}\label{app:external}

The proofs in this paper use the following results of other authors. In every case the statement and its hypotheses were compared with the cited version of the source. We have not checked the proofs of these results. Each item ends with the places where the result is used.
\begin{itemize}
\item \cite[Definition 1.1, Remark 5.15, Theorem 7.7 and Corollary 7.11]{BDHS}: heights on countable fields are integrals over absolute values. Sections~\ref{sec:logic} to~\ref{sec:variation}.
\item \cite[Lemmas 10.1 and 10.2, Proposition 10.5]{BDHS}: uniqueness of the height on function fields of curves and on number fields; symmetric extension to the algebraic closure. Sections~\ref{sec:logic}, \ref{sec:applications} and~\ref{sec:example}.
\item \cite[Section 11, Theorem 11.10]{BDHS}: unbounded continuous logic, ultraproducts. Sections~\ref{sec:logic}, \ref{sec:main} and~\ref{sec:applications}, Appendix~\ref{app:sentences}.
\item \cite[Definition 12.1, Lemmas 12.2, 12.4 and 12.6]{BDHS}: existential closedness, model completeness, model companions. Sections~\ref{sec:logic} and~\ref{sec:main}.
\item \cite[Theorem 2.1]{BH}: existential closedness of $F_p$ and $F_0$. Section~\ref{sec:logic}, and through it all later sections.
\item \cite[Theorem 3.2.15]{Sz}: existential closedness of $Q_1$. Section~\ref{sec:logic}, and through it all later sections.
\item \cite[Definitions 3.2.6, 4.1.9, 4.2.1, 4.2.12 and 4.4.8, Section 3.4, Propositions 3.5.6 and 4.4.4, Theorem 4.4.9]{CMI}: arithmetic intersection numbers, induction formula, projection formula. The standing assumptions of these sources hold: the product formula, a countable field, algebraically closed completions $K_v$, and the usual normalization of the Archimedean absolute values (Fact~\ref{fact:repr}). Sections~\ref{sec:heights} and~\ref{sec:variation}.
\item \cite[Theorem 4.5.1 and Corollary 4.5.2]{CMH}: arithmetic Hilbert--Samuel formula. Lemma~\ref{lem:HS}.
\item \cite[Théorème 3.1]{GR}: Zhang's theorem on the successive minima of a Hermitian bundle over a number field. Proposition~\ref{prop:standard}.
\item \cite[Theorems 3.24 and 4.4]{Mar}: extension of valuations; quantifier elimination for algebraically closed valued fields. Lemma~\ref{lem:sup}.
\item \cite[Tags 0B5T and 01XT]{Sta}: vanishing of cohomology for large multiples; sections of large multiples are polynomials in the coordinates. Section~\ref{sec:variation}.
\item \cite[Tags 0B8X, 00NO and 00IP]{Sta}: smooth points and regular local rings. Lemma~\ref{lem:sup} and Claim~\ref{cl:dimension}.
\item \cite[Tags 0BY1, 0BY3, 0CC4, 0BS6, 0AYR, 0AYX, 0DJ5, 0AYY and 0HCR]{Sta}: curves and their function fields; vector bundles on curves; theorem of Riemann and Roch. Proposition~\ref{prop:standard}.
\end{itemize}
We also use, without reference, standard facts of intersection theory on projective varieties: the Hilbert polynomial of a projective variety and its leading coefficient, and the behaviour of degrees when a variety is cut by a section of a line bundle.

\end{document}